\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=24mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{22,63,95}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,unicode]{hyperref}
\hypersetup{
  pdftitle={Nearly Cubic Membership-Query Lower Bounds for Convex-Body Volume Estimation},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Lower bounds for membership queries, exact line sections and projected supporting normals},
  pdfkeywords={convex geometry, oracle complexity, volume estimation, Gaussian slabs, angular packing}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\allowdisplaybreaks[1]
\title{Nearly Cubic Membership-Query Lower Bounds for Convex-Body Volume Estimation}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 24, 2026; expanded December 25, 2026}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
  \centering
  {\LARGE \@title\par}
  \vskip 1.2em
  {\large\lineskip .5em\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \vskip .8em
  {\large \@date\par}
  \endgroup
  \vskip .8em}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
Estimating the volume of an \(n\)-dimensional convex body to relative error
\(\varepsilon\) requires \(\Omega_B(n^3/(\varepsilon^2\log^{16} n))\)
randomized membership queries in worst-case expectation, for fixed \(B>0\),
\(n^{-B}\le\varepsilon\le1/2\) and success probability at least \(2/3\)
on every input. For bodies with known bounding balls of polynomial radius
ratio, this matches the upper bound up to logarithmic factors. The lower
bound holds even if each call returns the exact intersection with an
arbitrary affine line. For each fixed integer \(m\ge1\) it holds, with a
constant depending on \(B,m\), for centrally symmetric isotropic polytopes
whose normalized moments through degree \(2m\) are identical and supplied
exactly.

The proof separates the cost of reaching the boundary from the information
gained there. We bound the number of separated directions in which an
adaptive strategy can reach a given radius in a random intersection of
Gaussian slabs. Independent Poisson cuts change the volume. Their probability
of detection decreases with depth faster than the number of accessible
directions grows. We also give bounds for limited facet counts, feasible
designs, free uniform samples and partial observations of supporting normals.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose a volume algorithm is given a centrally symmetric polytope in
isotropic position. It knows the center and every second moment. It can
even ask for the two endpoints of any chord in a single call. How many
calls does it need to estimate one number, the volume?

For membership queries the known upper bound after rounding is
\(\widetilde O(n^3/\varepsilon^2)\)~\cite{CV,LPST}. Rounding with
centering can itself require nearly cubic cost~\cite{LPST}, but on the
inputs above the identity map already solves that task. The earlier
membership lower bound of Peng and Wu~\cite{PW} for volume scales as
\(n^{5/2}/\varepsilon\) up to logarithms. We show that both powers in
the upper bound are necessary even in the chord model. The obstruction
is geometric. An algorithm can revisit a boundary point as often as it
likes, yet on our inputs it must reach many different parts of the
boundary to distinguish two volumes.

\subsection{Volume and exact line sections}

Write \(B_n\) for the closed Euclidean unit ball, \(L=\log n\) for the natural logarithm of
the dimension, and \(|K|\) for Lebesgue volume. The input is a convex body with supplied
bounds \(rB_n\subseteq K\subseteq RB_n\). A classical membership query returns
\(\mathbf1_K(x)\), including the boundary. An exact line query specifies \(x+tv\), \(v\ne0\),
and returns the entire closed parameter interval, including the possibilities of a singleton
and the empty set. Either call costs one. A line through \(x\) suffices to test membership at
\(x\).

All algorithms may adapt their choices using the exact answers, with unrestricted computation,
measurable rules and a private random seed. Success is required with probability at least
\(2/3\) on every promised input. Cost means \(\sup_K\mathbb E_K T\), where \(T\) counts the
calls on input \(K\). All dimension bounds hold for sufficiently large \(n\). Throughout the
volume results, \(B>0\) is fixed and \(n^{-B}\le\varepsilon\le1/2\).

\begin{theorem}[Relative volume]\label{thm:A}
Returning a number in \([(1-\varepsilon)|K|,(1+\varepsilon)|K|]\) requires
\begin{equation}\label{eq:A1}
              \Omega_B\!\left(\frac{n^3}{\varepsilon^2 L^{16}}\right)
\end{equation}
queries for membership and also for exact affine-line sections. This holds already for
centrally symmetric polytopes with known center zero and the promises
\begin{equation}\label{eq:A2}
       \frac{L^{3/2}}{4\sqrt n} B_n\subseteq K\subseteq B_n,\qquad
       \|n\,\operatorname{Cov}(\operatorname{Unif}(K))-I_n\|_{\mathrm{op}}\le 10/n .
\end{equation}
\end{theorem}

At constant accuracy this rules out every fixed power saving over cubic query complexity. The
logarithmic exponent is not claimed to be sharp. The results concern query
cost, including calls made by algorithms with arbitrarily expensive computations between
queries.

\subsection{How many directions can a strategy reach?}

Consider a line search starting from a feasible point. It gives two boundary points at once.
Repeating the search near either endpoint may give many distinct points. For volume estimation
it will matter how many different \emph{neighborhoods} these points occupy. The next result
imposes no sampling law on the points.

Let \(\gamma_n\) denote standard Gaussian probability, and let \(\varphi\) and \(\bar\Phi\)
denote the one-dimensional standard Gaussian density and upper tail. For independent
\(Z_i\sim\gamma_n\) put
\begin{equation}\label{eq:A3}
 \begin{split}
       a&=L^{3/2},\qquad
       \mu=\frac{n}{100a^2},\qquad N=\lceil\mu/\bar\Phi(a)\rceil,\qquad
       r_0=1-1/a^2,\\
       D&=\{x\in B_n: |Z_i\cdot x|\le a,\ 1\le i\le N\}.
 \end{split}
\end{equation}
In particular \(\log N=a^2/2+O(L)\). We will repeatedly use
\begin{equation}\label{eq:A4}
            s\le -(\log\bar\Phi)'(s)\le s+1/s \qquad(s>0).
\end{equation}
Integrating against \(t/s\) for \(t\ge s\) bounds the tail above by \(\varphi(s)/s\).
Integration by parts subtracts from this upper bound a remainder at most \(\bar\Phi(s)/s^2\),
giving the other inequality.

For the proof we use two kinds of operations on the hidden array. A \emph{list} is an ordered
sequence of signed comparisons \(\pm Z_i\cdot x\le a\), with at most four occurrences of each
row, possibly at different points of \(\mathbb R^n\). It reports the first failure, or that
all tests passed. The first reported failure of a row \emph{discloses} its index. One may
subsequently request a scalar projection of that row on any chosen vector. A \emph{full test}
at \(x\) consists of both signs of every row at \(x\) in one list. It passes if all these
comparisons lie in the passing prefix of the list. A full pass accepts \(x\) for \(D\) if
\(x\in B_n\). At most two distinct points can pass per list, since each uses two of
the four allowed occurrences per row.

\begin{theorem}[Adaptive angular packing and conditional chord simulation]\label{thm:B}
Fix \(F>0\) and an integer \(1\le q\le n^F\). Allow any seed and auxiliary data jointly
independent of the Gaussian array.
\begin{enumerate}
\item For any strategy using at most \(q\) lists and \(q\) scalar projections, let \(M\) be
the largest number of accepted points of norm at least \(r_0\) whose unit directions have
pairwise Euclidean distances at least \(\omega=C_F/L\). For suitable constants, with
probability at least \(1-n^{-10}\),
\begin{equation}\label{eq:A5}
                   M\le C'_F q L^{13}/n^2 .
\end{equation}
\pagebreak
\item Given a known product law of the rows, \(q\) adaptive exact line sections of the slab
intersection, each clipped to a public closed bounded interval, can be simulated using \(O(q)\)
lists and projections in expectation and \(O(q+L)\) with probability at least \(1-n^{-12}\).
The answers are exact almost surely. The cost includes full tests of both endpoints of each
nonempty section. The simulation works conditionally on auxiliary data whenever the
conditional law is a known product. The rows remain independent given the
simulator's full record of random choices and individual row observations,
including any further single-row measurements between calls. This assertion
need not hold given only the returned sections.
\end{enumerate}
\end{theorem}

The proofs are in \S\S\ref{sec:A}--\ref{sec:B} and \S\ref{sec:C.3}, respectively.
For \(q\) chords of \(D\) under the Gaussian law, retain only endpoints
of norm at least \(r_0\). Their unit directions have packing number
\(O_F((q+L)L^{13}/n^2)\) at separation \(C_{F+2}/L\), with failure
probability \(O(n^{-10})\). Indeed, cap the simulation at \(C(q+L)\)
operations of each type and apply part 1 with exponent \(F+2\).
For endpoints deeper inside the ball we use Lemma~\ref{lem:layer}.

\subsection{Exact side information and the number of facets}

An approximation to a covariance matrix can hide a small change in its trace. A real-valued
oracle that supplies the trace exactly could reveal that change immediately. We construct
inputs for which the normalized moment data agree exactly. We state the degree as \(2m\) to
include the covariance even at \(m=1\). Take \(m=\lceil d/2\rceil\) to cover degree~\(d\).

\begin{theorem}[Exact isotropy and moments]\label{thm:C}
Fix an integer \(m\ge1\). The lower bound \eqref{eq:A1} holds with constants depending on
\(B,m\) in both models on centrally symmetric polytopes with covariance \(I_n\), even when the
algorithm is given all the numbers
\begin{equation}\label{eq:D1}
                  |K|^{-1}\int_K x^\alpha\,dx,\qquad
                   \alpha\in\mathbb N_0^n,\quad |\alpha|\le 2m.
\end{equation}
For fixed public parameters this entire vector is identical across all hard inputs and agrees
with the moments of a rotationally invariant probability. The dilation giving covariance
\(I_n\) is common and public. The supplied radii have ratio \(4\sqrt n/L^{3/2}\).
\end{theorem}

The hard families can be chosen with a common moment vector even as \(\varepsilon\) varies in
the stated range. Odd total degrees vanish by symmetry. Normalization in \eqref{eq:D1} is
essential since the unnormalized integral of \(1\) is the answer.

\begin{theorem}[Facet budget]\label{thm:D}
Fix an integer \(m\ge1\). Uniformly for \(1/L\le\theta\le1/100\) there are centrally symmetric
polytopes with the isotropy and supplied moment guarantees of Theorem~\ref{thm:C}, radius ratio
\(O_{B,m}(\theta\sqrt{n/L})\), and at most
\begin{equation}\label{eq:E1}
                       n^{C_{B,m}/\theta^3}
\end{equation}
facets, on which relative volume estimation requires
\begin{equation}\label{eq:E2}
 \Omega_{B,m}\!\left(
      \frac{n^{3-\theta}\theta^{10}}{\varepsilon^2 L^6(1+L\theta^2)}\right)
\end{equation}
queries in either model. The dimension threshold is uniform in \(\theta,\varepsilon\).
\end{theorem}

For each \(\delta>0\), some fixed polynomial facet budget rules out \(O(n^{3-\delta})\) cost
at fixed error. The polynomial may depend on \(\delta\). At \(\theta=1/L\) the full rate
\eqref{eq:A1} holds with \(\exp(O_{B,m}(L^4))\) facets. In all these statements the
inequalities defining the polytope are hidden.

\subsection{Feasible designs and free samples}

Two related questions separate the cost of finding points from the information contained in
them. First, how hard is it to represent a known matrix by feasible points? Second, how much
do independent samples save when estimating volume?

\begin{theorem}[Feasible designs]\label{thm:E}
For each fixed integer \(m\ge1\) there are \(c_m,C_m>0\) and centrally symmetric isotropic
polytopes with at most \(n^{C_m}\) facets, supplied radii of ratio \(O_m(\sqrt{n/L})\) and
identical supplied moments \eqref{eq:D1} for which the following task requires
\(\Omega_m(n^3/L^6)\) queries in either model. Output a finite list \(x_i\in K\) and weights
\(p_i\ge0\), \(\sum_i p_i=1\), satisfying
\begin{equation}\label{eq:F1}
           S=\sum_i p_i x_i x_i^\top,\qquad
           \det S\ge e^{-c_m n/L}\det\operatorname{Cov}(\operatorname{Unif}(K)).
\end{equation}
The same conclusion holds for covariance about the weighted mean in place of \(S\).
\end{theorem}

This includes exact balancing and a constant-factor guarantee on the largest feasible
determinant. Merely reporting the given covariance would cost no queries.

\begin{theorem}[Free uniform samples]\label{thm:F}
Fix \(D>0\) and an integer \(m\ge1\). Under the promises of Theorem~\ref{thm:C}, give the
algorithm \(0\le b_s\le n^D\) independent exact uniform samples from its input at no cost. In
either model, relative volume estimation requires at least a constant depending only on
\(B,D,m\) times
\begin{equation}\label{eq:G1}
   \max\left\{
       \frac{n^2}{\varepsilon^2 L^{15/2}},
       \ \min\left\{\frac{n^3}{\varepsilon^2 L^{16}},
             \frac{n^4}{b_s\varepsilon^4 L^{15}}\right\}\right\}
\end{equation}
queries, with the final fraction interpreted as infinity for \(b_s=0\).
\end{theorem}

In particular \eqref{eq:A1} persists through \(b_s=nL/\varepsilon^2\). The algorithm may
receive the samples before making any queries, which also allows arbitrary interleaving.

\subsection{Partial observations of a normal}

Suppose \(0\) is interior to \(K\). At \(x\in\partial K\) let \(g(x)\) be the
lexicographically largest vector satisfying
\[
          g(x)\cdot x=1,\qquad g(x)\cdot y\le1\quad(y\in K).
\]
The compact supporting face of the polar has a unique such choice by successive coordinate
maximization. A call gives the exact line section and, at each endpoint, \(\|g(x)\|\) and up
to \(k\) scalar products of \(g(x)\) with directions chosen successively, including within the
same call. This also allows projections of the outward unit normal. The same convention
applies to a singleton.

\begin{theorem}[Projected supporting normals]\label{thm:G}
Let \(n^{-B}\le u\le1/2\) and \(0\le k\le n\). With the preceding oracle and polynomial radius
ratio, the following are lower bounds on the worst-case expected number of calls.
\begin{enumerate}
\item Volume to relative error \(u\) requires
\(\Omega_{B,m}(n^3/(u^2 L^{16}(k+1)))\) calls even with the promises of Theorem~\ref{thm:C}.
\item For general polytopes let \(m_K,C\) be the mean and covariance of the uniform law and
\(S=C+m_Km_K^\top\). Each of the following tasks requires \(\Omega_B(n^3/(u^2 L(k+L)))\)
calls.
\begin{itemize}
\item Return an invertible \(A\) and a point \(z\) with \((1-u)I\preceq A C A^\top\preceq
(1+u)I\) and \(\|A(m_K-z)\|\le u\).
\item Return \(\widehat S\) with \((1-u)S\preceq\widehat S\preceq(1+u)S\).
\end{itemize}
\end{enumerate}
\end{theorem}

Thus for \(1\le k\le n\) both parts give a lower bound of \(\widetilde\Omega(n^3/(ku^2))\).
Section~\ref{sec:H} also treats adaptive allocations of the scalar requests.
In particular, \eqref{eq:G1} holds for the combined cost of calls and
scalar products when both free samples and normal observations are available. The second part
requires either centering or the second moment about the supplied origin.
It gives no lower bound for estimating centered covariance alone.

\subsection{Relation to prior work}

Elekes~\cite{Elekes} and B\'ar\'any and F\"uredi~\cite{BF} established
exponential obstacles to deterministic volume approximation.
Dyer, Frieze and Kannan~\cite{DFK} obtained a randomized polynomial-time
approximation scheme. Lov\'asz and Vempala~\cite{LV} developed simulated
annealing for volume, and Cousins and Vempala~\cite{CV} obtained a
\(\widetilde O(n^3/\eps^2)\) bound on well-rounded bodies by Gaussian
cooling. Jia, Laddha, Lee and
Vempala~\cite{JLLV} related the cost of rounding and volume to the
isoperimetric parameter in the Kannan--Lov\'asz--Simonovits conjecture.

Liu, Peng, Stepin and Tang~\cite{LPST} give a useful separation of the
two costs. Their Corollary~4.7 turns rounding with at most \(Q\) queries
and failure probability at most \(1/6\) into relative volume estimation
with \(Q+\widetilde O(n^3/\eps^2)\) queries and success probability at
least \(2/3\). Their Theorem~1.2 supplies \(Q=\widetilde O(n^3)\) for
general bodies with supplied radii. Here logarithmic factors in the
dimension and the radius ratio are suppressed. Their Theorems~1.3
and~5.1 give a worst-case expected lower bound of
\(\Omega(n^3/\log^2 n)\) for rounding with centering, even at polynomial
radius ratio. In that task the image of the centroid must have norm at
most \(1/2\) and the covariance eigenvalues must lie in \([1/2,2]\).
Under \eqref{eq:A2} the public map \(x\mapsto\sqrt n\,x\) permits \(Q=0\). Theorem~\ref{thm:A}
shows that the remaining term in the reduction has the correct powers
of \(n\) and \(1/\eps\).

For both rounding with centering and spectral approximation of the uncentered second moment,
Peng and Wu~\cite[Theorem~2]{PW} prove an \(\Omega(n^3/\log^2 n)\) membership lower bound
at constant accuracy. Part~2 of Theorem~\ref{thm:G} tracks the accuracy \(u\) and allows
exact sections, normal lengths and adaptive projections.

For randomized volume estimation, Rademacher and Vempala~\cite[Theorem~2]{RV}
proved an \(\Omega(n^2/\log n)\) bound at small constant relative error
and success \(1-1/n\). Repetition and the median convert success \(2/3\)
to this guarantee at a cost of \(O(\log n)\) repetitions.
Vempala~\cite[Corollary~1.3]{Vempala} obtained an
\(\Omega(n^2/\log^2 n)\) bound for producing a volume interval of ratio
at most two at success \(2/3\), using a construction that also gives lower bounds for
optimization and sampling. For example, a relative estimate with
\(\varepsilon\le1/3\) gives such an interval by dividing the estimate
by \(1+\varepsilon\) and \(1-\varepsilon\) for the two endpoints.
For polytopes with polynomially many facets,
Peng and Wu~\cite[Theorem~1]{PW} prove throughout our accuracy range the bound
\[
 \Omega\!\left(\frac{n^{5/2}}{\eps\log^2(n/\eps)}\right).
\]
There the volume encodes a bilinear interaction
between hidden shifts. Here the parameter is the intensity of a random
collection of constraints. At fixed \(B\) the ratio of our lower bound
\eqref{eq:A1} to this earlier bound, ignoring constants, is
\(\sqrt n/(\varepsilon L^{14})\). The facet budgets differ. With a
polynomial budget depending on \(\theta\), Theorem~\ref{thm:D} gives
\(\Omega_{B,m,\theta}(n^{3-\theta}/(\varepsilon^2 L^7))\) for fixed
\(0<\theta\le1/100\). It does not assert that the degree of the polynomial
in~\cite{PW} suffices for every \(\theta\).

Cornelissen, Apers and Gribling~\cite[Theorem~4.6 in the preprint]{CAG} study the
high-precision limit at fixed dimension \(d\). Their randomized membership lower bound has
exponent \(2(d-1)/(d+3)\) in \(1/\varepsilon\), with constants allowed to depend on \(d\). For
instance, \(d=13\) gives exponent \(3/2\). Taking a Cartesian product with a known ball in the
remaining coordinates preserves relative volume error and costs at most one original
membership test per query. Thus even a fixed-dimensional lower bound can give cubic cost along
the sequence \(\varepsilon=n^{-2}\). Theorem~\ref{thm:A} gives a joint dimension and accuracy
bound throughout the stated range, including constant error.

Eldan~\cite[\S\S2--3]{Eldan} used Poisson deletions from a ball and weak correlation of
survival at separated points to compare laws of uniform samples. His explicit construction
in \S3 calibrates the radial profiles of inclusion probabilities.
We use these ideas in \S\ref{sec:C} and \S\ref{sec:G}. An adaptive
membership algorithm can revisit a region where it has already found a cut. To bound what it
learns, we keep the conditional law of all unobserved constraints and estimate the measure of
the union of the regions it examines. This requires a geometric restriction on the locations
selected by the algorithm.

\subsection{Proof overview}

There are two independent sources of randomness. The slabs in \eqref{eq:A3}
make points hard to reach. A Poisson collection of additional constraints
makes the volume hard to estimate. We explain why both are needed.

\paragraph{Reaching a direction.}
For a fixed direction at radius \(r_0\), the expected number of slab
violations is of order \(\mu=n/(100 L^3)\). After a full pass it is zero.
One cannot apply a fixed-direction tail bound to the algorithm's output.
Instead we track a smooth signed test, positive in expectation initially
and nonpositive after a pass. Its conditional expectation is a martingale
for each fixed direction.

To choose the direction after seeing the transcript, evaluate the test
from a Gaussian perturbation of it. A change of measure pays for the
choice of the mean of that Gaussian. Two features keep the cost small.
First, a Fourier cutoff and a different moment at each Hermite order
allow a precision of order \(L^7\) through first disclosure. Second,
at disclosure a row can matter to at most one of the separated directions.
We select it with independent noise before raising the precision for later
observations of this row. For \(m\) directions the resulting fluctuation
is at most a constant times \(L^{7/2}\sqrt{mq}+m L^7\).
Comparing with the initial value of order \(mn/L^3\) gives \eqref{eq:A5}.

\paragraph{Learning from a direction.}
Write \(p_0\) for the violation probability of one Poisson cut at a unit
vector. We change the mean number of violations there from
\(\nu\asymp_B n/L^3\) to \(\nu+8\varepsilon\). The logarithms of the two
expected volumes then differ by at least \(7\varepsilon\). At each point
passing the slabs, disclose all violated cuts. Repetition has zero additional
cost in relative entropy. An exact line section needs only the cuts
violated at the two endpoints of the barrier chord.

For example, moving inwards by \(1/a^2\) can increase our bound on the
number of accessible neighborhoods by a factor \(e^4\). We choose the
radial slope so that the exposed probability per neighborhood decreases
by at least a factor \(e^{512}\) per layer, up to a common constant.
This permits us to add the costs over depths. The resulting entropy bound is
\[
    O_B\!\left(\frac{qL^{13}}{n^2}\right)
    O_B\!\left(\frac{\varepsilon^2}{\nu}\right)
    =O_B\!\left(\frac{\varepsilon^2 qL^{16}}{n^3}\right).
\]
Thus a constant advantage in distinguishing the volumes requires the
number of queries in \eqref{eq:A1}.

Theorems~\ref{thm:A}--\ref{thm:C} form the main argument. The packing
and simulation in Theorem~\ref{thm:B} give the volume lower bound in
\S\ref{sec:C}. Adjustable cuts in \S\ref{sec:D} then make the moments
identical. Two extensions build on this construction. Random maxima of
linear forms control the number of facets in \S\ref{sec:E}, giving the
design bound in \S\ref{sec:F}. Conditioning on samples in \S\ref{sec:G}
and on lengths in \S\ref{sec:H} leads to the joint bound of
Theorem~\ref{thm:joint}. The matrix tasks in Theorem~\ref{thm:G} use a
separate argument starting in \S\ref{sec:H.3}. Appendix~\ref{app:checks}
describes the finite checks.

\section{Gaussian slabs and noisy directions}\label{sec:A}

We begin the proof of Theorem~\ref{thm:B}. In \S\S\ref{sec:A}--\ref{sec:B} the letter \(m\)
counts target directions, independently of the moment degree used later. We need only
\(1\le m\le q\), since a packing of at most \(2q\) directions has a subpacking of at most
\(q\) directions retaining at least half its size.

\subsection{A signed test for reaching the shell}\label{sec:A.1}

Fix the private seed and expand a first-failure query into binary tests, stopping at the
failure. The product structure of the resulting cells is the row-product property of
Rademacher and Vempala~\cite[Lemma~13]{RV}. Here each comparison or scalar observation
concerns a single row, so the rows remain conditionally independent even with adaptive
projections. A row with no exact observations is a Gaussian
conditioned to a convex cell \(E\). For a measured row one fixes the observed orthogonal
coordinates and restricts the remaining Gaussian to a convex cell. These assertions follow by
induction, since the next test is known at the history and conditioning on a Gaussian
coordinate uses orthogonal factorization. We give the details for real observations in
\S\ref{sec:B.1}.

For a row law \(\pi\) and unit vector \(u\), we want a quantity with positive initial
expectation which becomes nonpositive if the row is known to satisfy \(Z\cdot u\le b=a/r_0\).
Smoothing an ordinary indicator would leave a positive error from each row near the threshold.
There are very many rows. Instead use the following function, which changes sign after
smoothing exactly at \(b\). Write
\[
 \rho=\frac b{\sqrt{1+b^2}},\quad \sigma=\frac1{\sqrt{1+b^2}},\quad
 d(y)=b(y/\rho-b),\qquad
 h(y)=\tfrac13(d(y)-2)\exp(-(d(y)-4)^2/2).
\]
Then \(|h|\le1\), since \((|w|+2)e^{-w^2/2}\le3\) for \(w=d(y)-4\). With an independent
standard normal \(g\), set
\[
 f_\pi(u)=\mathbb E_{Z\sim\pi,g} h(\rho\,u\cdot Z+\sigma g),\qquad
 R_\pi(u)=\big(\mathbb E_{Z\sim\pi,g} h(\rho\,u\cdot Z+\sigma g)^2\big)^{1/2}.
\]
If \(t=b(z-b)\), completing the square gives
\begin{equation}\label{eq:A6}
    \mathbb E_g h(\rho z+\sigma g)
       =\frac{t}{6\sqrt2}\exp(-(t-4)^2/4).
\end{equation}
Indeed \(d(\rho z+\sigma g)=t+g\). Multiplication by the exponential in \(h\) gives a Gaussian
with mean \((t+4)/2\) for this variable. It follows that \(f_\pi(u)\le\Pr_\pi(Z\cdot u>b)\).
Initially, with \(\pi=\gamma_n\),
\begin{equation}\label{eq:A7}
 f_{\gamma_n}(u)=\frac{\varphi(b)}{6\sqrt2\, b}
      \int_{\mathbb R} t \exp\!\left(-4+t-
                 (1/4+1/(2b^2))t^2\right)\,dt\asymp\bar\Phi(a).
\end{equation}
The integral equals \(e^{-4+1/(4c)}\sqrt{\pi/c}/(2c)\) for \(c=1/4+1/(2b^2)\), where \(\pi\)
inside the square root is the circular constant. Also \(b-a=O(1/a)\), so \eqref{eq:A4} gives
the comparison. Thus the initial sum over all rows and \(m\) directions is at least
\(c_1m\mu\).

For fixed directions each \(f_\pi(u)\) evolves as a martingale when the law of the row is
updated. The directions we seek, however, are chosen after seeing the responses. The next
lemma will replace a direction by one noisy observation of it, at an entropy cost tied to the
amount known about a row. The replacement is linear in the row law so that it too gives
martingale updates. We can use noisier directions in calculations about rows for which very
little has been learned.

\subsection{Estimation from a noisy direction}\label{sec:A.2}

For a nonnegative integer \(k\) we use the symbol \(H_k(z)\) for the symmetric tensor of
Gaussian Hermite polynomials specified by
\[
       e^{v\cdot z-\|v\|^2/2}
           =\sum_{k\ge0}\langle H_k(z),v^{\otimes k}\rangle/k! .
\]
The same letter denotes the scalar polynomial in dimension one. The norm of a tensor is its
Euclidean norm over all ordered indices, denoted by \(\|\cdot\|_F\). We include the estimates
needed below.

If \(V\) is a symmetric tensor of order \(j\) and \(G\) is standard Gaussian, then
\begin{equation}\label{eq:A8}
 \mathbb E\langle V,H_j(G)\rangle^2=j!\|V\|_F^2,\qquad
 \|\langle V,H_j(G)\rangle\|_{2p}
       \le (2pj)^{j/2}\|V\|_F,\quad p\ge1\text{ an integer},\ j\ge1.
\end{equation}
Here \(\|\cdot\|_{2p}\) is the probability norm. To see this, multiply the generating
functions for the \(2p\) copies and take expectation. The answer is the exponential of the sum
of pairwise inner products of their arguments. Coefficient extraction pairs the \(2pj\) slots,
always across copies. For two copies there are \(j!\) terms all equal to \(\|V\|_F^2\). For
\(2p\) copies there are at most \((2pj)^{pj}\) terms. Each contraction in absolute value is at
most \(\|V\|_F^{2p}\). Sum a paired index by Cauchy--Schwarz in the two factors containing it,
replacing them by their respective square-sum norms in that index. Iterate until no index
remains. The same generating functions give orthogonality of different orders.

Let \(\beta=\sqrt\rho\) and \(\delta=\sqrt{1-\beta^2}\). We split the smoothing in
\eqref{eq:A6} into two steps. Given \(Z\sim\pi\), the law of \(\widehat Z=\beta Z+\delta G\)
with a fresh standard normal vector \(G\) has density \(g_\pi\) relative to \(\gamma_n\). This
step is important when the row law is supported on an affine space. For unit \(u\),
\[
       f_\pi(u)=\mathbb E[g_\pi(X)h(\beta\,u\cdot X+\delta g)]
\]
with \(X,g\) independent standard normals, and the corresponding formula with \(h^2\) gives
\(R_\pi(u)^2\). The identity follows from \(\beta^2=\rho\) and
\(\delta^2(1+\beta^2)=\sigma^2\).

We allow any density \(0\le g_*\le e^K\) of mass at most one relative to
\(\gamma_n\), and write \(f_*,R_*\) for the two preceding expressions with this density.
We need subprobabilities because we will integrate over a set of rare outcomes
\emph{before} estimating a polynomial. Throughout this subsection \(b\ge1\) may vary.
Put \(A_b=1+b^2\), fix \(D_0=100(F+3)\) (or any larger constant), and take
\(K\ge\max(A_b,L)\). We will use
\[
             s=C_2 K A_b L,\qquad J=\lceil C_1(K+A_b L)\rceil ,
\]
where \(C_1,C_2\) are sufficiently large in terms of \(D_0\).
The choice of precision \(s\) matters because shifting a Gaussian of covariance
\(I_n/s\) to a unit vector costs \(s/2\) in relative entropy.

\begin{lemma}[Noisy directions]\label{lem:noisy}
There is a polynomial \(Q_*\) of degree at most \(J\), linear in \(g_*\), with the
following properties. For every unit \(u\), let \(W=u+G/\sqrt{s}\), where \(G\)
is standard Gaussian. Uniformly in the stated densities,
\begin{equation}\label{eq:A11}
 \begin{split}
 |\mathbb E Q_*(W)-f_*(u)|&\le n^{-D_0},\qquad
                   \|Q_*(W)\|_2\le2,\\
 \Pr\big\{|Q_*(W)-f_*(u)|>R_*(u)/50+3n^{-D_0}\big\}&\le n^{-D_0}.
 \end{split}
\end{equation}
\end{lemma}

The main issue is the simultaneous control of many orders of differentiation. An
error bound proportional to \(R_*\) is useful when nearly all directions have very
small contributions. We keep this factor at low orders. At high orders we need
only an absolute error, and a cutoff in Fourier frequency gives it at the same
precision. The cutoff is made in one dimension, before taking any derivatives.

\begin{proof}
Write \(h(y)=\int e^{ity}\,d\chi(t)\), with the inverse Fourier normalization
included in the complex measure \(\chi\). Indeed, \(d(y)-4=\sqrt{A_b}\,y-b^2-4\),
and \(h\) is a translate and rescaling of \((w+2)e^{-w^2/2}/3\). The Gaussian
Fourier formula and its first derivative give
\[
     |d\chi(t)|\le C(1+|t|/\sqrt{A_b})e^{-t^2/(2A_b)}\,dt/\sqrt{A_b}.
\]
Let \(h_T\) retain only \(|t|\le T=C_0\sqrt{A_b L}\). Choose \(C_0\) so that
\(\|h_T-h\|_\infty\le n^{-30D_0}\). For real \(v\) define
\begin{equation}\label{eq:A9}
 F_*(v)=\int_{-T}^T
  \mathbb E\!\left[g_*(X)
     \exp\!\left(it\beta v\cdot X+\tfrac{t^2}2(\beta^2\|v\|^2-1)\right)\right]d\chi(t).
\end{equation}
This function is real by conjugate symmetry. On the unit sphere it gives \(f_*\)
with \(h_T\) in place of \(h\), since the exponential includes the characteristic
function of \(\delta g\). Its expansion at zero converges with all derivatives
on compact sets, by the generating function and Gaussian exponential moments.

Let \(P_*\) be that expansion through degree \(J\). Replace \(v^{\otimes j}\)
in each term by \(s^{-j/2}H_j(\sqrt{s}\,v)\) to form \(Q_*\). Translation in
the generating function yields
\begin{equation}\label{eq:A10}
 Q_*(W)=P_*(u)+\sum_{j=1}^J
  \frac{\langle D^jP_*(u),H_j(G)\rangle}{j!\,s^{j/2}},
 \qquad \mathbb E Q_*(W)=P_*(u).
\end{equation}
We estimate the derivatives at \(u\), so we never need a convergent infinite
expansion at the noisy argument \(W\).

\paragraph{Two derivative bounds.}
For a symmetric tensor \(V\) of order \(k\) and norm at most one, we have
\[
  \big(\mathbb E\,g_*(X)\langle V,H_k(X)\rangle^2\big)^{1/2}
                          \le (C\sqrt{K+k})^k .
\]
For \(k=0\) use the mass bound. Otherwise use H\"older with
\(l=\max(2,\lceil K/k\rceil)\), \(\|g_*\|_{l/(l-1)}\le e^{K/l}\)
and \eqref{eq:A8}. Differentiating the exponential in \eqref{eq:A9} \(j\)
times at \(u\) multiplies it by
\[
                  (it\beta)^j H_j(X-it\beta u).
\]
To check this, expand the quotient of the exponentials at \(u+v\) and \(u\)
in the argument \(it\beta v\) of the generating function. Translation of the
tensor gives a sum over \(0\le l\le j\), with coefficients
\(\binom jl(-it\beta)^l\) and tensors
\(\operatorname{Sym}(u^{\otimes l}\otimes H_{j-l}(X))\), where
\(\operatorname{Sym}\) averages over index permutations. Testing against a
unit tensor leaves a contraction of norm at most one in order \(j-l\).
Consequently, taking absolute values inside the integral gives
\begin{equation}\label{eq:A12}
       \|D^j F_*(u)\|_F
           \le \big[C T(\sqrt{K+j}+T)\big]^j,\qquad j\ge1.
\end{equation}

For low orders integrate in \(t\) first. In the term indexed by \(l\), the
factor \((it)^{j+l}\) times the exponential integrates to
\[
       \delta^{-j-l}\mathbb E_g
                [H_{j+l}(g)h_T(\beta\,u\cdot X+\delta g)] .
\]
This follows by integrating the scalar Hermite generating function against
\(e^{it\delta g}\). Cauchy--Schwarz with weight \(g_*(X)\) gives one factor
\(R_T\le R_*(u)+n^{-30D_0}\) from \(h_T\). In the other factor \(g\)
is independent of \(X\), so the squared norm of \(H_{j+l}(g)\) is
\((j+l)!\). Bounding \(\beta\) by one gives
\[
 \|D^j F_*(u)\|_F\le R_T\sum_{l=0}^j\binom jl\delta^{-j-l}
     \sqrt{(j+l)!}\,(C\sqrt{K+j})^{j-l}.
\]
Since \(\delta^{-1}\le C\sqrt{A_b}\) and
\((j+l)!\le j!(2j)^l\), the binomial theorem gives
\begin{equation}\label{eq:A13}
 \|D^j F_*(u)\|_F\le R_T\sqrt{j!}
       \big[C\sqrt{A_b}\,(\sqrt{K+j}+\sqrt{A_b j})\big]^j .
\end{equation}
Here the factor from \(A_b j\) pays for differentiating the quadratic
term in the exponential. It is important to keep \(j\) in this factor.

\paragraph{Truncation in polynomial degree.}
In \eqref{eq:A10}, replacing \(D^j P_*\) by \(D^j F_*\) for all
\(0\le j\le J\) costs at most \(n^{-20D_0}\) in total \(L^2\) norm.
Indeed the coefficient tensor of degree \(\ell\) in \eqref{eq:A9} has norm
at most \(C e^{K/2}T^\ell/\sqrt{\ell!}\), by \eqref{eq:A8} and
\(\mathbb E g_*^2\le e^K\). After \(j\) derivatives, contraction at \(u\),
division by \(j!\) and evaluation against \(s^{-j/2}H_j(G)\), multiply
this bound by at most \(\binom{\ell}{j}(\ell/s)^{j/2}\).
Thus the total cost is at most
\[
 C e^{K/2}\sum_{\ell>J}
      \frac{T^\ell}{\sqrt{\ell!}}(1+\sqrt{\ell/s})^\ell
 \le C e^{K/2}\sum_{\ell>J}
      \left(\frac{\sqrt e\,T}{\sqrt{\ell}}+
                    \frac{\sqrt e\,T}{\sqrt s}\right)^\ell .
\]
The base is at most \(1/4\) by the choices of \(C_1,C_2\), and
\(J\ge C_1\max(K,L)\). This also proves the required bias bound.

\paragraph{Choosing the moment at each order.}
Let \(Z_j\) denote the \(j\)-th summand with \(F_*\) in place of \(P_*\).
For \(1\le j\le L\) use \(p_j=\lceil 4D_0 L/j\rceil\). By
\eqref{eq:A8} and \eqref{eq:A13},
\[
 \|Z_j\|_{2p_j}
   \le R_T\left[C\sqrt{p_j A_b(K+j+A_b j)/s}\right]^j
   \le R_T\,1000^{-j}.
\]
Indeed \(p_j j=O_{D_0}(L)\), \(K\ge A_b\), and \(C_2\) can be increased.
Markov's inequality at \(R_T\,200^{-j}\) costs at most
\(5^{-2jp_j}\) per order, with zero terms omitted. For \(j>L\) use
\eqref{eq:A12} instead, giving
\[
       \|Z_j\|_2\le
       \left[C T\sqrt{(K+j+T^2)/(sj)}\right]^j
       \le e^{-20D_0 j}.
\]
Here \(T^2=O_{D_0}(A_b L)\) and \(j>L\) imply
\(T^2(K+j+T^2)/j=O_{D_0}(K A_b L)\).
The sum at these orders and the polynomial truncation error together
have \(L^2\) norm at most \(n^{-18D_0}\). Apply Markov at \(n^{-D_0}\)
and sum the low-order thresholds. The triangle inequality also bounds
the full \(L^2\) norm in \eqref{eq:A11}. This proves the lemma.
\end{proof}

\paragraph{Why this precision is needed.}
The probability guarantee in \eqref{eq:A11}, uniformly over the allowed
densities and directions, requires \(s=\Omega(K A_b L)\) for any estimator
given \(g_*\) and a single \(W\).
To see this, condition a standard Gaussian row on the rectangle
\[
       4\le b(Z_1-b)\le 17/4,\qquad
       \sqrt K/4\le Z_2\le\sqrt K/3 .
\]
Its probability is at least \(c(\sqrt K/b)e^{-5K/9}\ge e^{-K}\)
for large \(n\), by the minimum density in each interval and \(b^2\le K\).
Thus for the conditioned law \(\pi\), smoothing gives \(g_*=g_\pi\le e^K\)
by conditional averaging. At \(u=e_1\), \eqref{eq:A6} gives
\(f_\pi(u)>0.45\). Take \(v=e_1\cos t-e_2\sin t\) with
\(t=20/(b\sqrt K)\). Throughout the rectangle
\(b(v\cdot Z-b)\le17/4-5\sin(t)/t<0\), so \(f_\pi(v)\le0\).
Since \(R_\pi\le1\), thresholding the estimate at \(1/4\) distinguishes
the two means of \(W\) with error at most \(n^{-D_0}\).
For equal priors the optimal error is
\(\bar\Phi(\sqrt{s}\|u-v\|/2)\), by comparing the two Gaussian densities.
Now \eqref{eq:A4} and \(\|u-v\|\le t\) give the stated necessity.
This calculation concerns uniform estimation from one noisy direction.
It does not determine the optimal logarithmic factor for volume.

\subsection{One relevant direction per row at first disclosure}\label{sec:A.3}

Put \(\tau=N^{-1}n^{-D_0}\). For any convex cell \(E\) of Gaussian probability at least
\(\tau\), take \(\pi=\gamma_n(\cdot\mid E)\) and \(m_E=\mathbb E_\pi Z\). For any unit vector
\(v\),
\begin{equation}\label{eq:A14}
   \|m_E\|\le\sqrt{2\log(1/\tau)},\qquad
   \mathbb E_\pi e^{t v\cdot(Z-m_E)}\le e^{t^2/2}.
\end{equation}
The first bound follows by applying Jensen to \(e^{m_E\cdot Z}\) on \(E\). For the second we
give the log-concavity argument. A log-concave function remains log-concave on integrating out
a variable. For two sections with positive finite integrals \(I_0,I_1\), let \(x_i(s)\) be the
inverse distribution functions of the two normalized sections for \(0<s<1\). Write their
densities as \(p_i\). At the interpolated argument \((1-\lambda)x_0+\lambda x_1\) the
interpolated section has value at least \((I_0p_0(x_0))^{1-\lambda}(I_1p_1(x_1))^\lambda\).
The derivative of the argument is \((1-\lambda)/p_0(x_0)+\lambda/p_1(x_1)\), at least
\(p_0(x_0)^{\lambda-1}p_1(x_1)^{-\lambda}\). Integrate for \(s\) in compact subintervals of
\((0,1)\) and pass to the limit. Positive one-dimensional log-concave densities are continuous
in the interior of their interval of positivity, which suffices for this change of variables.
Zero integrals give the trivial inequality. Apply this successively to the Gaussian density
times \(\mathbf{1}_E(z+tv)\). Hence the log of \(\gamma_n(E-tv)\) lies below its tangent at
zero. Completing the square gives the second inequality in \eqref{eq:A14}.

\begin{lemma}[Direction of a conditional mean]\label{lem:angle}
For a convex cell of Gaussian measure at least \(\tau\), there is a constant \(C\) depending
only on \(F\) such that
\begin{equation}\label{eq:A15}
        R_\pi(u)>n^{-D_0}
        \quad\Longrightarrow\quad m_E\ne0,\qquad
         \left\|u-\frac{m_E}{\|m_E\|}\right\|\le C/L .
\end{equation}
\end{lemma}
\begin{proof}
Let \(Y=\rho\,u\cdot Z+\sigma g\). A value \(R_\pi(u)>n^{-D_0}\) requires conditional
probability at least \(n^{-2D_0}/2\) for the event
\(\mathcal E=\{|d(Y)|\le C_4\sqrt L\}\), by the decay of \(h^2\) for sufficiently large
\(C_4=C_4(F)\). On this event \(Y\ge \rho(b-C_4\sqrt L/b)\). The second inequality in
\eqref{eq:A14}, also valid for \(Y-\rho m_E\cdot u\), implies \(m_E\cdot u\ge b-C_5\sqrt L\).
To control the transverse component, take \(v\perp u\) a unit vector parallel to that
component if nonzero. Under the original Gaussian law, \(Y\) is independent of \(v\cdot Z\),
and
\[
      \Pr(\mathcal E)\le \bar\Phi(\rho(b-C_4\sqrt L/b))
                                      \le N^{-1}n^{C_6}
\]
by \eqref{eq:A3}--\eqref{eq:A4}. Thus under the conditional law the event \(\mathcal E\)
together with \(|v\cdot Z|>C_7\sqrt L\) has probability at most \(n^{-2D_0}/8\) by dividing
the corresponding unconditional probability by \(\tau\) and choosing \(C_7\) large. By
\eqref{eq:A14} we can choose \(C_7\) so that also \(\Pr_\pi(|v\cdot(Z-m_E)|>C_7\sqrt L)\le
n^{-2D_0}/8\). Consequently \(|v\cdot m_E|\le2C_7\sqrt L\). Normalization gives
\eqref{eq:A15}, using \(a=L^{3/2}\). The transverse estimate is needed for this angular scale.
\end{proof}

Choose \(C_F\) in \eqref{eq:A5} sufficiently large that \(C/L\le\omega/4\). For \(m\le q\)
unit vectors \(u_j\) separated by \(\omega\), at most one has \(R_\pi(u_j)>n^{-D_0}\). If
there is one, its score \(m_E\cdot u_j\) exceeds every other score by at least
\(\|m_E\|\omega^2/4\), by comparing squared distances to the normalized mean. We will use two
consequences.

\begin{itemize}
\item While a cell is convex and has measure at least \(\tau\), the sum of the \(R_\pi(u_j)\)
is at most \(1+m n^{-D_0}\).
\item Just after the first disclosure of a row, retain the index maximizing \(m_E\cdot
W^0_j\), breaking ties by index. Use \(W^0_j=u_j+G^0_j/\sqrt{s_0}\) with independent standard
Gaussian vectors \(G^0_j\) and \(s_0=8C_2 L^4 A_b\asymp L^7\). When \eqref{eq:A15} selects a direction,
the chance that it loses is at most \(2m\exp(-c s_0\omega^4)\) by the score gap. In either
case the expected sum of the absolute \(f_\pi\)'s discarded at this transition is \(O(m
n^{-D_0})\), since \(|f_\pi|\le R_\pi\).
\end{itemize}

One auxiliary list \(W^0\) will be used throughout for selection. The proof will also use an
independent list \(W\) for estimation. The tree sees neither list. At any fixed transcript the
prior and each product shift make the selector and estimator independent, and we bound only
the signed sum averaged over the selector after averaging over the estimator. We retain a
row's chosen index in every subsequent calculation. Selection error is charged once, before
the conditional distribution of the row can become highly concentrated.

\section{Adaptive angular packing}\label{sec:B}

\subsection{Row laws and the cost of conditioning}\label{sec:B.1}

Call a row new through its first reported failure, including that test. All other tests or
exact measurements on the row are called subsequent observations. Fix the seed. The following
modified experiment prevents any new row from being conditioned on too small a cell. For a
binary test of a new row with current cell \(E\), consider both prospective subcells.

\begin{itemize}
\item If both have Gaussian measure at least \(\tau\), carry out the test and intersect \(E\)
with the observed outcome.
\item Otherwise report the more probable outcome, using a fixed rule at equality, without
inspecting the row or changing \(E\).
\end{itemize}

For subsequent observations make no modification. Omitted tests convey no further information
about the array. A first disclosure, including one caused by a deterministic report, leaves
the row in a cell of measure at least \(\tau\).

Count a discrepancy whenever a deterministic report differs from the result the actual row
would give. The expected number of discrepancies is at most \(4Nq\tau\). Indeed fix one row,
the other rows and the seed. Up to the first reported failure in this row, only one
continuation from each of its tests permits another new test on the row. Follow that
continuation as long as possible. Each omitted test contributes at most \(\tau\) in
\emph{unconditional} Gaussian measure of that row, since the restrictions from earlier performed
tests on this path make up exactly its current cell. There are at most \(4q\) such tests on
the path. Integrate and sum over rows. This argument also works when exact values from other
rows affect the choices. A policy may be completed by valid arbitrary actions on otherwise
inconsistent histories.

Except with probability \(4q n^{-D_0}\) the modified history agrees with the true one.
Moreover, except with probability at most \(4q n^{-D_0/2}\), the expected number of
discrepancies \emph{conditional on the final modified history} is at most \(n^{-D_0/2}\), by
Markov. Write \(\pi_i^*\) for the final row laws. For any separated list of \(m\) accepted
directions in the shell, choose one passing full test for each. A violation of
\(Z_i\cdot u_j\le b\) requires a discrepancy at the positive sign test of that row at that
point. These tests are distinct for distinct pairs. By \eqref{eq:A6}, for any choices
of subsets \(S_i\subseteq\{1,\ldots,m\}\), on the latter event of high probability we have
\begin{equation}\label{eq:B1}
        \sum_i\sum_{j\in S_i} f_{\pi_i^*}(u_j)
          \le\sum_{i,j}\Pr_{\pi_i^*}(Z_i\cdot u_j>b)
          \le n^{-D_0/2}.
\end{equation}
The statement is simultaneous in the lists and subsets. In particular it controls the terminal
sum when we retain only one direction for each disclosed row.

\paragraph{Accounting for the observations after disclosure.}
Given any history, an individual row law has an orthogonal decomposition into a known vector
\(m\) in the space of measured directions of dimension \(d\), and an independent remaining
standard Gaussian on the complement conditioned on a cell of Gaussian probability \(r>0\).
Here \(m\) denotes the observed component only. We use
\[
                 I=-\log r+\|m\|^2/4+d\log(1/\delta).
\]
The density \(g_\pi\) in \S\ref{sec:A.2} satisfies
\begin{equation}\label{eq:B2}
                         0\le g_\pi\le e^{2I}.
\end{equation}
On the unmeasured space the density bound \(1/r\) survives Gaussian smoothing since the
Gaussian is invariant. On the measured space the smoothed law is Gaussian with mean \(\beta
m\) and covariance \(\delta^2 I_d\). Its relative density is bounded by
\(\delta^{-d}\exp(\|m\|^2/2)\) by completing the square. This proves \eqref{eq:B2}. Initially
and through first disclosure \(d=0\) and \(I\le\log(1/\tau)\le L^3\).

At a subsequent observation charge \(c_t=(I_{\mathrm{after}}-I_{\mathrm{before}})_+\) to the
observed row. Let its running total \(J_i\) start at its value of \(I\) at first disclosure
and increase by these charges. Thus always \(I\le J_i\) afterwards. All statements about
conditional laws here can be restricted to histories of full probability.

\begin{itemize}
\item For a binary test \(c_t=-\log p_t\), where \(p_t\) is the conditional probability of the
observed answer. The other row laws do not change, and the measured coordinates stay fixed.
\item \begin{samepage}For a projection, subtract the known part and normalize the direction in the residual
space, ignoring a redundant request. Let \(z\) be its value. Writing \(r(z)\) for the measure
of the previous cell on the remaining space in this slice, the density of \(z\) is
\(\varphi(z)r(z)/r\). The new law on the residual space is the Gaussian conditioned on the
slice. In particular the full posterior remains a product, by successive disintegration of a
single factor with the new direction fixed by the history. Now \(I\) changes by
\(\log(r/r(z))+z^2/4+\log(1/\delta)\).
Consequently \(\mathbb E(e^{c_t}\mid\text{history})\le 1+\sqrt2/\delta\), since the ratio
cancels in the integral and \(\mathbb E e^{g^2/4}=\sqrt2\).\par\end{samepage}
\end{itemize}

There are at most \(4q^2\) subsequent binary tests, since at most \(q\) rows are disclosed,
and at most \(q\) exact requests. Uniformly at any subsequent observation,
\(\Pr(c_t>k\mid\text{history})\le C(1+\delta^{-1})e^{-k}\) for \(k>0\), using the two possible
outcomes in the binary case. In particular, except with probability \(o(n^{-20})\) every such
charge is at most \(L^3\).

We will need two further bounds which hold together except with probability \(O(n^{-D_0})\),
\begin{equation}\label{eq:B3}
       \sum_{\mathrm{subsequent}} c_t\le C_F' q L,\qquad
       \sum_{\mathrm{new}} p_t^+\le C_F'(q+L),
\end{equation}
where \(p_t^+\) is the conditional probability of a reported failure at a new-row test. To
avoid conflict with \eqref{eq:A5}, constants denoted by \(C_F'\) in estimates may be
increased.

For exact requests multiply the displayed conditional bounds on \(e^{c_t}\) and use
exponential Markov, giving \(q\log(1+\sqrt2/\delta)+D_0 L\) with failure at most \(n^{-D_0}\).
For subsequent binary tests multiply the ratios of alternative answer probabilities to actual
answer probabilities at just these tests. Take alternative probabilities \(1/(8q)\) for a
failure and \(1-1/(8q)\) for a pass. This product is a nonnegative supermartingale starting at
one, since each factor has conditional expectation at most one, including at deterministic
outcomes. The product of the numerators is at least \((8q)^{-q}(1-1/(8q))^{4q^2}\), since at
most \(q\) tests fail. Markov at \(n^{D_0}\) gives the required bound on the sum of negative
log denominators. For the second estimate in \eqref{eq:B3}, if \(U_t\) is the failure
indicator, then \(\mathbb E[\exp(p_t^+/2-U_t)\mid\text{history}]\le1\), by the Bernoulli
formula. Multiply these bounds and use \(\sum U_t\le q\). This proves \eqref{eq:B3} without
assigning information cost to the precision of an exact scalar.

\subsection{Two martingale estimates and a change of measure}\label{sec:B.2}

We separate the two kinds of updates. Before disclosure, the number of comparisons can be
superpolynomial, but at most one failure ends each list. After disclosure we group all the
updates on one row at a given precision into an interval. Only the final change on each
interval will enter the estimate.

First fix all arguments \(w\) of the polynomials, including those used for selection. The
transcript alone is random. At a fixed \(K,w\), write \(Q_\pi(w)\) for the polynomial in
\eqref{eq:A10} formed from \(g_\pi\). Its coefficients are defined for every posterior
encountered here, including those with density bound larger than \(e^K\). The latter bound is
needed for accuracy, whereas the martingale identity uses only integrability. At every
observation of one row, the conditional average of its posterior density after the observation
is the density before it. Therefore the same holds for \(Q_\pi(w)\), including for real
observations. For the latter, integration commutes with each of the finitely many polynomial
moments by integrability under the current law.

\paragraph{Compensating first failures.}
Consider a sum \(S\) of changes at new-row tests of a scalar martingale, using only tests at
which both prospective child values lie in \([-3,3]\). The decision to use the test is made
before seeing its outcome. We have
\begin{equation}\label{eq:B4}
           \mathbb E e^{\lambda S}\le e^{C\lambda^2 q},
                       \qquad |\lambda|\le c .
\end{equation}
Indeed, a used change \(\Delta\) has conditional mean zero, magnitude at most six and
conditional second moment at most \(36p_t^+\). Thus \(\mathbb
E[e^{\lambda\Delta}\mid\text{history}]\le1+36\lambda^2 p_t^+\) for \(|\lambda|\le1/100\). At
an included, performed comparison, subtracting \(128\lambda^2\) in the exponent on failure
decreases this last expectation by at least \(p_t^+
e^{-6|\lambda|}(1-e^{-128\lambda^2})\ge36p_t^+\lambda^2\). Multiply the conditional
inequalities and use the bound \(q\) on failures. An omitted comparison contributes the factor
one, including when its deterministic report is a failure.

\paragraph{Interleaved intervals.}
For subsequent observations suppose we open intervals on individual rows. An interval is
allowed to pass through arbitrarily many tests of other rows. Each carries a martingale
starting at zero with absolute value bounded by seven, updated only on observations of its own
row, held fixed after closing. Let at most \(h_0\) intervals be opened, with at most one
interval updated at each observation. For the sum \(S\) of their final values we have
\begin{equation}\label{eq:B5}
         |S|\le 7h_0,\qquad
         \mathbb E e^{\lambda S}\le e^{C\lambda^2 h_0},
                          \qquad |\lambda|\le c .
\end{equation}
Indeed keep the product of \(1+\lambda Y_i\) for the interval values \(Y_i\), initially one.
Only one factor can change at a time. The product is a nonnegative martingale of mean one. Use
\(\log(1+z)\ge z-z^2\) for \(|z|\le1/2\).

\paragraph{Choosing the shifts after the transcript.}
To change the arguments after observing the history \(T\), suppose \(S(T,w)\) satisfies either
exponential bound for fixed \(w\), writing \(h_0=q\) in \eqref{eq:B4}. Choose a probability
measure \(P\) on the arguments, independent of the history. For a fixed \(\lambda\in(0,c]\),
Fubini and Markov give, except with probability \(2n^{-D_0}\) over \(T\), for both signs
\[
        \log\int e^{\pm\lambda S(T,w)}dP(w)
                        \le C\lambda^2 h_0+D_0 L .
\]
For \emph{every} \(P'\ll P\) of relative entropy \(\int\log(dP'/dP)\,dP'\le D_1\), Jensen
applied under \(P'\) to the exponential divided by \(dP'/dP\) now gives
\[
        \left|\int S(T,w)dP'(w)\right|
            \le C\lambda h_0+(D_0 L+D_1)/\lambda .
\]
For \(h_0>0\) take \(\lambda=\min(c,\sqrt{(D_0 L+D_1)/h_0})\) in advance. The result is bounded by
\begin{equation}\label{eq:B6}
            C(\sqrt{h_0(D_0 L+D_1)}+D_0 L+D_1).
\end{equation}
In \eqref{eq:B5} the bound can always be reduced to \(C\sqrt{h_0(D_0 L+D_1)}\) by also using
\(7h_0\). The case \(h_0=0\) in \eqref{eq:B5} is immediate. A list of \(m\) independent
centered Gaussians of covariance \(I_n/s\) shifted to have respective means \(u_1,\ldots,u_m\)
of norm one incurs relative entropy \(ms/2\), by the Gaussian density. This calculation has no
dimensional factor.

\subsection{Changes through first disclosure}\label{sec:B.3}

Fix \(1\le m\le q\). Use \eqref{eq:B4} for changes of the sum of the \(m\) polynomials
evaluated on a list \(W_j\), with \(K=8L^3\) throughout this part. At each performed test
include the change only if the two prospective sums are bounded in absolute value by three.
Use \eqref{eq:B6} with \(h_0=q\) and a centered Gaussian list of precision \(s_0=8C_2 L^4 A_b\), shifted to any separated unit list as above. This gives the bound
\begin{equation}\label{eq:B7}
                       C_F'(L^{7/2}\sqrt{mq}+m L^7)
\end{equation}
on the absolute expected change under the shift, except with probability \(2n^{-D_0}\) over the history.

We explain why this controls the sum of changes of the actual \(f_\pi(u_j)\) through first
disclosure, simultaneously for all lists. Fix any history satisfying \eqref{eq:B3} and any one
separated unit list. For a single cell covered by \eqref{eq:A11}, we have
\begin{equation}\label{eq:B8}
       |Q_\pi(W_j)-f_\pi(u_j)|\le R_\pi(u_j)/50+3n^{-D_0}
\end{equation}
except with probability at most \(n^{-D_0}\) under the shifted list. In particular the
\(L^2\) norm of a single polynomial under this shift is at most two. When \eqref{eq:B8} holds
for both children and all \(j\) at a new-row test, both child sums are in \([-3,3]\) by
\eqref{eq:A15}.

There can be many more than polynomially many tests. To account for them, write the realized
change of a sum as \((U_t-p_t^+)\) times the difference of its prospective child sums, with
\(U_t\) the failure indicator. This holds identically for the polynomial and for \(f_\pi\). An
omitted deterministic test has zero change. Thus at any performed test the error from omitting
unsafe polynomial updates, averaged over the shifted list, is at most
\[
            |U_t-p_t^+|\,4m\sqrt{2m n^{-D_0}}
\]
by Cauchy--Schwarz. Without the omission the expectation differs from the change of the
\(f_\pi\)'s by at most \(2m n^{-D_0}|U_t-p_t^+|\), by \eqref{eq:A10}--\eqref{eq:A11}. The sum of
the absolute multipliers is \(O_F(q+L)\) by \eqref{eq:B3}. This makes the combined error
\(o(1)\) uniformly on each such history for each separated list. The uniformity of
\eqref{eq:B6} accounts for the choice of directions after the history.

\subsection{Repeated comparisons and exact projections}\label{sec:B.4}

A row now has a single target, selected with noise independent of the
one used to estimate its changes. We need only the signed change averaged
over this selection. For an exact projection, even unlikely outcomes
enter the conditional mean. We group the costly outcomes into a single
subprobability before bounding their contribution.

Group a disclosed row's subsequent observations by the value of \(J_i\) \emph{before} an
observation. Use levels \(k=2^j L^3,\ j\ge0\). The first covers \([0,2L^3)\), the others
\([k,2k)\). Each row visits each level in at most one interval. By \eqref{eq:B3}, except on
the indicated exceptional histories, the counts of intervals are bounded by
\begin{equation}\label{eq:B9}
       h_k=q\quad(k=L^3),\qquad
       h_k=\lfloor C_F' qL/k\rfloor\quad(k\ge2L^3).
\end{equation}
For the second bound, each such visit requires at least \(k-L^3\ge k/2\) in subsequent charges
to that row. Choose \(C_F'\) large enough. There are at most \(O_F(L)\) levels with positive
caps. Impose these caps in the order of entry, ignoring additional intervals even on
exceptional histories. The actual counts \(\mathcal N_k\) on the good histories also satisfy
\begin{equation}\label{eq:budget}
                         \sum_{k>L^3} k \mathcal N_k\le C_F' q L .
\end{equation}
Indeed the levels above the first visited by a given row sum to at most twice its
largest such level. That level costs at least half its value in subsequent charges.
Sum over rows and use \eqref{eq:B3}. This sharper accounting will also be useful
when the slab threshold is smaller.

For a disclosed row \(i\) choose \(j_i\) by the last rule of \S\ref{sec:A.3} at its first
disclosure, using an auxiliary list \(W^0\). In its subsequent intervals use
\(Q_\pi(W_{j_i})\) with \(K=8k\), \(s=C_2 K A_b L\) at the current level. Recall that the query
tree uses neither list. Under the prior and each product shift the two lists are independent
at a fixed transcript. The conclusion in \eqref{eq:B10} concerns the \emph{signed sum averaged
over the selector} and the independent estimator. It gives no bound on the mean absolute
change or on the largest change over selector realizations. First fix both lists. At an
observation let \(Y=Q_\pi(W_{j_i})\) be the current value and \(Y'\) the proposed next value
evaluated using the same \(K\), even at the last step of the interval. Then \(\mathbb E[Y'\mid
T_{\mathrm{past}}]=Y\).

A projection can take a continuum of values. In particular one cannot assume that all possible
\(Y'\) are bounded, even when the actually observed value is small. Use the following rule to
produce an interval martingale for \eqref{eq:B5}.

\begin{enumerate}
\item Decline to start if \(|Y|>3\). Otherwise, at each step call an outcome safe if \(c_t\le
k\) and \(|Y'|\le3\). Compute the predictable number
   \[
      \xi_t=\mathbb E[(Y'-Y)\mathbf{1}_{\mathrm{safe}}\mid T_{\mathrm{past}}].
\]
   If including \(|\xi_t|\) would make the sum of absolute corrections in this interval exceed one, close it before the update.
\item If still open, add \((Y'-Y)\mathbf{1}_{\mathrm{safe}}-\xi_t\) to its martingale. Close
after this update if the outcome is unsafe. In all cases close on leaving the level or
finishing the transcript.
\end{enumerate}

The rule gives an increment of conditional mean zero. The uncorrected sum telescopes between
two values of magnitude at most three, including when the last outcome is unsafe. The
corrections cost at most one. This proves the required absolute bound seven.

Apply \eqref{eq:B5}--\eqref{eq:B6} with the two independent centered lists of precisions
\(s_0,s\), shifted to the same directions. Here \(D_1=m(s+s_0)/2\).
For each level run the argument for every power-of-two cap up to the first
one at least \(h_k\), always imposing the limits in \eqref{eq:B9}. Each cap is
specified before the experiment. After taking a union bound we can use the
least cap covering \(\mathcal N_k\), since the resulting sum is unchanged. There are
\(O_F(L)\) choices per level, each with failure probability at most
\(2n^{-D_0}\). Zero visits give zero contribution. For the absolute values of
the expected martingale sums under the shifts we obtain
\begin{equation}\label{eq:B10}
 \begin{array}{ll}
             C_F'\sqrt{m q}\, L^{7/2}      & (k=L^3),\\
             C_F'\sqrt{m \mathcal N_k k A_b L}      & (k>L^3).
 \end{array}
\end{equation}
By Cauchy--Schwarz and \eqref{eq:budget} the sum over the higher levels
is at most \(C_F'\sqrt{m q A_b L^3}=O_F(\sqrt{m q}\,L^3)\).
Only the number of intervals was used here. Their lengths can be arbitrary.

\paragraph{Cost of correcting and stopping.}
We next compare \eqref{eq:B10} to the change of \(f_\pi\). Fix an actual past, and fix the
auxiliary list for selection. Average only over the independently shifted estimation list,
denoting this by \(\mathbb E_W\). The selected index is now fixed. Let \(P_t\) be the law of the next observation at this past. For each fixed
argument \(w\) define, even after the interval has stopped,
\[
 \xi_t(w)=\int (Y'(w,z)-Y(w))\mathbf1_{\mathrm{safe}}(w,z)\,dP_t(z).
\]
We use this same function for every shift of the estimation list. In
particular, selecting a shift from a completed history never changes
\(P_t\) to a law conditioned on the realized successor. The current row
law satisfies \eqref{eq:B2} with \(2I\le4k\). For any candidate outcome with \(c_t\le k\), the
next law satisfies \(2I'\le6k\). Thus both are covered by \eqref{eq:A11}. For each such
candidate, \eqref{eq:B8} and Cauchy--Schwarz bound
\[
              \mathbb E_W[|Y'-Y|\mathbf{1}_{|Y'|>3}]
                         \le 4 n^{-D_0/2}.
\]
We can integrate this estimate over all these outcomes at the fixed past.

For larger charges the new density might exceed the bound in \eqref{eq:A11}. Let
\(p_*=\Pr(c_t>k\mid T_{\mathrm{past}})\le C(1+\delta^{-1})e^{-k}\) and put
\[
      g_*=\mathbb E[g_{\pi'}\mathbf{1}_{c_t>k}\mid T_{\mathrm{past}}].
\]
This density has mass \(p_*\) and is bounded by \(g_\pi\), by conditional expectation and
nonnegativity. Thus \(|f_*|\le p_*\) and \(R_*\le\sqrt{p_*}\). Linearity and \eqref{eq:A11}
give
\[
 \mathbb E_W\left|
       \mathbb E[(Y'-Y)\mathbf{1}_{c_t>k}\mid T_{\mathrm{past}}]
             \right|
          =\mathbb E_W |Q_*(W_{j_i})-p_* Y|
          \le C(\sqrt{p_*}+n^{-D_0/2}).
\]
Indeed on the good event of \eqref{eq:A11} we have
\(|Q_*|\le p_*+\sqrt{p_*}/50+3n^{-D_0}\). The exceptional event contributes
at most \(2n^{-D_0/2}\) by Cauchy--Schwarz, and \(p_*\mathbb E_W|Y|\le 2p_*\).
This step averages the rare branch before taking absolute values. Since the complete
conditional mean of \(Y'-Y\) is zero for each fixed argument, these estimates prove
\begin{equation}\label{eq:B11}
                        \mathbb E_W|\xi_t|\le C n^{-D_0/2}.
\end{equation}

Now fix a full history satisfying \eqref{eq:B3} and \(c_t\le L^3\) at every subsequent
observation. All the actual posterior laws used in these comparisons have the required density
bound. Conditional on the auxiliary list in the argument average, \eqref{eq:B8},
\eqref{eq:B11}, the union bound and Markov's inequality show that the probability over \(W\)
of any refusal or premature stop at this level is \(O(q^2 n^{-D_0/2})\). This uses at most
\(4q^2+q\) observations. The uncorrected endpoint differences of the unrestricted polynomials
have total \(L^2\) norm at most \(4h_k\) by \eqref{eq:A11}, and the stopped sum has magnitude
at most \(7h_k\). Thus Cauchy--Schwarz on the exceptional event and \eqref{eq:B11} for the
corrections cost \(o(1)\) even summed over all levels. By \eqref{eq:A10} and
Lemma~\ref{lem:noisy}, the average of the unrestricted differences is the corresponding sum of
changes of \(f_\pi(u_{j_i})\) up to \(2h_k n^{-D_0}\). Integrate over the selection list. The
resulting error bounds are uniform for every fixed history under consideration and every
separated list of directions. No unbiasedness for a polynomial selected using its own noise
has been assumed.

\subsection{Summing the changes}\label{sec:B.5}

Use a union bound over \(1\le m\le q\) and all the \(O_F(L)\) levels and caps per level, and include the high
probability estimates of \S\ref{sec:B.1}. The total failure probability, including the
coupling error, is at most \(n^{-10}\) for sufficiently large \(n\). At a remaining history
take a maximum packing of size \(M\) as in Theorem~\ref{thm:B}. If \(M=0\) we are done.
Otherwise \(M\le2q\), so retain \(m=\lceil M/2\rceil\le q\) of its directions.
The initial sum of \(f_\pi\) over
all rows and directions is at least \(c_1m\mu\) by \eqref{eq:A7}. Follow the sum on new rows
until the first disclosure of each row or the end. On disclosed rows discard the directions
other than the one selected at disclosure and then follow that direction to the end. By
\S\ref{sec:A.3} the expected total absolute amount discarded is \(O(qm n^{-D_0})=o(1)\). Here
the expectation refers just to the shifted auxiliary list. All levels use the same law for
that list and the same selection rule. The true \(f_\pi\) changes telescope for each
realization of it. The terminal sum is bounded above by \eqref{eq:B1}.

More explicitly, let \(S_0\) be the initial sum, \(S_*\) the terminal retained sum,
\(D_{\mathrm{drop}}\) the signed amount discarded, and \(\Delta_{\mathrm{new}},\Delta_k\) the
true signed changes at new tests and in subsequent intervals at level \(k\). For every
selector realization,
\[
     S_0=S_*+D_{\mathrm{drop}}-\Delta_{\mathrm{new}}-\sum_k\Delta_k .
\]
We take the selector expectation of this identity before bounding the individual level sums.
This is where the order of averaging in \S\ref{sec:B.4} matters.

Equations \eqref{eq:B7} and \eqref{eq:B10} therefore imply
\[
           c_1m\mu\le A_F\big(L^{7/2}\sqrt{mq}+m L^7\big)+o(1).
\]
Since \(\mu=n/(100L^3)\) and \(m\ge1\), the linear term and the error together are at
most \(c_1m\mu/2\) for large \(n\). Squaring the remaining inequality gives
\(m\le (200A_F/c_1)^2 qL^{13}/n^2\). Thus \(M\le2m\) proves \eqref{eq:A5} with
\(C'_F=2(200A_F/c_1)^2\).\hfill\(\square\)

\subsection{Adjusting the packing estimate}\label{sec:E.1}

A point deeper inside the ball is easier to find. We will pay for this
increase by a decrease in the probability of seeing a cut. It is useful to
allow a variable slab threshold at the same time.

\begin{lemma}[Packing at a specified radius]\label{lem:layer}
Fix \(F>0\) and \(U\ge1\). Suppose \(1\le q\le n^F\) and
\(C(F)L\le a^2\le U L^3\), where the lower constant is sufficiently large.
Put
\[
 N=\lceil n/(100 a^2\bar\Phi(a))\rceil,\qquad
 b=a/r_*,\qquad
 1-(L/100+1)/a^2\le r_*\le 1+ L/a^2 .
\]
Use the same array of slabs, allowing the full list and projection access of
Theorem~\ref{thm:B}. Count points that pass a full test of the slabs and have norm at least
\(r_*\), even outside the unit ball. For separation \(\omega=C_F\sqrt L/a\), one has with
probability at least \(1-n^{-10}\)
\begin{equation}\label{eq:E3}
          M\le C_{F,U}\,\frac{q\,\mathcal P(a)}{n^2}
                  \left(\frac{\bar\Phi(a)}{\bar\Phi(b)}\right)^2 ,
 \qquad \mathcal P(a)=a^8 L+a^6 L^3 .
\end{equation}
Here \(C_F\) is independent of \(U\).

\end{lemma}
\begin{proof}
We detail the parameter changes to \S\S\ref{sec:A}--\ref{sec:B}. There was no upper bound on
the points used in individual row tests. The final implication for an accepted direction is
still \(Z_i\cdot u\le b\). In \eqref{eq:A6}--\eqref{eq:A7} the initial sum is at least
\[
       c m'\,n\,\bar\Phi(b)/(a^2\bar\Phi(a))
\]
for \(m'=\lceil M/2\rceil\le q\) directions of a maximum packing with \(M>0\), as in
\S\ref{sec:B.5}. The tail ratio in this last display is at least \(e^{-2a^2(1-r_*)_+}\), by
\eqref{eq:A4}, since for \(0\le d=1-r_*\le 1/4\) and large \(n\) we have
\((b^2-a^2)/2+\log(b/a)\le 2a^2d\). Also \(|b^2-a^2|=O(L)\), with absolute implied constant.
In \eqref{eq:A15} the transverse component bound is \(C_F'\sqrt L\) since \(\log N\le
a^2/2+2L\) and \(\bar\Phi(\rho(b-C_4\sqrt L/b))\le N^{-1}n^{O_F(1)}\). The longitudinal lower
bound \(b-C_F'\sqrt L\) is at least \(a/2\) for large \(C(F)\). This gives the stated
separation after normalization.

Take the starting level \(k_0=C_0'a^2\) large enough to dominate \(A_b\),
\(\log(1/\tau)\) and \(8D_0 L\). Use Lemma~\ref{lem:noisy} with
\(K=8k\) at level \(k\), starting at \(k_0\) for new rows. Thus
\(s\asymp k a^2 L\) and \(s_0\asymp a^4 L\). The selection estimate
still holds since \(s_0\omega^4\gg L\). In \eqref{eq:B3} the
projection cost uses \(\log(1/\delta)=O_U(\log L)\), and the tail
at \(k_0\) suffices for \eqref{eq:B11}. The first level costs
\(O(\sqrt{m'q a^4 L}+m'a^4 L)\) including the new tests.
Equations \eqref{eq:budget} and \eqref{eq:B10} with this starting level
bound the remaining sum by \(O(\sqrt{m' q a^2 L^3})\).
The initial sum dominates \(m'a^4 L\) since
\(a^2(1-r_*)_+\le L/100+1\). Absorb this term, square and use
\(M\le2m'\) to obtain \eqref{eq:E3}.
\end{proof}

Here is the form we will use repeatedly. Put \(J_r=\lfloor L/100\rfloor\)
and partition \(1-J_r/a^2\le r\le1\) by the depth \(a^2(1-r)\).
For \(0\le j<J_r\) assign depth in \([j,j+1]\) to layer \(j\), breaking
ties arbitrarily. For a list of at most \(2q\) passed points, let \(M_j\)
be the packing number at separation \(C_F\sqrt L/a\) in layer \(j\).
We may add passed points of radius above one to layer zero.
Applying \eqref{eq:E3} with \(r_*=1-(j+1)/a^2\) yields
\begin{equation}\label{eq:depth}
       \mathbb E M_j\le C_{F,U}\,q\,\mathcal P(a)n^{-2}e^{4j}.
\end{equation}
Indeed the squared tail ratio costs at most \(e^{4(j+1)}\), and the
exceptional contribution is at most \(2q n^{-10}\). In particular
\(\mathcal P(L^{3/2})=O(L^{13})\).

\section{Distinguishing volumes requires many shell locations}\label{sec:C}

We prove Theorem~\ref{thm:A} by comparing two experiments with the same barrier \(D\) from
\eqref{eq:A3}. The second collection of inequalities must have two different scales. Its
dependence on radius must be steep so that points well inside the shell reveal almost nothing.
Its dependence on angle must be gentler so that exploring a small neighborhood of one point
reveals little more than the point itself. The following convex constraints have both
properties.

\subsection{Poisson cuts and radial calibration}\label{sec:C.1}

Take
\[
 \begin{aligned}
    c_0&=\sqrt{(300+80B)L},\qquad A=1024a^2/c_0-c_0,\qquad p_0=2\bar\Phi(c_0),\\
    \nu&=\frac{n}{100(A+c_0)(c_0+1/c_0)}\asymp_B n/L^3.
 \end{aligned}
\]
In experiment \(j=0,1\), draw a Poisson number of independent standard Gaussian vectors \(Y\)
with mean count
\[
              \Lambda_j=\frac{\nu+8j\varepsilon}{p_0}.
\]
They are independent of the \(Z_i\)'s. In addition to \(D\), impose for every such vector the constraint
\begin{equation}\label{eq:C1}
                     |Y\cdot x|+A\|x\|\le A+c_0.
\end{equation}
Denote the resulting body by \(K_j\). It is centrally symmetric and is almost surely a convex
body. With probability \(1-o(1)\) all the row norms in both collections are at most \(2\sqrt
n\). For one vector this follows from exponential Markov using \(\mathbb E
e^{\|Z\|^2/4}=2^{n/2}\). The total expected number of rows is \(e^{o(n)}\). On this event the
first inclusion in \eqref{eq:A2} follows since \(a=o(A)\), \(a/\sqrt n=o(1)\). The second
inclusion is automatic.

We use volumes normalized by \(|B_n|\). Define
\[
       p(r)=2\bar\Phi(a/r),\qquad
       w(r)=2\bar\Phi((A+c_0)/r-A).
\]
For \(0<r\le1\) the probability of survival is
\begin{equation}\label{eq:C2}
      S_j(r)=(1-p(r))^N e^{-\Lambda_j w(r)},\qquad
      V_j=\mathbb E[|K_j|/|B_n|]=\int_0^\infty e^{-x}S_j(e^{-x/n})\,dx .
\end{equation}
Here \(x=-n\log r\) for the radius of a uniform ball point. The formula for a Poisson number
follows by summing the exponential series. In particular \(V_j\ge S_j(1)\ge\exp(-C n/L^3)\).

Write \(r=e^{-x/n}\). For \(x\ge0\), differentiating gives
\begin{equation}\label{eq:C3}
 0\le\frac{d}{dx}\log S_j(r)
 \le \frac{N p(1)(a^2+1)}{n(1-p(1))}
       +\frac{\Lambda_j p_0 (A+c_0)(c_0+1/c_0)}{n}
       \le 1/10.
\end{equation}
For the first term use that \(z e^{-z^2/2}\) decreases for \(z\ge1\), and for the second that
\((z+A)e^{-z^2/2}\) decreases for \(z\ge c_0\). Apply \eqref{eq:A4} at the endpoints. This
justifies domination of the normalized radial integrals by \(e^{-x/2}\) after division by
\(S_j(1)\). The radial probability with density \(e^{-x}S_j(r)/V_j\) has mean at most
\(\int_0^\infty x e^{-x/2}dx=4\) and bounded second moment. Also \(w(r)/p_0=1-o(1)\) for
bounded \(x\), by \eqref{eq:A4} and \(A c_0/n=o(1)\). Thus
\begin{equation}\label{eq:C4}
             7\varepsilon\le\log(V_0/V_1)\le8\varepsilon
\end{equation}
for large \(n\), uniformly in the error range. In detail, \(V_0/V_1\) is the expectation of
\(\exp(8\varepsilon\,w(r)/p_0)\) in the radial probability of experiment 1. Use Jensen for the
lower bound and \(w(r)\le p_0\) for the upper bound. This comparison keeps the error
proportional to \(\varepsilon\), even when \(\varepsilon\) is small.

\subsection{Concentration and covariance}\label{sec:C.2}

For two unit directions \(u,v\) with \(|u\cdot v|\le1/2\), the probability that a standard
Gaussian exceeds the absolute threshold \(z\) in both directions is at most
\(4\bar\Phi(2z/\sqrt3)\). Indeed, add the two signed directions and use the norm bound
\(\sqrt3\). Consequently, at any two radii in the ball, the absolute difference of the joint
survival probability and the product of the single survival probabilities is at most
\begin{equation}\label{eq:C5}
 n^{-40-10B} S_j(r) S_j(r')
\end{equation}
for large \(n\). To check this, for a single slab the ratio to the product differs from one by at most
\(C(\bar\Phi(2a/\sqrt3)+p(1)^2)\).
Multiplying its bound by \(N\) gives \(e^{-\Omega(L^3)}\) by \eqref{eq:A4}. For the Poisson
collection the log of the ratio is \(\Lambda_j\) times the probability of simultaneous
violation by one row. It is bounded by \(4\Lambda_j\bar\Phi(2c_0/\sqrt3)\le C_B n\,
e^{-c_0^2/6}\). Exponentiating yields \eqref{eq:C5}.

The exceptional directions have probability \(e^{-\Omega(n)}\) under two independent uniform
directions. For instance write the second direction as a normalized Gaussian in coordinates
where the first is \(e_1\). Use exponential Markov on \(3G_1^2-\sum_{i>1}G_i^2\) at \(1/12\).
Even after division by \(V_j^2\) the exceptional contribution is exponentially small. For any
deterministic \(|f|\le1\), integration of the absolute covariance of the survival indicators
therefore gives
\begin{equation}\label{eq:C6}
     \operatorname{Var}\left(|B_n|^{-1}\int_{K_j} f(x)\,dx\right)
                       \le 2n^{-40-10B} V_j^2 .
\end{equation}
Apply Chebyshev to 1 and to all \(n^2\) coordinate products, with deviations \(n^{-B-6}V_j\).
All the conclusions hold simultaneously with probability \(1-o(1)\). In particular the actual
log volumes differ from \(\log(|B_n|V_j)\) by \(o(\varepsilon)\). By spherical integration the
expectations of the second-moment integrals form the matrix \(V_j I/n\) times the radial
expectation of \(e^{-2x/n}\). By \eqref{eq:C3} the latter expectation belongs to
\([1-8/n,1]\), since \(1-e^{-2x/n}\le 2x/n\). Divide by the actual volume and use the bound
\(n\) times the largest absolute entry for the operator norm. Since the mean is zero, this
proves the covariance assertion of \eqref{eq:A2} with room to spare.

\subsection{Conditional simulation of an exact chord}\label{sec:C.3}

We will use \eqref{eq:A5} on the endpoints of exact chords of \(D\). Later choices may depend
on these values with arbitrary precision. The following simulation uses the additional access
in Theorem~\ref{thm:B}.

We distinguish the record of the oracle answers, \(\mathcal H_t^{\rm out}\),
from the simulator's record, \(\mathcal H_t^{\rm sim}\), at the end of
call \(t\). Both contain the policy seed and the initial data. The latter
also retains all random choices, individual comparisons up to each first
failure, projections and any lengths measured. At each internal step the
next row and observation rule are determined by this record and fresh
independent randomness. Conditioning on the result updates just that
row's factor. Since the output is determined by the record, we have
\[
 \mathcal H_t^{\rm out}\subseteq\mathcal H_t^{\rm sim},\qquad
 \mathcal L((Z_i)_i\mid\mathcal H_t^{\rm sim})
   =\bigotimes_i\mathcal L(Z_i\mid\mathcal H_t^{\rm sim}).
\]
This distinction matters even for two intervals \([-U_i,U_i]\) with
independent \(U_i\) uniform on \(\{1,2\}\). Given a right endpoint of
one, each \(U_i\) is two with probability \(1/3\), yet they cannot both be two.

Intersect the line first with the known ball. If nonempty, insert the \(N\) slab constraints
in independent uniformly random order, maintaining the current interval. For each slab it
suffices to test both signs at both endpoints. Insertions leaving the interval unchanged can
be processed together as one first-failure list. At a failure request at most two scalar
projections on the failing row. For the line \(x+tv\) they give \(Z_i\cdot x\) and \(Z_i\cdot
v\), so one can intersect with the exact slab interval and start a new list for the remaining
rows. Stop on emptiness. The failing row has been disclosed, as required. The lists also
handle singletons. Finally test both endpoints of a nonempty result explicitly as full
queries, so they are counted in \eqref{eq:A5}.

For any fixed line and array this insertion procedure costs \(O(\log N)\) lists and projections except with
probability \(\exp(-c\log N)\) over the order. To prove it, generate the permutation
backwards. For any set of \(j\) rows already present, at most two choices of a row to remove
can give a strict change of interval. For a nonempty interval one needs a unique active lower
or upper endpoint. For an empty interval, one empty row or a conflicting pair of intervals
suffices to witness emptiness, including the public interval if needed. Removing a row outside
that witness leaves it empty. In particular even if the forward procedure would stop early the
assertion holds for the full permutation. The conditional probability of a change at removal
is at most \(\min(1,2/j)\). For the total number \(H\) of changes, multiply the conditional
exponential bounds to get
\[
            \mathbb E e^H
                  \le\exp\left((e-1)\sum_{j=1}^N\min(1,2/j)\right).
\]
Markov proves the claim. A new independent order can be used at each call, so a union bound
over polynomially many calls is valid also for adaptive lines.

\paragraph{A constant expected cost under conditional independence.}
The random insertion proof works for every fixed array. We now remove the factor \(\log N\) by
selecting test points from the conditional laws. We show that \(q\) adaptive lines can be
processed with \(O(q+\log n)\) lists and projections, except with probability at most
\(n^{-12}\), whenever the row laws at the start are independent. The same conclusion holds
conditionally on any fixed auxiliary data for which this independence holds. The computation
of conditional probabilities in this simulation is free. It uses the specified prior on the
hidden array.

Parametrize the line by \(x+tv\) and let \(I_i\) be the interval cut out on the \emph{whole}
parameter line by slab \(i\). It is empty, the whole line, or a finite closed interval. Keep
the public bounded interval separately. A list can test at a different \(t_i\) for each row.
On the first failure we can determine that row's entire interval using two projections, and
remove the row from a list if desired. Every such procedure preserves conditional
independence, since for a fixed history each test or measurement concerns one row. We will
restart a step if it uses more than a fixed number of lists. At a restart we retain the
observations and recompute the conditional laws. All success assertions below apply to the
current product law. Conditional probabilities and thresholds can be taken measurably, for
example by using rational cuts of the conditional distribution functions.

\paragraph{Finding a point or certifying emptiness.}
If the sum over rows of the probabilities of finite nonempty intervals is positive, use a
median \(t\) of the sum of the laws of their left and right endpoints, counting only finite
nonempty intervals. If that sum has mass zero use \(t=0\). For a finite nonempty interval
\([l_i,u_i]\) define a left miss if \(u_i<t\), and a right miss if \(l_i>t\). At the median we
can also include endpoint ties in the following randomized count. Test symbolically just to
the right with probability \(\pi\), and just to the left otherwise, independently per row.
Thus an interval ending at \(t\) counts as left on a right test, and one starting there counts
as right on a left test. This convention counts a singleton once. Ignore empty and whole
intervals in these counts. The two expected counts can be made equal to a number \(b\) by
choosing \(\pi\in[0,1]\). Indeed the difference left minus right at \(\pi=0\) is the total
mass strictly below \(t\) minus half the total endpoint mass, and at \(\pi=1\) it uses the
mass at or below \(t\). The difference is affine in \(\pi\).

If \(b<64\), test at \(t\) itself, removing failing rows successively until all remaining rows
pass. An empty row certifies emptiness immediately. Stop and restart if the count reaches 512
nonempty failures. The chance of a restart is at most \(128/512\) by Markov. On completion
intersect the intervals of the failing rows. If the intersection is empty we have finished.
Otherwise take its closest point to \(t\), using \(t\) if there were no failures. Test this
point against all rows. On failure the total intersection is empty, since every remaining
interval contains \(t\) and would have to contain the closest point if it met the
intersection. On a pass we have a feasible parameter for all hidden rows.

If \(b\ge64\), the two symbolic counts each have variance at most \(b\), by independence
across rows. With probability at least \(1-8/b\) both are between \(b/2\) and \(2b\). In a
uniform permutation of the rows the first two symbolic misses among finite nonempty intervals
are then on opposite sides with conditional probability at least \(1/32\), by sampling without
replacement. Empty rows, if encountered, only supply an earlier certificate.

Implement these tests at \(t+\eta\) and \(t-\eta\), choosing a sufficiently small positive
dyadic \(\eta\) so that the probability of \emph{any} finite nonempty interval endpoint at
distance in \((0,\eta]\) from \(t\) is below \(1/1000\). Such a choice exists by continuity of
probability for decreasing sets and finiteness of the array. With the complementary
probability the symbolic failures agree with the actual ones. Obtain up to two failing rows in
permutation order. Check their exact intervals. If their intersection is empty, or a
singleton, we either have a certificate of emptiness or can check the only candidate by one
more full test. Otherwise restart this step, also restarting if fewer than two failures were
found without an empty row. Opposite symbolic misses on the agreement event give intervals
separated by \(t\) with at most the singleton \(t\) in common. This gives a fixed positive
lower bound on conditional success. Only actual certificates are ever accepted.

\paragraph{Finding the endpoints.}
Given a common parameter \(t_0\) for the hidden intervals, enlarge the public interval to
include \(t_0\), retaining the original interval for a final intersection. In the positive
direction let \(R\) be the distance from \(t_0\) to the enlarged endpoint and
\(U_i\in[0,\infty]\) the distance from \(t_0\) to the upper end of \(I_i\). We need
\(\min(R,\min_i U_i)\). In the opposite direction use the same procedure with the signs
reversed.

If \(\sum_i\Pr(U_i<R)\le1\), start with candidate \(R\). Otherwise choose \(z<R\) with
\[
                  \sum_i\Pr(U_i<z)\le1\le\sum_i\Pr(U_i\le z).
\]
This is the first quantile at mass one of the sum of the laws, allowing \(z=0\). Choose a
small \(\eta>0\) so that the chance that any \(U_i\in(z,z+\eta]\) is below \(1/100\). Use a
first-failure test at distance \(z+\eta\). With probability at least \(1-e^{-1}-1/100\) it
finds a failing row with \(U_i\le z\), by independence and the bound on the probability of no
such row. Take this \(U_i\) as candidate, restarting if the required row was not found.

Test all rows at the candidate, removing failures and reading their exact upper ends. If there
are at least eight failures, restart this endpoint step. Otherwise take the least of the
candidate and the reported distances. This is exact since all remaining intervals contain
\(t_0\) and the candidate point. The probability of encountering eight failures after
obtaining a valid candidate is bounded \emph{jointly} with that event by \(1/8\), using Markov
for the number strictly below \(z\), or below \(R\) in the first case, before searching for
the candidate. This proves a fixed lower bound on success in every attempt. In particular the
calculation does not assume independence conditional on the selected candidate.

The following procedure summarizes the simulation. Each restart repeats
only the current step and retains all individual observations.

\medskip
\noindent\begin{minipage}{\linewidth}
\hrule\medskip
\noindent\textbf{Simulating an exact line section}
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item If the public interval is empty, return it. Otherwise balance the
misses at a median. For \(b<64\) inspect the failures at the median.
For \(b\ge64\) try to certify emptiness or a singleton with two misses.
Restart unless the step certifies emptiness or finds \(t_0\).
\item Return the empty set if certified. Otherwise enlarge the public interval to include
\(t_0\). In each direction use the mass-one quantile or the public endpoint
to find a candidate. Restart that direction if the candidate search fails
or eight rows shorten it. Keep the closest verified bound.
\item Clip to the original interval. If nonempty, run a full test at each
endpoint. Return the resulting interval.
\end{enumerate}
\hrule
\end{minipage}
\medskip

Each attempt uses an absolute constant number of lists and projections.
For the two median cases the success probabilities are at least \(3/4\)
and \((1-8/64)/32-1/1000\), respectively. For either endpoint the
probability is at least \(1-e^{-1}-1/100-1/8\). Thus \(p=1/50\)
works at every unfinished step, and at most \(3q\) successes are required.
Continuing with forced successes after termination, the chance the first \(s\) attempts give
fewer than \(3q\) successes is at most
\[
                     e^{3q}\big(1-p(1-e^{-1})\big)^s
\]
by multiplying the conditional exponential estimates for the negative success indicators. This
proves the claimed bound with \(s=C(q+\log n)\), including the explicit checks. Extra
measurements on already disclosed rows in \S\ref{sec:H} preserve product conditioning. For
purposes of applying Theorem~\ref{thm:B} this is a strategy in the true row experiment. Its
rules can be completed arbitrarily on invalid histories of the modified experiment of
\S\ref{sec:B.1}, since we rely on the coupling there.

We use this conditional simulation below, taking \(q\ge L\) whenever using a deterministic
query cap in a lower bound. Every cap at the contradiction scale in
\S\S\ref{sec:C}--\ref{sec:H} exceeds \(L\) for large \(n\). The pivot and quantile
calculations use the known row laws. The conditional expected number of attempts per step is
at most \(1/p\) by the geometric tail. This proves the second assertion of
Theorem~\ref{thm:B}.

\subsection{What can be learned about the intensity?}\label{sec:C.4}

Let \(L\le q\le n^{2B+5}\) bound the number of calls. On a membership query
inside the public ball, give the policy the first-failure answer for the
slabs, and on a pass also all the \(Y\)'s violating \eqref{eq:C1} there.
For a line give the exact interval for \(D\) and all \(Y\)'s violating
\eqref{eq:C1} at either endpoint when the interval is nonempty.
These data determine the requested answer for \(K_j\), since a constraint
satisfied at both endpoints holds throughout their segment by convexity.

Write \(\mathcal X\) for the passed membership points and the endpoints of
the nonempty barrier chords. There are two different conditionings in the
argument. To bound where the policy can go, include the entire Poisson
collection and the private seed as independent data of a strategy querying
\(D\). To bound the information at these locations, we will instead fix
the barrier without revealing it to the policy.
For the first calculation, apply \S\ref{sec:C.3} with a cap \(C q\) on lists
and projections, including endpoint checks. The cap fails with probability
at most \(n^{-12}\), when we use \(|\mathcal X|\le2q\).
With \(F=2B+7\), \eqref{eq:depth} therefore gives, in experiment zero,
\begin{equation}\label{eq:C7}
             \mathbb E_0 M_j\le C_B q L^{13} n^{-2} e^{4j}
                      \quad (0\le j<J_r).
\end{equation}
Here \(j\) indexes depth only and the separation is \(\omega=C_F/L\).

For any realized list put
\[
      E(x)=\{y: |y\cdot x|+A\|x\|>A+c_0\},\qquad
                        U=\bigcup_{x\in\mathcal X}E(x).
\]
\begin{lemma}[Exposed Gaussian measure]\label{lem:measure}
For the preceding strategy and query budget,
\begin{equation}\label{eq:C8}
                \mathbb E_0\gamma_n(U)
                       \le C_B p_0 q L^{13}/n^2 .
\end{equation}
\end{lemma}
\begin{proof}
At positive radius \(r\le1\) the absolute projection threshold for a
violation is \(c_0+(A+c_0)(1/r-1)\). Thus at depth at least \(j\)
it is at least \(c_0+1024j/c_0\). This choice of slope has two effects.
At depth \(J_r\) the violation probability is at most
\(p_0 e^{-1024J_r}\le p_0 n^{-4}\) by \eqref{eq:A4}. At smaller depths
we can still afford the increase in the number of directions in \eqref{eq:C7}.

In each layer take a maximal separated sublist. If \(v\) lies within
\(\omega\) of a representative \(u\), a violation at \(rv\) in layer \(j\) implies
\[
   |y\cdot u|>c_0-C_8/\sqrt L+1024j/c_0
       \quad\text{or}\quad |y\cdot(v-u)|>C_8/\sqrt L .
\]
Choose \(C_8\) so that the second event has probability at most
\(2\exp(-C_8^2 L/(2C_F^2))\le p_0 n^{-4}\) per point.
The first has probability at most \(C_B p_0 e^{-512j}\) per
representative by integrating \eqref{eq:A4}, first from
\(c_0-C_8/\sqrt L\) to \(c_0\) and then over the threshold increase
from \(c_0-C_8/\sqrt L\ge c_0/2\).
These are bounds for a fresh Gaussian and hold for every fixed list.
Since \(E(0)\) is empty, we obtain
\[
        \gamma_n(U)\le C_B p_0\left(qn^{-4}
                     +\sum_{j<J_r} e^{-512j} M_j\right).
\]
Now use \eqref{eq:C7} and the convergent geometric sum.
\end{proof}

\paragraph{The conditional likelihood.}

For the adaptive comparison, the counts in disjoint deterministic sets are independent Poisson
variables of means \(\Lambda_j\) times their Gaussian measures. Conditional on their counts
the points in each set are independent samples from its normalized restriction. Both facts
follow by conditioning on the total count, expanding the multinomial probability and summing
over the unused points. We can initially include the barrier and the private seed in the joint
law for comparing the experiments, without giving the barrier to the policy. Their
distributions agree. Conditional on them and the history, the unexamined part of the Poisson
collection still has this law on the unexamined region, by induction. The next set is then
fixed and the disjoint-set property separates its fresh part from the remaining points.

Only the fresh part contributes to the log likelihood ratio. Previously reported vectors give
deterministic repeat answers. For a fresh set of Gaussian measure \(t\) the conditional
relative entropy is
\[
        t\,\big(\Lambda_0\log(\Lambda_0/\Lambda_1)
                                  -\Lambda_0+\Lambda_1\big)
\]
by the Poisson mass formula. Sum the conditional expectations of the log likelihood ratios.
The fresh parts are disjoint. Using \(z-\log(1+z)\le z^2/2\) for \(z\ge0\), the relative
entropy of the joint laws of the barrier, seed and history is bounded by
\begin{equation}\label{eq:C9}
         \frac{32\varepsilon^2}{\nu p_0}\,\mathbb E_0\gamma_n(U)
                  \le C_B\,\frac{\varepsilon^2 q L^{16}}{n^3}.
\end{equation}
An event of probabilities \(p,q'\) under two laws differs in probability by at most the square
root of half their relative entropy. Indeed Jensen on the event and its complement bounds
entropy below by the binary one, which is at least \(2(p-q')^2\) by the second derivative in
\(p\).

\subsection{Testing the volumes and passing to polytopes}\label{sec:C.5}

Set \(q=\lfloor c_B n^3/(\varepsilon^2 L^{16})\rfloor\) with \(c_B\) sufficiently small that
\eqref{eq:C9} is less than \(1/100\). Suppose the worst-case expected number of calls on the
promised class is at most \(q/100\). Stop the algorithm after \(q\) calls and declare failure
if necessary, fixing any output on invalid histories. On each promised input this loses
probability at most \(1/100\) by Markov. In each unconditioned experiment, \eqref{eq:A2} and
the volume concentration hold except with probability \(o(1)\). Since
\(\log((1+\varepsilon)/(1-\varepsilon))\le 3\varepsilon\) for this error range, \eqref{eq:C4}
separates the allowed estimates including the \(o(\varepsilon)\) fluctuations. A threshold on
the output distinguishes the experiments with probability at least \(2/3-1/100-o(1)\) in each
case, contradicting \eqref{eq:C9}. This proves \eqref{eq:A1}. All independence arguments were
made before imposing any high probability geometric promise.

For the polytope assertion choose a finite symmetric set of unit vectors whose support
function \(h_0\) satisfies
\[
                  (1-\eta)\|x\|\le h_0(x)\le\|x\|,
                    \qquad \eta=n^{-10-2B}.
\]
For instance take a finite \(\sqrt{2\eta}\)-net on the sphere and its negatives. Add the
public constraint \(h_0(x)\le1-\eta\), which implies the ball constraint. Replace the norm in
\eqref{eq:C1} by \(h_0(x)\). All constraints can now be written as finitely many linear
inequalities. For fixed arrays, the new body contains \((1-\eta)K_j\) and is contained in
\((1-\eta)^{-1}K_j\) by homogeneity. These inclusions change log volume by
\(O(n\eta)=o(\varepsilon)\), preserve the inner bound by the surplus in the row norm
calculation and preserve the covariance promise. For the latter compare the integrals of each
nonnegative squared projection between the dilates and divide by the corresponding volume
bounds. Use the extra public constraint in computing the initial interval or screening points.
Every resulting endpoint can still be tested by a full query to \(D\). The modified violation
sets are subsets of \(E(x)\), and the endpoint argument still holds by convexity. Thus
\eqref{eq:C7}--\eqref{eq:C9} hold with the same bounds. This completes the proof of
Theorem~\ref{thm:A}.\hfill\(\square\)

\paragraph{Cost of exact observations.}
The conditional calculation removes the factor \(\log N\) that would arise with random
insertion alone. Each exact scalar was charged through a conditional law of a Gaussian row,
with no finite precision assumption. Neither oracle gives a whole barrier normal at unit cost.
The number \(N\) grows faster than any fixed polynomial in \(n\). The next two sections
control the side information and the description length separately.

\section{Exact isotropy and prescribed moments}\label{sec:D}

To prove Theorem~\ref{thm:C} we have to control fluctuations as well as expectations. For
example, matching two expected traces would still leave open the possibility of distinguishing
the inputs from their realized traces. We will choose a deterministic target moment vector and
vary each realized body until it attains that target.

The proof has three steps. First, instead of one intensity change, use several changes whose
dependence on radius cancels to high order. Second, add a small collection of adjustable cuts.
Their expected effects span the needed moments. Third, establish a uniform estimate for the
realized effects and solve a finite-dimensional continuous equation. A policy given only the
common moments has very little chance of seeing any adjustable cut along its queries. All
constructions precede the choice of the policy.

\subsection{Matching the radial profiles}\label{sec:D.1}

In this section let
\[
        P=100(\lceil B\rceil+m+5),\qquad s=6P,\qquad
        c=\sqrt{2000P L},\quad p_c=2\bar\Phi(c),\quad h=1024 a^2/c .
\]
All implicit constants here may depend on \(B,m\). Keep the barrier \eqref{eq:A3}. Use \(s\)
independent Poisson collections as in \eqref{eq:C1}, collection \(l=1,\ldots,s\) having \(c\)
in place of \(c_0\) and \(A_l=lh-c\) in place of \(A\). For \(0<r\le1\), a single cut from
this collection has violation probability \(p_c W_l(r)\), where
\[
   z=1/r-1,\qquad t_l=c+lhz,\qquad
   W_l(r)=\bar\Phi(t_l)/\bar\Phi(c).
\]
All these functions of \(r\) are assigned their limits at zero. Let
\begin{equation}\label{eq:D2}
   \nu_*=\frac{n}{1000\sum_{l=1}^s lh(c+1/c)},\qquad
   a_l=(-1)^{l-1}\binom{s}{l},\qquad
   \Lambda_{jl}=\frac{\nu_*+8j\varepsilon a_l}{p_c}
                  \quad(j=0,1).
\end{equation}
The two experiments use the means \(\Lambda_{jl}\) in \eqref{eq:D2} for the respective Poisson
counts. Here \(\nu_*\asymp n/L^3\). Although \(\max |a_l|\) is a large constant, all the means
are positive for sufficiently large \(n\).

For now use the Euclidean norm in these constraints. Put
\[
 \begin{aligned}
   S_j(r)&=(1-p(r))^N\exp\!\left(-\sum_l
                     (\nu_*+8j\varepsilon a_l) W_l(r)\right),\\
   V_j&=\int_{B_n}S_j(\|x\|)\,dU(x),\qquad
   d\zeta_j(x)= S_j(\|x\|)\,dU(x)/V_j ,
 \end{aligned}
\]
where \(p(r)\) is as in \eqref{eq:C2} and \(U\) is uniform probability on \(B_n\). As in
\eqref{eq:C3}, in the variable \(x_0=-n\log r\), the log survival derivative lies in
\([0,1/10]\). In fact the term \(N p(1)(a^2+1)/(n(1-p(1)))\) tends to \(1/50\) and the sum of
the remaining bounds is at most \(2/1000\). Thus the density of \(x_0\) under each \(\zeta_j\)
is between \(\tfrac12 e^{-x_0}\) and \(e^{-x_0/2}\), and \(V_j\ge \exp(-C n/L^3)\).

For \(0\le x_0\le 50P L\) we have
\begin{equation}\label{eq:D3}
                 \sum_{l=1}^s a_l W_l(e^{-x_0/n})
                                   = 1+O(n^{-5P}).
\end{equation}
Indeed \(\sum_l a_l=1\) and \(\sum_l a_l l^k=0\) for \(1\le k<s\), by applying \(s\) forward
differences to a polynomial of degree less than \(s\). At \(t\ge c\), the absolute value of
the \(s\)-th derivative of \(\bar\Phi(t)/\bar\Phi(c)\) is at most \(C_s c^s\). This follows by
differentiating the Gaussian, using that a fixed polynomial times \(e^{-t^2/2}\) has the
corresponding absolute bound on this tail, and applying \eqref{eq:A4}. Taylor's formula at
\(c\) leaves a remainder \(O_s((c h z)^s)=O_s((L^4/n)^s)\), as claimed. It follows that
\begin{equation}\label{eq:D4}
          \log(V_0/V_1)=8\varepsilon+O(n^{-4P}),\qquad
                \|\zeta_0-\zeta_1\|_{\mathrm{TV}}=O(n^{-4P}).
\end{equation}
Indeed the ratio of the unnormalized densities on this range is
\(e^{8\varepsilon+O(n^{-5P})}\). The discarded probability for either normalized law is at
most \(2n^{-25P}\). Integrate over the range to compare normalizations and then densities.

The proof of \eqref{eq:C5}--\eqref{eq:C6} now gives, for the random body before any further
changes and each fixed \(|f|\le1\),
\begin{equation}\label{eq:D5}
               \operatorname{Var}\left(\int_{K_j} f\,dU\right)
                               \le n^{-200P} V_j^2 .
\end{equation}
In detail, the log contribution from double violations in the Poisson collections is bounded
by \(C n\exp(-c^2/6)\), the barrier term is \(e^{-\Omega(L^3)}\), and the exceptional angular
measure is exponentially small even after division by \(V_j^2\). We now use the public
polytope approximation of \S\ref{sec:C.5} with \(\eta=n^{-20P}\). Denote the resulting random
base polytope by \(G_j\). Integrals of bounded functions change by at most the mass between
the two dilates, \(O(n\eta)\) times the original body probability times the bound on the
function. In particular for any prescribed family of at most \(n^P\) functions bounded in
absolute value by \(n\), including 1, with probability \(1-o(1)\) simultaneously
\begin{equation}\label{eq:D6}
              \left|\frac{1}{V_j}\int_{G_j} f\,dU-
                                    \int f\,d\zeta_j\right|
                                   \le n^{-10P}.
\end{equation}
Use \eqref{eq:D5} and a union bound, also controlling the original volume itself.

\paragraph{Information before the additional cuts.}
All estimates of \S\S\ref{sec:C.3}--\ref{sec:C.5} hold on the base polytopes with constants
depending on \(B,m\). Indeed at depth at least \(j\ge0\) the threshold is at least
\(c+1024j/c\), and the proof of Lemma~\ref{lem:measure} applies with a
sufficiently large constant in place of \(C_8\).
The \(s\) Poisson populations may be disclosed with their labels. Their union measures each
satisfy \eqref{eq:C8} with \(p_c\) in place of \(p_0\), since the barrier and all independent
data are handled as in \eqref{eq:C7}. On a set of fresh measure \(t\) the entropy cost in
collection \(l\) is at most \(C t\,\varepsilon^2 a_l^2/(\nu_*p_c)\) by the logarithm estimate
for \(|8\varepsilon a_l/\nu_*|\le1/2\). Summing the resulting bounds over \(l\) gives
\eqref{eq:C9} with a new constant. These statements concern the base bodies alone. We will
couple the finished inputs to them after imposing exact moment constraints.

\subsection{A lower bound on variation of polynomials}\label{sec:D.2}

Use the index set \(\mathcal I=\{\alpha\in\mathbb N_0^n:2\le|\alpha|\le 2m,\ |\alpha|\text{
even}\}\) and write \(d=|\mathcal I|=O_m(n^{2m})\), \(X(x)=(x^\alpha)_{\alpha\in\mathcal I}\).
Put \(\zeta=\zeta_0\).

\begin{lemma}[Variation of the monomials]\label{lem:var}
The covariance of the nonconstant monomials of even total degree satisfies
\begin{equation}\label{eq:D7}
                  C_X=\operatorname{Cov}_{\zeta}(X)
                                \succeq c_m n^{-4m} I_d .
\end{equation}
\end{lemma}
\begin{proof}
Write a linear combination of the coordinates at \(x=ru\) as \(\sum_{l=1}^m r^{2l}
Q_{2l}(u)\), with \(Q_{2l}\) homogeneous of degree \(2l\). Conditional on \(u\), use the
variable \(w=n(1-r^2)/2\). On \([0,1]\) it has density bounded below by a positive constant by
the preceding bounds on \(x_0\) and \(w=n(1-e^{-2x_0/n})/2\). Consequently the variance of a
polynomial \(\sum_{k=0}^m b_k w^k\) is at least \(c_m\sum_{k=1}^m b_k^2\). Indeed minimize the
squared error against a constant, then restrict the integral to \([0,1]\) and use positive
definiteness on the finite-dimensional space of polynomials modulo constants. The coefficients
here for \(k\ge1\) are
\[
              b_k=(-2/n)^k\sum_{l=k}^m \binom{l}{k}Q_{2l}(u).
\]
The binomial matrix is fixed and invertible. This gives a lower bound \(c_m n^{-2m}\sum_l
Q_{2l}(u)^2\) for the conditional variance.

For a standard Gaussian \(G\), the squared norm \(\mathbb E Q_{2l}(G)^2\) is at least
\(\sum_{|\alpha|=2l}\alpha! q_\alpha^2\), where \(q_\alpha\) are the monomial coefficients and
\(\alpha!=\prod_i\alpha_i!\). This follows by using the monic product Hermite polynomials for
the part of highest degree and applying orthogonality from \eqref{eq:A8}. The Gaussian
direction is uniform and independent of the radius by polar integration. Also \(\mathbb
E\|G\|^{4l}=n(n+2)\cdots(n+4l-2)\), by radial integration by parts. Thus the average of
\(Q_{2l}(u)^2\) is at least \(c_m n^{-2m}\sum_{|\alpha|=2l}q_\alpha^2\). Averaging the
conditional variance proves \eqref{eq:D7}. Radial variation, although small, prevents a
relation even among the trace components of different degrees.
\end{proof}

\subsection{A family of adjustable inequalities}\label{sec:D.3}

We need the cuts to alter each component of \(X\) in a prescribed way, up to an error much
smaller than the lower bound in \eqref{eq:D7}. We first describe their effects in expectation.
Use the same slopes and threshold as in \S\ref{sec:D.1}, with again the public polytope
approximation \(h_0\) in the inequalities. For \(\alpha\in\mathcal I\), set
\[
 H_\alpha(y)=\prod_i H_{\alpha_i}(y_i),\qquad
 T_\alpha(y)=H_\alpha(y)\mathbf{1}_{\|y\|\le 2\sqrt n}
               -\mathbb E[H_\alpha(G)\mathbf{1}_{\|G\|\le 2\sqrt n}],
                       \qquad \xi=n^{-m-2}.
\]
For \(n\) large \(1\pm \xi T_\alpha\) are probability densities relative to \(\gamma_n\),
bounded by two. Indeed the cutoff bounds \(|H_\alpha|\) there by \(C_m n^m\), and the
subtracted mean makes the integral exact.

At \(x=ru\) with \(\|u\|=1\), let \(P_{\alpha l}^{\pm}(x)\) be the probability under the
respective density of violating
\begin{equation}\label{eq:D8}
                    |Y\cdot x|+A_l h_0(x)\le A_l+c .
\end{equation}
Uniformly on the ball,
\begin{equation}\label{eq:D9}
 \begin{split}
     P_{\alpha l}^{\pm}(x)/p_c
          &= W_l(r)\ \pm \xi\,D_{\alpha l}(x)+O(n^{-15P}),\\
     D_{\alpha l}(x)
          &=u^\alpha\,\frac{2\varphi(t_l)H_{|\alpha|-1}(t_l)}{p_c}.
 \end{split}
\end{equation}
At the origin take these functions zero. With the Euclidean norm in place of \(h_0\), the
positive threshold in the scalar projection is \(t_l\). By the generating function,
conditional on \(u\cdot G=t\) the mean of \(H_\alpha(G)\) is \(u^\alpha H_{|\alpha|}(t)\).
Integrating over \(|t|>t_l\) gives \eqref{eq:D9} for the untruncated Hermite term, by
differentiating \(\varphi H_{k-1}\) to get \(-\varphi H_k\) and using even degree.
Orthogonality, the Gaussian norm tail and Cauchy--Schwarz make both truncation and centering
errors \(e^{-\Omega(n)}\) before division by \(p_c\). Replacing the norm by \(h_0\) increases
a threshold by at most \(A_l\eta\). The Gaussian density on the interval is at most
\(\varphi(c)\), and the actual row density is bounded by two relative to the Gaussian.
Equation \eqref{eq:A4} gives the remaining error. In particular \(|D_{\alpha l}|\le
C_m(1+c^{2m})\) by \eqref{eq:A4} and the Gaussian tail decay.

For each \(\alpha\) choose coefficients \(b_{\alpha l}\), bounded by a common constant \(C_*\ge1\), with
\begin{equation}\label{eq:D10}
       \int\left|\sum_{l=1}^s b_{\alpha l}D_{\alpha l}(x)
                           -x^\alpha\right|\,d\zeta_j(x)
                                  \le n^{-4P}\qquad(j=0,1).
\end{equation}
Here is the construction. Let \(v=|\alpha|\). As functions of \(z=1/r-1\), match the Taylor
coefficients through order \(s-1\) of \((1+z)^{-v}\) by a combination of
\(2\varphi(c+lhz)H_{v-1}(c+lhz)/p_c\). The coefficient of \(z^k\) in the \(l\)-th function is
\[
       \frac{(-1)^k\,2\varphi(c)H_{v+k-1}(c) h^k}{p_c\, k!}\ l^k .
\]
For each of these finitely many degrees the prefactor in absolute value tends to infinity,
since \(H_{v+k-1}\) is monic, \(c\to\infty\) and \eqref{eq:A4} holds. The remaining matrix
\((l^k)_{0\le k<s,\ 1\le l\le s}\) is a fixed invertible Vandermonde matrix. This proves
existence and boundedness of the coefficients. Multiply by \(u^\alpha\). The remainder on
\(x_0\le50P L\) is \(O_{m,P}((1+c^{2m})(C L^4/n)^s)\), by the same differentiation as in
\eqref{eq:D3}, bounded by \(n^{-5P}\) for large \(n\). The integral on the complement is
negligible by the density bound from \S\ref{sec:D.1} and the uniform bound on \(D_{\alpha
l}\). This proves \eqref{eq:D10}.

\subsection{Simultaneous control of all adjustments}\label{sec:D.4}

Each of the \(2ds\) groups \((\alpha,l,\pm)\) gets \(M_0=\lceil n^{-P}/(2ds p_c)\rceil\)
independent rows of its density, independently of the base input. Put
\begin{equation}\label{eq:D11}
 \tau_0=2ds M_0 p_c,\qquad
 z_0(r)=1-\frac{\tau_0}{2s}\sum_l W_l(r),\qquad
 \mathbf m=\frac{\mathbb E_\zeta[z_0 X]}{\mathbb E_\zeta z_0},
 \qquad
 \lambda=\frac{\tau_0\xi}{4C_*ds}.
\end{equation}
In particular \(n^{-P}\le\tau_0\le 2n^{-P}\) and \(\lambda\ge c_{B,m}\tau_0 n^{-3m-2}\). The
target \(\mathbf m\) is public and corresponds to a rotationally invariant probability. It
depends on experiment zero only, through explicit deterministic functions.

Given a vector \(v\in\mathbb R^d\) with \(\|v\|\le1\), use the fractions
\begin{equation}\label{eq:D12}
              t_{\alpha l}^{\pm}(v)=
                   \tfrac12\pm b_{\alpha l}v_\alpha/(4C_*).
\end{equation}
These numbers lie in \([1/4,3/4]\). In a group used to fraction \(t\), impose \eqref{eq:D8}
for the first \(\lfloor M_0 t\rfloor\) rows. For the next row multiply the left side of
\eqref{eq:D8} by \(M_0t-\lfloor M_0t\rfloor\). A zero multiplier means no cut. This defines a
centrally symmetric polytope \(K_j(v)\subseteq G_j\). Integrals of bounded measurable
functions over it are continuous in \(v\) for every fixed realization. For almost every point,
inequalities with positive multiplier are strict in one direction or the other at the limiting
parameter, since their equality sets are on finitely many hyperplanes. At an integer
transition the departing partial inequality becomes full and the new one starts vacuous.
Dominated convergence applies.

\begin{lemma}[Simultaneous adjustment]\label{lem:adjust}
With probability \(1-o(1)\), simultaneously for all \(\|v\|\le1\) and all \(f\) equal to \(1\)
or a coordinate of \(X\),
\begin{equation}\label{eq:D13}
       \frac1{V_j}\int_{K_j(v)} f\,dU
        =\int f(x)\big[z_0(\|x\|)-\lambda\,v\cdot X(x)\big]\,d\zeta(x)
                                +O(n^{-3P/2}).
\end{equation}
\end{lemma}
\begin{proof}
The fractions used in each group select prefixes of a single sequence. Bounding all partial
sums will allow a choice of \(v\) made after seeing all the rows.

\paragraph{Fluctuations of partial sums.}
For one extra row \(Y\) let \(C(Y)\) be the region violating \eqref{eq:D8} at full strength, and put
\[
       B_f(Y)=V_j^{-1}\int_{G_j\cap C(Y)} f\,dU .
\]
For all the functions under consideration \(|B_f|\le B_1\), and, with expectation over both
the base and the row,
\begin{equation}\label{eq:D14}
                         \mathbb E B_1(Y)^2\le p_c n^{-200P}.
\end{equation}
For pairs with absolute angular correlation at most \(1/2\), the probability the cut contains
both points is at most \(8\bar\Phi(2c/\sqrt3)\) because the row density is at most two and the
threshold at least \(c\). This is at most \(p_c n^{-250P}\) by \eqref{eq:A4}. The second
moment of \(U(G_j)/V_j\) is bounded by \eqref{eq:D5} and dilation. The exceptional pairs
contribute at most \(e^{-\Omega(n)}/V_j^2\), which is negligible even compared with \(p_c
n^{-250P}\). This proves \eqref{eq:D14}.

Conditional on the base, subtract the conditional expectations from successive \(B_f(Y)\)
within each group. The chance that any partial sum in a group exceeds \(b_0>0\) in absolute
value is at most the sum of the conditional second moments divided by \(b_0^2\). Indeed at the
first such crossing, the squared partial sum has value at least \(b_0^2\) and the remaining
sum has conditional mean zero. Apply this with \(b_0=n^{-2P}\), integrate over the base and
sum over all groups and functions. By \eqref{eq:D14} the resulting bound is at most
\[
                 (d+1)\tau_0 n^{-200P}/b_0^2=o(1).
\]
The same second moments and Markov show \(\max_Y B_1(Y)\le b_0\) with probability \(1-o(1)\),
over the finite list of rows. A conditional mean of \(B_1\) is at most \(2p_c
U(G_j)/V_j\le4p_c\) on \eqref{eq:D6}. A single partly used row in a group can therefore be
accounted for to within \(b_0+4p_c\) by its fraction times the conditional full-row mean.

\paragraph{Intersections of cuts.}
For a point \(x\) let \(J(x)\) count the additional full cuts containing it in their violation
regions, regardless of the chosen fractions. The pointwise excess when adding removal
indicators instead of taking their union is at most \(\binom{J(x)}{2}\). Conditional on
\(G_j\), the expectation of this binomial coefficient is at most \(2\tau_0^2\) since every
additional row has violation probability at most \(2p_c\), independently at this point. By
Markov and \(\mathbb E U(G_j)/V_j\le2\), with probability \(1-o(1)\) its integral over \(G_j\)
divided by \(V_j\) is at most \(n^{-3P/2}\). This controls the absolute error for \emph{all} the
functions and fractions at once.

\paragraph{Evaluating the remaining mean.}
By the two estimates just proved we may replace the removal integral by the sum of the
conditional means times \(M_0 t_{\alpha l}^{\pm}\) with total error \(O(n^{-3P/2})\), since
\(ds\,b_0=o(n^{-3P/2})\). Apply \eqref{eq:D6} to \(f\) and \(f P_{\alpha l}^{\pm}/p_c\). There
are at most \(n^P\) such functions and their magnitudes are at most two. By \eqref{eq:D4} we
can also replace \(\zeta_j\) by \(\zeta\). Now \eqref{eq:D9}, \eqref{eq:D11} and
\eqref{eq:D12} give
\[
  M_0\sum_{\alpha,l,\pm} t_{\alpha l}^{\pm}\,P_{\alpha l}^{\pm}(x)
       =1-z_0(r)+\lambda\sum_{\alpha}v_\alpha
                         \sum_l b_{\alpha l}D_{\alpha l}(x)
                                       +O(\tau_0 n^{-15P}).
\]
The sign-independent terms add and the opposite tilts subtract. Use \eqref{eq:D10} and \(\sum
|v_\alpha|\le\sqrt d\). All these errors are \(o(n^{-3P/2})\) after integration. Subtracting
from the base integral proves \eqref{eq:D13}.
\end{proof}

\subsection{Exact equality and the query lower bound}\label{sec:D.5}

Define the continuous function
\[
               \mathcal F_j(v)=\frac1{V_j}
                    \int_{K_j(v)}(X-\mathbf m)\,dU .
\]
The constant part of \eqref{eq:D13} cancels by \eqref{eq:D11}. Since \(\|\mathbf m-\mathbb
E_\zeta X\|\le C\sqrt d\,\tau_0\), we obtain, uniformly on the unit ball,
\begin{equation}\label{eq:D15}
   \|\mathcal F_j(v)+\lambda C_X v\|
       \le C\sqrt d\, n^{-3P/2}+C\lambda d\tau_0
                                      =o(\lambda n^{-4m}).
\end{equation}
Indeed the difference between \(\mathbb E_\zeta[(X-\mathbf m)X^\top]\) and \(C_X\) is
\((\mathbb E_\zeta X-\mathbf m)(\mathbb E_\zeta X)^\top\). Equations \eqref{eq:D7} and
\eqref{eq:D15} imply that
\[
                     T(v)=v+\lambda^{-1} C_X^{-1}\mathcal F_j(v)
\]
maps the closed unit ball into itself. Thus \(\mathcal F_j\) has a zero.

For completeness the fixed point assertion in the last step follows by enclosing the ball in a
simplex and extending \(T\) to the simplex by first projecting radially to the ball. In
barycentric coordinates label a vertex \(x\) of a subdivision by any \(i\) for which
\(x_i>T_i(x)\), unless a fixed point is already found. Only indices of the containing face can
be used. There is a small simplex with every label. Indeed the number of such simplices is
odd, by induction on the dimension. In dimension zero the sole vertex has the sole label. In
dimension \(d\) count incidences with faces bearing labels \(0,\ldots,d-1\). Interior faces
count twice. Only the boundary facet opposite \(d\) can contribute, and its count is odd by
induction. A small \(d\)-simplex contributes once if fully labeled and otherwise either zero
or twice. Repeated subdivision at barycenters has mesh tending to zero, since the centers of
two nested nonempty faces are at distance at most \(d/(d+1)\) times the old diameter. Take a
subsequential limit of fully labeled simplices. Continuity gives \(x_i\ge T_i(x)\) for every
index, hence equality by summation. A fixed point is in the ball.

A zero \(v_j\) can be chosen measurably. The integral as a function of the sampled data and
\(v\) is measurable and continuous in \(v\). Test whether the infimum of the norm on a given
closed subcube intersected with the ball is zero by a countable dense subset of that compact
set, ignoring empty intersections. Recursively choose the first closed dyadic subcube with a
zero. The nested cubes determine the desired point. If no zero exists use an arbitrary fixed
input on this exceptional event. The probability of such failure is \(o(1)\) by
\eqref{eq:D13}--\eqref{eq:D15}.

By \eqref{eq:D13} for \(f=1\), on the same event of high probability
\(U(K_j(v))=V_j(1+O(\tau_0))\) uniformly in \(v\). Here \(\lambda\sqrt d=O(\tau_0)\). Thus
\eqref{eq:D4} keeps the two log volumes separated by \(8\varepsilon+o(\varepsilon)\), since
\(P>B\). Every cut is symmetric, all odd moments are zero, and \(\mathcal F_j(v_j)=0\) gives
precisely \eqref{eq:D1} with the vector \(\mathbf m\), before rescaling. The inequalities
\eqref{eq:D8} preserve the inner radius with probability \(1-o(1)\) by the same norm tail as
before, since the extra row densities are bounded by two and \(2dsM_0\) is polynomial in \(n\)
for fixed \(B,m\). The covariance is \((\kappa/n)I_n\) by the radial law in \eqref{eq:D11},
where \(\kappa=\mathbb E_\zeta[z_0 r^2]/\mathbb E_\zeta z_0\) lies in \([1-9/n,1]\) for large
\(n\) by the bounds of \S\ref{sec:D.1}. The publicly known dilation \(\sqrt{n/\kappa}\) gives
exact isotropy, maps every line to a line and changes all volumes by the same known factor. It
also transforms the supplied normalized moments by known factors.

Finally take any policy of at most \(q\le n^{2B+5}\) calls and run it on the base polytope,
giving the prescribed common side information and applying the common dilation. This
determines a simulated history independent of the adjustable rows, conditional on the base and
seed. For a simulated query point in the base, the probability of any violation by a full
adjustable cut is at most \(2\tau_0\). For a simulated nonempty line intersection the same
estimate at both endpoints gives \(4\tau_0\). A cut at a fractional strength removes a subset
of the points removed at full strength. Thus outside an event of probability at most
\(4q\tau_0+o(1)\), the simulated history is identical to the one on the completed input, by
induction. This argument permits the adjustment to depend on the entire array of additional
rows.

The two base histories have the information bound of \S\ref{sec:D.1}. The coupling transfers
the contradiction in \S\ref{sec:C.5} to the two completed inputs, using any sufficiently small
constant in the query cap there and absorbing the probability of exceptional inputs. This
proves Theorem~\ref{thm:C}.\hfill\(\square\)

In this construction \(\mathbf m\) uses only the reference experiment \(j=0\). Thus even the
public dilation can be fixed before choosing the accuracy.

\section{Controlling the number of facets}\label{sec:E}

The public approximation to the ball in \S\S\ref{sec:C}--\ref{sec:D} can require many more
faces than the Gaussian arrays themselves. There is a second issue with reducing the sizes of
the arrays. If the first array has only polynomial size, the angular separation in the proof
of \eqref{eq:A5} can be a small constant. A neighborhood of that size may expose substantially
more of the second collection than its center. We keep track of both effects.

The construction uses a maximum of linear forms for each occurrence of a norm in a random
inequality. If a single known maximum were used everywhere, the policy could choose points
especially favorable for that maximum. Instead each hidden Poisson point comes with an
independent random list of linear forms. We can still disclose a point's whole list at its
first violation. A separate array controls the outer radius.

\subsection{Replacing a norm by a random maximum}\label{sec:E.2}

We choose constants in the following order, uniformly in \(\theta\).
Fix \(B,m\), then \(P\) from \S\ref{sec:D.1}, \(s=20P\), \(D_*=2000P\)
and \(F=2B+8\). Choose \(U_0\) for separation and the two-direction
estimate below, then \(T,W\) for the outer radius and the derivative
estimates. Choose \(C_9\) in \eqref{eq:E9} last, before setting the lower
threshold on \(n\). Put
\[
 \begin{gathered}
 c^2=D_* L,\qquad a^2=U_0 L/\theta^2,\\
 H=1024a^2/c^2,\qquad \eta=\frac{\theta}{200 D_*sH},\qquad R=1+\eta .
 \end{gathered}
\]
Use the \(N\) slabs of Lemma~\ref{lem:layer} with \(U=U_0\).
Take \(U_0\ge\max(D_*,C(F))\) sufficiently large that
\[
                   C_F\sqrt L/a\le\theta/(100D_*).
\]
The slope \(H\) satisfies \(H c^2=1024 a^2\), as in the layer
calculation of \S\ref{sec:C.4}. Introduce
positive \(t,w\) with
\begin{equation}\label{eq:E4}
             t^2=T L/\theta^3,\qquad w^2=W L/\theta^3.
\end{equation}
The constants \(T,W\) will be sufficiently large in terms only of the preceding fixed
constants. In particular require \(t^2\ge 100sHc^2,\ \min(t,w)\ge a,\ \min(t^2,w^2)\eta\ge
10^5D_* L\). These conditions are possible uniformly since \(H=1024U_0/(D_*\theta^2)\). Write
\(Q(z)=2\bar\Phi(z)\) for \(z\ge0\) and \(Q(z)=1\) for \(z<0\).

Besides the \(N\) original slabs, use \(J\) independent Gaussian slabs at threshold \(t\),
with \(J\asymp n/(t^2 Q(t))\) chosen in \S\ref{sec:E.4}. In a simulation the entire additional
array may be known to the policy. With probability \(1-o(1)\) its intersection is contained in
\(R B_n\). To see this, all row norms are at most \(2\sqrt n\) except with probability
\(e^{-\Omega(n)}\), since \(\log J=O(L^4)\). At any fixed direction the probability that all
the absolute projections are at most \(t/(1+\eta/2)\) is bounded by
\[
              \exp\{-J Q(t/(1+\eta/2))\}\le e^{-n^3}
\]
by \eqref{eq:A4} and the lower bound on \(t^2\eta\). Take a net of mesh \(\eta t/(16\sqrt n)\)
on the sphere. A maximal separated set has at most \((1+32\sqrt n/(\eta t))^n\) members by
disjoint balls. The norm bound transfers the resulting strict lower bound on the maximum to
\(t/R\) in all directions. This proves the claim. In the probabilistic analysis intersect
provisionally with \(R B_n\), an operation that with high probability adds no boundary. The
radius \(a/(4\sqrt n)\) fits inside all these slabs on the norm event.

For each \(1\le l\le s\) consider independent Poisson points carrying a vector \(Y\) and
\(M_0=\lceil 1/Q(w)\rceil\) vectors \(W_i\), all independent standard Gaussian in dimension
\(n\). Impose the inequality
\begin{equation}\label{eq:E5}
           |Y\cdot x|+(lH-1)c\,\max_{i\le M_0}|W_i\cdot x|/w
                                      \le lH c .
\end{equation}
Each point gives at most \(4M_0\) linear inequalities, by taking both signs in both terms. Its
whole set of vectors is called a mark. For a fixed unit vector \(u\) the random variable
\[
                  Z=\max_{i\le M_0}|W_i\cdot u|/w
\]
has law independent of \(u\). For \(y\ge0\),
\begin{equation}\label{eq:E6}
 \Pr\{w^2(Z-1)>y\}\le 2e^{-y},\qquad
 \Pr\{w^2(1-Z)>y\}\le \exp(-e^{y/2}).
\end{equation}
Use \eqref{eq:A4} and a union bound for the first inequality. For \(0\le y<w^2\),
\(Q(w-y/w)/Q(w)\ge e^{y/2}\) by \eqref{eq:A4}, giving the second inequality by independence.
For \(y\ge w^2\) the event is empty. In particular the absolute deviation multiplied by
\(w^2\) has uniformly bounded exponential moment at parameter \(1/4\).

\subsection{Matching the radial profiles with linear cuts}\label{sec:E.3}

At \(x=ru\) put \(z=1/r-1\) and \(p_c=Q(c)\). Conditional on \(Z\), the probability of a
violation in \eqref{eq:E5} is \(Q(b_l(z))\), where
\[
        b_l(z)=c+lHc\,z-(lH-1)c(Z-1).
\]
Define \(\widetilde W_l(z)=\mathbb E[\mathbf{1}_{Z\le 1+\eta} Q(b_l(z))]/p_c\). For all
\(0<r\le R\) the discarded probability divided by \(p_c\) is at most \(n^{-500P}\) by
\eqref{eq:E6}. On the retained event \(b_l(z)\ge c(1-2sH\eta)\). This truncation is used only
in the analysis.

There exist uniformly bounded numbers \(a_l'\), depending on the public parameters, for which
\begin{equation}\label{eq:E7}
       \sum_l a_l'\widetilde W_l(0)=1,\qquad
       \sum_l a_l'\widetilde W_l^{(k)}(0)=0\quad (1\le k<s).
\end{equation}
Here and throughout this section limits and errors are uniform in the stated range of
\(\theta\). To prove \eqref{eq:E7}, divide row \(k\ge1\) of the coefficient matrix by
\[
       (-1)^k (Hc)^k\,2\varphi(c)H_{k-1}(c)/p_c.
\]
The result is \(l^k\) times the truncated expectation of
\(\varphi(b_l(0))H_{k-1}(b_l(0))/(\varphi(c)H_{k-1}(c))\).
For \(k=0\) use the truncated tail ratio. All these expectations can be made arbitrarily close
to one by taking \(W\) large. Indeed put \(V=w^2|Z-1|\), \(\lambda_*=s H c^2/w^2\). Then
\(|b_l(0)-c|\le\lambda_* V/c\), with \(\lambda_*\le 1024sU_0/W\). For \(x\ge c/2\) and the
finitely many orders used, the absolute logarithmic derivatives of \(\varphi(x)H_{k-1}(x)\)
and \(Q(x)\) are at most \(C_s x\), and the functions are positive and decreasing for large
\(n\). This follows from \eqref{eq:A4} and the leading terms of the fixed polynomials. For
\(b_l(0)\le c\) the deviation of either ratio from one is bounded by \(C_s\lambda_* V
e^{C_s\lambda_* V}\). For \(b_l(0)>c\), use the same bound through \(2c\), and the bound one
afterwards, absorbed by \(C_s\lambda_* V\) there. Thus \eqref{eq:E6} gives an error
\(O_s(\lambda_*)+o(1)\). The normalized matrix is an arbitrarily small perturbation of the
invertible Vandermonde matrix \((l^k)\). Inverting proves \eqref{eq:E7}. The argument also
bounds all the normalized rows of any fixed order, increasing \(W\) if necessary.

For \(|z|\le n^{-1/3}\), the same estimates on the Gaussian derivatives show
\[
                 |\widetilde W_l^{(k)}(z)|\le C_s(1+Hc^2)^k
                         \quad(0\le k\le s).
\]
Indeed the extra displacement \(lHc z\) changes the estimate for \(c|b_l-c|\) by \(o(1)\). The
derivatives for \(k\ge1\) use the polynomial \(H_{k-1}\) divided by the tail at \(c\), giving
order \(O_s((Hc^2)^k)\) after the chain rule. Taylor's formula now gives
\begin{equation}\label{eq:E8}
           \sum_l a_l' \widetilde W_l(z)=1+O(n^{-5P})
                           \quad(|z|\le n^{-1/3}),
\end{equation}
since \(Hc^2=O(L^3)\) and \(s=20P\).

\subsection{Placing the mass near the matching radius}\label{sec:E.4}

Use Poisson intensities
\begin{equation}\label{eq:E9}
              \Lambda_{jl}=(\nu+j\,8\varepsilon a_l')/p_c,
                    \qquad \nu=\frac{n}{C_9 H c^2},
\end{equation}
where \(C_9\) is sufficiently large depending on \(s\). In particular
\(\nu\asymp_{B,m}n\theta^2/L\ge c_{B,m}n/L^3\), so these are positive. The following
calculation determines \(J\) in \S\ref{sec:E.2}. For \(y=\log r\le\log R\) write
\begin{equation}\label{eq:E10}
 \begin{split}
  f_j(y)={}&ny+N\log(1-Q(ae^{-y}))+J\log(1-Q(te^{-y}))\\
           &-\sum_l(\nu+j\,8\varepsilon a_l')\widetilde W_l(e^{-y}-1).
 \end{split}
\end{equation}
This is the log density of log radius under the unnormalized expected survival law, up to an
additive constant and an error \(O(n^{-400P})\) from the discarded tails in \S\ref{sec:E.3}.
The functions are concave. Indeed
\[
    \frac{d}{dy} Q(v e^{-y})=2\varphi(v e^{-y}) v e^{-y},\qquad
    \frac{d^2}{dy^2} Q(v e^{-y})
                 =\big((v e^{-y})^2-1\big)\frac{d}{dy}Q(v e^{-y}).
\]
Thus the two log terms have negative second derivative. In the last sum the corresponding
multiplier in the second derivative of \(Q(b_l(e^{-y}-1))\) is \(b_l(e^{-y}-1)\,lHc\,
e^{-y}-1>0\) on the retained event. Take expectations and use positivity of \eqref{eq:E9}.

For \(j=0\), without the term multiplied by \(J\), the derivative at zero lies in \([n/2,n]\)
for large \(n\). Indeed the original slab term subtracts \((1/50+o(1))n\), and the sum
subtracts at most \(C_s\nu H c^2\) by \S\ref{sec:E.3}. Choose the integer \(J\) nearest to the
quotient of this derivative by \(2t\varphi(t)/(1-Q(t))\). By \eqref{eq:E7} the derivative
under \(j=1\) is the same, and
\[
               J\asymp n/(t^2 Q(t)),\qquad |f_j'(0)|\le1.
\]
On \(|y|\le t^{-2}\) we have
\begin{equation}\label{eq:E11}
                  c_* nt^2\le -f_j''(y)\le C_* nt^2 .
\end{equation}
Here the term with \(J\) gives both comparisons for itself. Its \(Q\), first derivative and
second derivative are of respective orders \(Q(t),t^2Q(t),t^4Q(t)\) throughout this interval
by \eqref{eq:A4}. The term with \(N\) costs \(O(na^2)\) since \(a\le t\). For the sum, the
derivative argument after \eqref{eq:E7} still applies with bounded constants, since
\(c|lHc(e^{-y}-1)|=O_s(Hc^2/t^2)=O(1)\). Thus the sum costs
\(O_s(\nu(Hc^2)^2)=O_s(nHc^2)=O_s(nt^2)\). Each term of the negative curvature is nonnegative.
Also the interval lies within the radial range because \(t^2\eta\) is large.

For clarity, put \(z_1=t\sqrt n\,y\). After normalization, the radial probability density of
\(z_1\) is bounded below on \([-1,1]\) by a positive constant and has probability at most
\(e^{-\Omega(L^2)}\) outside \([-L,L]\). To check this, subtract \(f_j(0)\) and use
\eqref{eq:E11} between \(\pm t^{-2}\). The resulting exponential is between \(\exp(-C_*
z_1^2-|y|)\) and \(\exp(-c_* z_1^2/2+|y|)\). Outside this interval use the tangent lines at
its endpoints. Their absolute slopes in \(y\) are at least \(c n\), pointing towards the
maximum, and their heights relative to \(f_j(0)\) are at most \(-c n/t^2\). The corresponding
tails in \(z_1\) integrate to \(O((t/\sqrt n)e^{-c n/t^2})\). Use \(t^2=O(L^4)\) and the
uniform bound on the error of \eqref{eq:E10}.

In the rest of \S\ref{sec:E} let \(U_R\) be uniform probability in \(R B_n\), \(V_j\) the
expected fraction of this ball in the provisionally clipped base body \(G_j\), and \(\zeta_j\)
its normalized expected survival law. Thus \(V_j\) includes the factor \(n/R^n\) when
integrating the exponential of \eqref{eq:E10}. Since \(f_j(0)\ge -C(n/a^2+n/t^2+\nu)\), we
have \(V_j\ge e^{-n/100}\) for all large \(n\) by the bound on \(\eta\). On \(|z_1|\le L\) we
have \(|1/r-1|\le n^{-1/3}\) for large \(n\). Equations \eqref{eq:E8}--\eqref{eq:E10} and the
tail estimate prove both parts of \eqref{eq:D4} with these \(V_j,\zeta_j\), by the same
integration of the density ratio.

The concentration estimates \eqref{eq:D5}--\eqref{eq:D6} hold on this ball as well. To see
this, apply the pair calculation of \S\ref{sec:C.2}. The two slab arrays use minimal
thresholds \(a/R,t/R\). Their log contributions are bounded by
\[
     C\big(N Q(2a/(\sqrt3 R))+J Q(2t/(\sqrt3 R))\big)
                         \le n^{-250P}
\]
since \(R\le1.001\) and \(2/(3R^2)-1/2>0.16\). Indeed
\eqref{eq:A4} bounds the display by \(C n\exp(-0.16a^2)\) using
\(t\ge a\) and \(a^2\ge2000P L\). The single-tail squared terms are smaller up to constants. For each mark
outside the two exceptional events \(Z>1+\eta\), simultaneous violation requires the same
\(Y\) to exceed the absolute threshold \(c(1-2sH\eta)\) in both directions. The
double-violation bound \(4\bar\Phi(2c(1-2sH\eta)/\sqrt3)\), plus the exception probabilities
from \eqref{eq:E6}, times the sum of the intensities is at most \(n^{-250P}\) for large \(n\).
Finally the angular exception has probability at most \(\sqrt2(7/6)^{-(n-1)/2}\), from the
exponential estimate in \S\ref{sec:C.2}. Even after division by \(V_j^2\) it is exponentially
small. This proves \eqref{eq:D5}, hence \eqref{eq:D6} by Chebyshev. These estimates do not
require a deterministic polyhedral approximation of the ball.

\subsection{The cost of distinguishing the marks}\label{sec:E.5}

Consider a query cap \(L\le q\le n^{2B+5}\). The \(J\) additional slabs may be treated as
public. Intersect them and the provisional ball before testing the hidden barrier, or before
processing the exact line. Give the entire mark including all \(W_i\) and the collection index
\(l\) if the constraint is exposed at a passed point or at a barrier chord endpoint. The
algorithm with ordinary answers can use this information to obtain its required answer. Let
\(\mathcal X\) be these passed points or endpoints before testing the marks. For
the packing estimate we may fix all data except the \(N\) hidden slabs.
Use the conditional simulation of \S\ref{sec:C.3} and
\eqref{eq:depth}, including points above radius one in layer zero.
With \(i\) now indexing depth, this gives
\begin{equation}\label{eq:E12}
          \mathbb E_0 M_i\le C q\,\mathcal P(a)n^{-2}e^{4i}.
\end{equation}
As in \eqref{eq:C7} the exceptional probability \(n^{-12}\) in
the simulation costs at most \(2q n^{-12}\) in this calculation.

Consider an independent mark of type \(l\) for a fixed realized list.
Its maxima \(Z\) at all the points are at most \(1+\eta\) except
with probability \(O(q e^{-w^2\eta})\) by \eqref{eq:E6}.
At radius \(0<r\le1\) of depth at least \(i\), the absolute projection
threshold for \(Y\) on this event is at least
\[
                  c(1-2sH\eta)+1024 i/c.
\]
The same holds for \(1<r\le R\) with \(i=0\), by the definition
of \(b_l\). Points deeper than the last layer therefore have total
cost \(O(qp_c n^{-4})\) by \eqref{eq:A4}. In each layer group the
directions about a maximal packing at separation \(\omega=C_F\sqrt L/a\).
Relative to a representative the change in a projection of \(Y\)
is at most \(\theta c/(16D_*)\) except with probability
\[
        2\exp\left(-\frac{\theta^2 c^2}{512 D_*^2\omega^2}\right)
                                                 \le p_c n^{-4}
\]
per point by the separation choice. Thus the required absolute projection
at a representative is at least \(c(1-\theta/(10D_*))+1024i/c\).
Its probability is at most \(p_c n^\theta e^{-512i}\) by \eqref{eq:A4}.
Consequently the probability of exposure anywhere in the list is at most
\begin{equation}\label{eq:E13}
                p_c n^\theta\sum_{i<J_r} e^{-512i}M_i+O(q p_c n^{-4}).
\end{equation}
This is a measure in the space of complete marks, even if the policy used
previously observed lists of Gaussian vectors.

Apply the disjoint-region calculation of \S\ref{sec:C.4} to each collection
with the mark law. By \eqref{eq:E9} the entropy cost per unit newly exposed
probability is at most \(C\varepsilon^2/(\nu p_c)\). Combining
\eqref{eq:E12} and \eqref{eq:E13} and using \(\nu\asymp n/a^2\) gives
\begin{equation}\label{eq:E14}
     C\frac{\varepsilon^2 q\,a^2\mathcal P(a)}{n^{3-\theta}}
       +O(\varepsilon^2 q L^3/n^5),\qquad
     a^2\mathcal P(a)\asymp
            \frac{L^6}{\theta^{10}}+\frac{L^7}{\theta^8}
\end{equation}
as an upper bound on relative entropy. The error is \(o(1)\) for the
caps \(q\le n^3/\varepsilon^2\) used below.

This proves the information bound on the base inputs, whose logs of the two expected volumes
differ by \(8\varepsilon+O(n^{-4P})\) in the sense of \eqref{eq:D4} and whose realized volumes
obey \eqref{eq:D6}. In particular it suffices already for \eqref{eq:E2} without supplied exact
moments, by \S\ref{sec:C.5} and the high probability geometric promises. We next impose those
moments while keeping the facet bound.

\subsection{Exact moments using additional slabs}\label{sec:E.6}

We specify all changes to the exact adjustment in \S\ref{sec:D}. The base bodies now have
radii at most \(R\), and the adjustable cuts will be ordinary slabs. We continue using
\(\mathcal I,d_{\mathrm{mom}}=|\mathcal I|,X\) from \S\ref{sec:D.2}, writing
\(d_{\mathrm{mom}}\) for its dimension for the number of adjustable coordinates.

First, \eqref{eq:D7} holds with \(\zeta=\zeta_0\) as defined after \eqref{eq:E11}. Indeed
\(w_1=(t\sqrt n/2)(1-r^2)\) has density bounded below on \([0,1/2]\), by the density estimate
for \(z_1\) and the change of variables. In the proof of \eqref{eq:D7} the diagonal
coefficients become \((-2/(t\sqrt n))^k\). Since \(t\le\sqrt n\) the same lower bound on the
variance holds. The angular law remains uniform.

Use the two tilted row densities of \S\ref{sec:D.3}. For \(l=1,\ldots,s\) now take the linear cut
\[
             |Y\cdot x|\le c_l,\qquad
                  c_l=\sqrt l\,a,\quad p_l=Q(c_l).
\]
The removal probability under each density divided by \(p_l\) is, by the Hermite integration
in \eqref{eq:D9},
\begin{equation}\label{eq:E15}
 \begin{split}
          W_l^*(r)\pm\xi D_{\alpha l}^*(x)+O(n^{-15P}),\qquad
        W_l^*(r)&=Q(c_l/r)/p_l,\\
        D_{\alpha l}^*(x)&=u^\alpha\,2\varphi(c_l/r)
                           H_{|\alpha|-1}(c_l/r)/p_l .
 \end{split}
\end{equation}
The norm cutoff error is still exponentially small before division by \(p_l\ge\exp(-C_{B,m}
L^3)\), so the displayed error remains valid. On the full ball of radius \(R\), \(|D_{\alpha
l}^*|,W_l^*\le n^{1/4}\) for large \(n\). In fact \eqref{eq:A4} and Gaussian decay allow the
factor \(e^{2s a^2\eta}\) times a fixed polynomial in \(a\), and \(2s
a^2\eta/L=\theta/102400<1/10\).

To obtain the counterpart of \eqref{eq:D10}, let \(v_0=|\alpha|\) and match derivatives at
\(z=1/r-1=0\) as in \S\ref{sec:D.3}. The coefficient matrix of Taylor orders \(0\le k<s\),
divided in row \(k\) by \(a^{v_0+2k}\), has entries
\begin{equation}\label{eq:E16}
       \frac{(-1)^k 2\varphi(c_l)H_{v_0+k-1}(c_l)c_l^k}
                         {k!p_l\,a^{v_0+2k}}
                 \ \longrightarrow\ \frac{(-1)^k}{k!}
                                           l^{v_0/2+k}.
\end{equation}
This follows from \eqref{eq:A4} and the leading coefficient of the Hermite polynomial. The
limit matrix in \eqref{eq:E16} is invertible by the Vandermonde formula. The target
coefficients of \((1+z)^{-v_0}\) after row division are bounded, so we obtain uniformly
bounded coefficients for the linear combination. On \(|z|\le n^{-1/3}\) the remainder is
bounded by \(O_{s,U_0}(n^{-s/3} L^{3(m+s)})\) by Gaussian differentiation. Outside it,
\eqref{eq:E11} and the bound \(n^{1/4}\) suffice. This gives \eqref{eq:D10} with its stated
error, with the new functions and laws.

For each pair \(\alpha,l\) take
\[
           M_l=\left\lceil \frac{n^{-P}}{2 d_{\mathrm{mom}}s p_l}\right\rceil
\]
rows for each of the signs. Use \eqref{eq:D11}--\eqref{eq:D12} with \(\tau_0=n^{-P}\), the new
functions and coefficients, and \(M_l\) in the fractional rule. Replacing \(M_l p_l\) by
\(n^{-P}/(2d_{\mathrm{mom}}s)\) changes it by at most \(p_l\le n^{-900P}\). These errors
summed over all groups, even multiplied by \(n\), are negligible. The reference weight \(z_0\)
now differs from one by \(O(n^{1/4}\tau_0)\) uniformly and remains positive.

Here are the estimates verifying the use of \eqref{eq:D13}--\eqref{eq:D15}.
 
\begin{itemize}
\item For \(f=1\) and the monomials, \(\|f\|_\infty\le R^{2m}\le C_m\). In \eqref{eq:D14} use
the absolute threshold \(c_l/R\), and \(V_j\ge e^{-n/100}\) for the angular exception. The
same proof gives \(C_m p_l n^{-200P}\) for the second moment. Summing with \(M_l\) instead of
\(M_0\) still bounds every prefix and every single row as in \S\ref{sec:D.4}. The normalized
conditional mean of one full row is at most \(C_m n^{1/4}p_l\) on \eqref{eq:D6}. The sum of
the full violation probabilities at any \(x\) is at most \(C n^{1/4}\tau_0\). Thus the
expected pair error is \(O(n^{1/2}\tau_0^2)\), still \(o(n^{-3P/2})\).
\item The functions needed in \eqref{eq:D6}, including products of monomials with scaled cut
probabilities, are bounded by \(n\). The errors in replacing \(\zeta_j\) by \(\zeta\) are at
most \(O(n^{1-4P})\) per function. Consequently \eqref{eq:D13} holds on replacing \(U\) by
\(U_R\), with the same error \(O(n^{-3P/2})\).
\item In \eqref{eq:D15} the second error term becomes \(C\lambda d_{\mathrm{mom}}
n^{1/4}\tau_0\), still \(o(\lambda n^{-4m})\). The fixed point argument gives the exact public
vector \(\mathbf m\). The volume changes relatively by \(O(n^{1/4}\tau_0)=o(\varepsilon)\).
Along a simulated history, all additional removals are missed except with probability \(O(q
n^{1/4}\tau_0)=o(1)\) by the endpoint argument. The radial moment \(\kappa\) giving the common
covariance \((\kappa/n)I_n\) tends to one by \eqref{eq:E11}, so the common dilation again
gives exact isotropy.
\end{itemize}

Finally, the number of primary Poisson points is polynomial with probability \(1-o(1)\), since
the total mean is \(n^{O_{B,m}(1)}\). For example, allow \(n\) times that mean plus one. Both
\(N,J\) and \(M_0\) from \S\ref{sec:E.2} are at most \(\exp(O_{B,m}(L/\theta^3))\), and the
additional \(M_l\) are at most \(\exp(O_{B,m}(L/\theta^2))\) by \eqref{eq:A4}. Counting the
inequalities in \eqref{eq:E5} proves \eqref{eq:E1} on this event. All row norms are at most
\(2\sqrt n\) with probability \(1-o(1)\) by exponential Markov and
\(\log(\#\text{rows})=O_{B,m}(L^4)\) on the count event. This gives an inner ball of radius
\(a/(4\sqrt n)\) also for \eqref{eq:E5}, since \(t,w\ge a\), \(lHc\ge a\), and the two terms
on this ball are bounded by \(a/2\) and \((lH-1)c\,a/(2w)\). Every adjustable threshold
\(c_l\) is at least \(a\), so this same ball fits inside the remaining slabs, including
partially active ones. This is why the thresholds in \eqref{eq:E15} use \(a\).

The provisional ball of radius \(R\) adds no constraint on the event of \S\ref{sec:E.2}. The
common dilation leaves the radius ratio \(4R\sqrt n/a\) unchanged. Truncate the policy as in
\S\ref{sec:C.5} at a sufficiently small constant times the relevant right side in
\eqref{eq:E2} and give the public data of the completed bodies throughout the simulation. The
probability of any failure in the coupling or in the promised geometry is \(o(1)\). By
\eqref{eq:D4} and the volume estimates on the two completed inputs, this would distinguish the
two base histories with a constant excess over chance, contradicting \eqref{eq:E14}. This
proves Theorem~\ref{thm:D}.\hfill\(\square\)

For a fixed power saving \(\delta\) choose \(\theta=\min(1/100,\delta/2)\) for all
sufficiently large \(n\), so \(\theta<\delta\). At the other endpoint \(\theta=1/L\),
\(n^\theta=e\). These choices give the stated consequences.

\section{Realizing a second moment by feasible points}\label{sec:F}

The constant-accuracy membership bounds of Peng and Wu~\cite[Theorem~2]{PW} concern rounding
with centering and estimation of the uncentered second moment. In Theorem~\ref{thm:E}
the target covariance is given.
The algorithm must find feasible vectors and nonnegative weights. Maximizing \(\det S\)
over these choices is the classical \(D\)-optimal design problem with regressor \(x\)~\cite{KW}.
Even the weaker threshold in \eqref{eq:F1}, measured against the uniform law,
forces the algorithm to reach many directions. It may choose its own sampling laws, discard
observations and change every weight after seeing the last response.

To justify the consequences of Theorem~\ref{thm:E}, consider a constant fraction of the
maximum feasible determinant. The maximum is at least the target determinant, by taking the
uniform probability. For a finite representation, approximate the integral by finite convex
combinations on the compact body and use the compression below and compactness. Subtracting
the outer product of the mean gives a positive semidefinite matrix dominated by the raw second
moment. The determinant cannot increase, by diagonalization after conjugation by the inverse
square root of the latter in the positive definite case, and by continuity in general.

\subsection{What a determinant requires}\label{sec:F.1}

Undo the common dilation in Theorem~\ref{thm:D} with \(B=1\) and \(\theta=1/100\). Write
\(a^2=A_*L\) and \(t^2=T_* L\), where \(T_*\ge A_*\) are fixed. Use just the input law of
experiment zero. In this normalization the true covariance is \((\kappa/n)I_n\) with
\[
                    |\kappa-1|=o(1/a^2).
\]
Indeed \eqref{eq:E11} confines all but \(e^{-\Omega(L^2)}\) of the reference radial law to
\(|\log r|\le L/(t\sqrt n)\). The uniform perturbation of the reference weight in
\S\ref{sec:E.6} tends to zero faster than \(1/a^2\). Also the algorithm may be promised
\begin{equation}\label{eq:F2}
                       K\subset R_1 B_n,\qquad
                     R_1=1+20\log L/t^2 .
\end{equation}
The proof is the net argument from \S\ref{sec:E.2} with \(\eta_1=20\log L/t^2\). Indeed
\[
  \log\frac{Q(t/(1+\eta_1/2))}{Q(t)}
                   \ge \tfrac12 t^2(1-(1+\eta_1/2)^{-2})
                   \ge 8\log L
\]
for large \(n\), by \eqref{eq:A4}. Hence \(J Q(t/(1+\eta_1/2))\ge c n L^7\), enough for a net
of size \(\exp(O(nL))\). The promise holds with probability \(1-o(1)\).

First compress any proposed finite output. Put \(D_s=n(n+1)/2\). If more than \(D_s+1\)
weights are positive, there is an affine dependence among the corresponding symmetric matrices
\(x_i x_i^\top\). Subtract a multiple of its coefficients from the weights, using the smallest
ratio of a weight to a positive coefficient. This preserves all entries and the sum of
weights, keeps nonnegativity and kills at least one positive weight. Repeating, we obtain the
same \(S\) on at most \(D_s+1\) points. Use a deterministic order and ordinary elimination to
choose the dependences. This calculation needs no queries. The compressed list can be checked
for feasibility with \(O(n^2)\) further queries in either model.

Take \(c_m=1/(10A_*)\). Let \(T=\operatorname{tr}S\), and write \(\lambda_i\) for the
eigenvalues of \(S\) in this normalization. Condition \eqref{eq:F1} implies
\[
  1-\frac{1}{4a^2}\le \kappa e^{-1/(10a^2)}
              \le n(\det S)^{1/n}\le T\le R_1^2
\]
by the arithmetic and geometric mean inequality. For \(P_i=\lambda_i/T\) and the uniform
vector \(U_i=1/n\),
\[
        \sum_i U_i\log(U_i/P_i)=\log T-\log(n(\det S)^{1/n})
                                              \le C_m\log L/L .
\]
For every subspace \(E\) of dimension at most \(k\), with orthogonal projection \(\Pi_E\), we have
\begin{equation}\label{eq:F3}
                    \operatorname{tr}(\Pi_E S)/T
                        \le k/n+C_m\sqrt{\log L/L}.
\end{equation}
Indeed in the eigenbasis the diagonal entries of \(\Pi_E\) are in \([0,1]\) with sum at most
\(k\). The expression is at most the sum of the largest \(k\) probabilities, to which the
binary entropy bound in \S\ref{sec:C.4} applies.

\subsection{The extra cost of points of larger norm}\label{sec:F.2}

Consider the compressed output and its extra queries. Put
\[
     r_j=1+(j-1)/a^2,\quad 0\le j\le J_1,\qquad
              J_1=2+\lceil 20\log L\rceil .
\]
Here \(r_{J_1}\ge R_1\) by \eqref{eq:F2}. Let \(M_j\) be the largest number of points of norm
at least \(r_j\) in this output with directions separated by \(\omega=C_F\sqrt L/a\le1/10\).
Set \(p_{\ge j}=\sum_{\|x_i\|\ge r_j}p_i\). For a maximal such packing let \(E_j\) be its
span. Each of the directions under consideration projects onto \(E_j\) with norm at least
\(1-\omega^2/2\), by taking the inner product with its nearest representative. Applying
\eqref{eq:F3} gives
\begin{equation}\label{eq:F4}
     (1-\omega^2/2)^2 r_j^2 p_{\ge j}
             \le\operatorname{tr}(\Pi_{E_j} S)
             \le T(M_j/n+C_m\sqrt{\log L/L}).
\end{equation}
This also holds for an empty set.

Fix a policy with a cap \(L\le q\le n^4\) on calls, including the checks of its compressed
list. With probability \(1-o(1)\), if its compressed output is feasible then
\begin{equation}\label{eq:F5}
                  M_j\le C_m q\,L^6e^{-j}/n^2
                          \qquad (0\le j<J_1),
\end{equation}
where the constant is independent of the policy. To see this run the policy on the base law
with the public data for the completed input. The coupling in \S\ref{sec:E.6} includes the
extra checks. The entire mark array and the public slabs of \eqref{eq:E4} can be included in
the independent seed when simulating the policy against the hidden slabs. For line operations
use the conditional calculation of \S\ref{sec:C.3} with \(O(q)\) lists and projections in
total outside the stated exceptional event. An individual membership check after line calls
can be simulated as an ordinary full test and the marks checked separately. A feasibility
success thus supplies a full pass for every compressed point. Apply \eqref{eq:E3} with
\(F=10\) (or any larger fixed value used when choosing \(U_0\)) at each \(r_j\) and take a
union bound. Here \(\mathcal P(a)=O_m(L^6)\). For \(j=0\) the tail quotient in \eqref{eq:E3} is at most \(e^2\). For \(j\ge1\),
\eqref{eq:A4} gives
\[
      \log\frac{\bar\Phi(a/r_j)}{\bar\Phi(a)}
            \ge \tfrac12 a^2(1-r_j^{-2})\ge(j-1)/2
\]
since \(r_j=1+o(1)\). This proves \eqref{eq:F5} for the output of any given policy. The
uniform choice of the separation uses \(F=10\) also in \S\ref{sec:E.2} when \(B=1\).

Finally the pointwise bound by a sum of increments of squared radii yields
\[
    1-\frac1{4a^2}\le T
       \le r_0^2+\sum_{0\le j<J_1}(r_{j+1}^2-r_j^2)p_{\ge j}
       \le (1-1/a^2)^2+\frac3{a^2}\sum_{0\le j<J_1}p_{\ge j}.
\]
Thus \(\sum_j p_{\ge j}\ge1/2\) for large \(n\). Equations \eqref{eq:F4}--\eqref{eq:F5} bound
this sum above by
\[
             C_m q L^6/n^3
                    + O_m((\log L)^{3/2}/\sqrt L).
\]
The exponential price of the larger radii makes the first term a convergent sum over the
levels. The resulting contradiction for small enough \(q L^6/n^3\) proves the capped-cost
claim. Truncation by Markov as in \S\ref{sec:C.5}, using \(O(n^2)=o(n^3/L^6)\) extra checks
and absorbing the exceptional inputs, proves Theorem~\ref{thm:E}.\hfill\(\square\)

\paragraph{The role of feasibility.}
All that is required in \eqref{eq:F1} is a list of feasible points with a large determinant.
Supplying the covariance, or even the entire target matrix to be balanced, does not give such
a list. An algorithm asked only for a matrix could return the supplied one without making a
query. The determinant condition controls the geometric mean of the eigenvalues to relative
accuracy of order \(1/\log n\). A fixed constant loss in this geometric mean, rescaling points
outside the body, and signed combinations with cancellations are outside the statement.

\section{Volume when independent uniform samples are free}\label{sec:G}

The packing estimate can be localized around points already known to lie in the body. This
gives a tradeoff between independent samples and queries. Only the oracle calls are charged.

Eldan~\cite[\S2]{Eldan} compares sample laws using the approximate factorization of inclusion
probabilities at separated points. We also need to retain the conditional law of the array
after observing these points. This allows the algorithm to select a line through a site and
use both exact endpoints of the answer.

Here \(D\) in the sample budget denotes the fixed exponent of Theorem~\ref{thm:F}. We use the
construction and notation of \S\ref{sec:D}, increasing \(P\) to \(100(\lceil B\rceil+\lceil
D\rceil+m+10)\). Every estimate there still holds. Work before the common dilation. A free
sample will be called a site, and its normalized direction an axis, allowing both signs of
that direction. No coordinate symmetries are assumed.

\subsection{Conditioning the array on a list of samples}\label{sec:G.1}

Let \(K_j^0\) be the body of \S\ref{sec:D.1} before replacing the Euclidean norm by the
polyhedral approximation and before the adjustable cuts. Write \(V=U(K_j^0)\), where \(U\) is
uniform probability on the unit ball. With probability \(1-o(1)\) the ratio \(V/V_j\) is
within \(n^{-10P}\) of one. The symmetric difference of this body and the completed one has
\(U\)-mass \(O(n^{-P}) V\) outside another event of probability \(o(1)\), by the dilations and
\eqref{eq:D13}. Two uniform laws on these sets differ by \(O(n^{-P})\) in total variation, by
integration of their densities. Consequently replacing all the sites by independent samples
from \(K_j^0\), keeping the unknown body for the query experiment, costs \(o(1)\) in total
variation. For products this follows by telescoping their densities. We may define arbitrary
experiments on exceptional inputs throughout.

Under the new sampling rule, with probability \(1-o(1)\), the directions of the sites have
absolute pairwise inner products at most \(1/2\) and their radial variables \(-n\log r_i\) are
all at most \(50 P L\). For the first assertion use the angular cap bound of \S\ref{sec:C.2}
divided by \(V^2\) and \(V_j\ge e^{-o(n)}\). For the second, on the event \(V\ge V_j/2\) the
probability for one site is bounded, after integration over the array, by twice the tail under
\(\zeta_j\). Use the radial bound of \S\ref{sec:D.1} and a union bound. Call such a list
regular.

For a fixed regular list \(X=(x_1,\ldots,x_{b_s})\) let \(p_j(X)\) be the prior probability of
its inclusion in \(K_j^0\). Then uniformly
\begin{equation}\label{eq:G2}
             p_j(X)=(1+o(1))\prod_i S_j(\|x_i\|).
\end{equation}
Indeed for one barrier row the inclusion probability lies between one minus the sum of the
failure probabilities and that number plus the sum of pairwise intersection probabilities.
Comparing with independent copies replaces the pairwise intersections in this bound by
products. Both inclusion probabilities are at least \(1/2\) by the union bound. Thus the total
log error for the barrier is at most
\(C b_s^2 N(\bar\Phi(2a/\sqrt3)+\bar\Phi(a)^2)=o(1)\).
For each Poisson population the log error is bounded by its intensity times the sum of
pairwise violation probabilities, by the same union estimates. These give \(O(b_s^2
n\exp(-c^2/6))=o(1)\) in total. This proves \eqref{eq:G2}.

Compare this joint law with the following one. Draw the sites independently from \(\zeta_j\),
then draw the original array conditioned on including all the sites in \(K_j^0\). Relative to
the product of the original array law and \(U^{\otimes b_s}\), their densities on inclusion
are respectively \(V^{-b_s}\) and
\(\prod_i S_j(\|x_i\|)/(V_j^{b_s}p_j(X))\). Both are zero elsewhere. The ratio is \(1+o(1)\)
uniformly on the event of regularity and \(|V/V_j-1|\le n^{-10P}\) by \eqref{eq:G2}. That
event has probability \(1-o(1)\) under the first law, so the integral of the smaller of the
two densities tends to one. This proves total variation \(o(1)\), without an inverse moment
estimate for the random volume.

By \eqref{eq:D4} we can now draw the list from the same law \(\zeta_0^{\otimes b_s}\) in both
experiments, and condition it to be regular, at total cost \(o(1)\). Given the list, the \(N\)
rows of the first collection are independent Gaussian vectors restricted to
\[
            \mathcal A=\{Z: |Z\cdot x_i|\le a\text{ for all }i\}.
\]
The Poisson populations remain independent, with their original intensity measures restricted
to marks passing all sites for the Euclidean constraints. This follows by independence and the
disjoint-region property of \S\ref{sec:C.4}. The adjustable rows still have their independent
original law. In subsequent calculations we use the sites and base responses with the public
polyhedral approximation. The coupling of \S\ref{sec:D.5} applies unchanged, since the sites
in this experiment are independent of the adjustable rows.

\subsection{Directions far from the sites}\label{sec:G.2}

In \S\S\ref{sec:G.2}--\ref{sec:G.3} fix a regular list. Let \(q'\le n^F\), \(F=2B+10\), be a
budget for lists and a separate budget for projections as in Theorem~\ref{thm:B}. Write
\(\mathcal U=\{\pm x_i/\|x_i\|:1\le i\le b_s\}\). For any unit direction \(v\), let
\(d(v)=\operatorname{dist}(v,\mathcal U)\), taking this distance infinite for the empty list.
Call a passed point \(rv\), \(0<r\le1\), remote if
\[
                d(v)\ge 20/a,\qquad 1/r-1\le d(v)/a .
\]
This includes all such points when there are no sites. The radial condition
ensures that a site cannot explain away the initial signed test at a
remote point. Points failing that condition will be handled by the slope
of the Poisson cuts. For depth layer \(j\) as in \eqref{eq:depth}, let
\(M_{\mathrm{far},j}\) count a maximum packing of remote points at
separation \(C_{F,D}/L\). With probability at least \(1-n^{-9}\),
simultaneously for \(0\le j<J_r\),
\begin{equation}\label{eq:G3}
             M_{\mathrm{far},j}\le C q' L^{13} n^{-2}e^{4j}.
\end{equation}

To apply Lemma~\ref{lem:layer}, start the rows in the Gaussian law
restricted to \(\mathcal A\), a convex set of measure at least
\(1-2 b_s\bar\Phi(a)=1-o(1)\). Omitted tests now cost at most
\(\tau/\gamma_n(\mathcal A)\) in initial probability. It remains to
check the initial signed sum at \(b=a/(1-(j+1)/a^2)\).

By \eqref{eq:A6}, restricting to \(\mathcal A\) loses at most
\(\sum_{u\in\mathcal U}\Pr(Z\cdot v>b,\ Z\cdot u>a)\) in the
unnormalized signed expectation. For \(z=\|u-v\|\), a summand is at most
\(\bar\Phi(2a/\sqrt{4-z^2})\le\bar\Phi(a)e^{-a^2z^2/8}\) by addition
and \eqref{eq:A4}, with zero at \(z=2\). At most one signed axis has
\(z<1/3\). For this axis \(az\ge\max(20,j)\), since
\(j\le a^2(1-r)\le a d(v)\). Its cost divided by \(\bar\Phi(b)\)
is at most
\[
            \exp\{2(j+1)-\max(400,j^2)/8\}\le e^{-8},
\]
using the tail ratio in Lemma~\ref{lem:layer}. All other axes together
cost \(o(\bar\Phi(b))\), since \(a^2=L^3\). In \eqref{eq:A7} the
unrestricted expectation divided by \(\bar\Phi(b)\) tends uniformly to
\(2\sqrt\pi\,e^{-3}/(3\sqrt2)>10^{-2}\). Thus the lower bound for
the initial sum is preserved up to a constant. A union bound over the
layers proves \eqref{eq:G3}.

\subsection{A bound for the departure from each site}\label{sec:G.3}

A passed point at radius \(r\le1\) and direction \(v\) close to a site need not be costly. A
point much further inside the body than the site can sometimes be reached without seeing any
new constraint. We therefore count a departure only if
\begin{equation}\label{eq:G4}
               0<d(v)<20/a,\qquad 1/r-1\le d(v)/a.
\end{equation}
Let \(d_u\) be the maximum of \(d(v)\) over passed points satisfying \eqref{eq:G4} nearest to
a given \(u\in\mathcal U\), taking zero for an empty set. For all large \(n\) the nearest
signed direction is unique in \eqref{eq:G4}.

\begin{lemma}[Squared departures]\label{lem:departures}
For each fixed regular list and each strategy with the stated budgets, the following holds
with conditional probability at least \(1-n^{-9}\),
\begin{equation}\label{eq:G5}
                         \sum_{u\in\mathcal U} d_u^2
                                    \le C q' L^7/n^2 .
\end{equation}
Only full tests count in this estimate.
\end{lemma}

In particular the estimate will hold for the full tests on endpoints required in
\S\ref{sec:C.3}. In that simulation the other lists do not themselves count as departures.

\subsubsection{Rows close to equality}\label{sec:G.3.1}

Use dyadic scales \(d\) starting at \(d_0=C_{10}a L^2/n\), through the last scale with
\(d<20/a\). The constant \(C_{10}\) will be chosen sufficiently large. Work at one scale and
call an axis \(u\) used if some full pass nearest to it satisfies \eqref{eq:G4} with \(d\le
d(v)<2d\). For the analysis of this scale, label a row by \(u\) if
\begin{equation}\label{eq:G6}
    a-2d\le Z\cdot u\le a-d,\qquad
           Z\cdot w<a-2d\quad(w\in\mathcal U,\ w\ne u).
\end{equation}
These events are disjoint and imply membership in \(\mathcal A\). All other rows receive a
null label. The labels and the value \(z=Z\cdot u\) on every labeled row can be given as
additional initial data. We may also condition on the full null-label rows. No independence
between the analyses at different scales is needed.

For each \(u\), the expected number of rows with this label is between \(c H_d\) and \(C
H_d\), where \(H_d=nd/a\). Indeed \(\varphi(a)\le\varphi(z)\le e^{40}\varphi(a)\) in this
interval. Given \(z\), every transverse projection on another axis has total mean at most
\(a/2\) and residual variance at most one, using regularity and the deterministic projection
on \(-u\). The probability of violating any remaining restriction in \eqref{eq:G6} is at most
\(2 b_s e^{-\Omega(a^2)}\). Integrate and use \(N\asymp n/(a^2\bar\Phi(a))\) and
\eqref{eq:A4}. With failure probability smaller than \(n^{-30}\), all counts lie in \([c'
H_d,C' H_d]\). For a binomial count of mean \(\xi\), the moment bound \(\mathbb E e^{tX}\le
e^{\xi(e^t-1)}\) at \(t=\pm\log 2\) bounds the probability outside \([\xi/2,2\xi]\) by
\(2e^{-c\xi}\). Here \(H_d\ge C_{10}L^2\), so a union bound suffices. The total number of
labeled rows on this event is polynomial.

Conditional on these initial data, the transverse parts \(Z-zu\) on the labeled rows are
independent standard Gaussian vectors on their respective \((n-1)\)-dimensional spaces, each
restricted to the other inequalities in \eqref{eq:G6}, a convex cell of Gaussian probability
\(1-e^{-\Omega(L^3)}\) or greater. For \(e=\|v-u\|\in[d,2d)\) write
\[
          v=(1-e^2/2)u+e\sqrt{1-e^2/4}\,v_\perp,\qquad
             v_\perp\in u^\perp,\quad\|v_\perp\|=1 .
\]
Passing at \(rv\) implies, for every row labeled by \(u\),
\begin{equation}\label{eq:G7}
          (Z-zu)\cdot v_\perp
                  \le \frac{a/r-z(1-e^2/2)}{e\sqrt{1-e^2/4}}
                  \le 50 .
\end{equation}
For the last inequality the numerator is at most \(e+2d+a e^2/2\) by \eqref{eq:G4}, and
\(ae\le20\). The upper bound is a fixed constant even at very small scales.

\subsubsection{Computing the price at a fixed scale}\label{sec:G.3.2}

For clarity we give the martingale argument at the scale \(d\). We will use \emph{one target
direction per label} in a chosen set. This makes the precision cost proportional to the number
of labels even when each label has many rows. Use the post-disclosure argument of
\S\ref{sec:B.4} on these rows from the start. There is no need for an index-selection step or
any modification of binary tests.

In detail, regard a comparison concerning a labeled row as one binary observation of the
transverse vector, after subtracting the known part of the inner product. Exact projections
work the same way. Fix the initial data with the stated count bounds. At most \(n^{C_{D,F}}\)
observations concern labeled rows, since there are at most \(4q'\) comparisons per row and at
most \(q'\) projections in total. At most \(q'\) of these comparisons fail. Apply
\eqref{eq:B2} with the fixed threshold \(b=50\) in the definition of \(\rho,\beta,\delta\) and
with \(I\) calculated in the transverse space. Initially \(I\le1\) there. Conditional on the
successive history the row law still has exactly the form required in \S\ref{sec:B.1}. For a
lower bound one may even permit arbitrary exact projections of labeled rows at every stage
within the projection budget.

Take \(D_0\) large enough in terms of \(F,D\) that \(n^{-D_0/4}\) times the square of the
preceding polynomial bound is less than \(n^{-40}\), increasing \(D_0\) as needed below.
Except with probability \(O(n^{-25})\),
\begin{equation}\label{eq:G8}
      \sum_{\text{labeled observations}} c_t\le C q' L,\qquad
                               \max_t c_t\le k_0=C_{11} L.
\end{equation}
For the first assertion use \eqref{eq:B3} on the labeled rows with alternative failure
probability \(n^{-C_{D,F}-2}\). The total alternative cost for passes is at most one and that
for failures is \(O(q'L)\). The projection terms are unchanged. For the second assertion use
the exponential tail in \S\ref{sec:B.1} and take \(C_{11}\ge 4D_0\) large. The exceptional
probabilities in \eqref{eq:G8} are charged once, independently of which labels and target
directions are used.

For a fixed set of \(h\ge1\) labels use levels \(k=2^j k_0\) as in \S\ref{sec:B.4}. The
initial cap is \(\lceil C' h H_d\rceil\) intervals, and the cap at each higher level is
\(\lfloor C q'L/k\rfloor\) by \eqref{eq:G8}, since each visited row there has accumulated at
least \(k-1\) in charges. Ignore excess intervals even on exceptional histories. There are
\(O_{F,D}(L)\) levels with positive caps. For each label choose coordinates on its transverse
space and use a single noisy unit direction in this space for every row of that label. At level \(k\) take
\(K=8k\), \(b=50\), \(s=C_2 K A_b L\) and the degree from
Lemma~\ref{lem:noisy}. In particular \(A_b\) is an absolute constant.

Use the interval rule including the predictable correction in \S\ref{sec:B.4}, with the
label's noisy vector in place of \(W_{j_i}\). At fixed arguments the product in \eqref{eq:B5}
remains a martingale since only one row has an update at a time. The prior on the \(h\)
arguments uses independent centered Gaussians of precision \(s\), and the cost of shifting
them to the target directions is \(hs/2\). In \eqref{eq:B6} replace \(D_0 L\) in the Markov
threshold and choice of \(\lambda\) by \(C_{12}hL\) for \(C_{12}>D+50\). There are at most
\((2n^D)^h\) choices of the label set. As in \eqref{eq:B10}, include
all dyadic caps up to the prescribed cap at each higher level, taking the
least one covering the actual count \(\mathcal N_k\). A union bound over label
sets, \(h\), levels and caps gives, with failure probability \(O(n^{-25})\),
bounds on the absolute expected martingale sums under all shifts of
\begin{equation}\label{eq:G9}
           C h L\sqrt{H_d}\quad\text{at the first level},\qquad
           C\sqrt{h \mathcal N_k k L}\quad\text{at a higher level}.
\end{equation}
These expectations integrate only the argument noise. As in \eqref{eq:budget},
\(\sum_{k>k_0} k \mathcal N_k\le C q'L\) by \eqref{eq:G8}. Hence the higher
levels together cost at most \(C L^{3/2}\sqrt{h q'}\) by Cauchy--Schwarz.

To verify that the bounded interval rule gives the desired change, first fix a history
satisfying \eqref{eq:G8}. For each visited row \(2I\le4k\) before its updates, and
\(2I'\le6k\) on prospective outcomes of charge at most \(k\). Thus each actual observation
costs \(O(n^{-D_0/2})\) in the expected magnitude of the predictable correction by
\eqref{eq:B11}, since larger charges have conditional probability \(O(e^{-k})\). Each current
and realized endpoint polynomial exceeds three in absolute value with probability
\(O(n^{-D_0})\) by \eqref{eq:B8}. Summing over all observations and using Markov for the
corrections bounds the chance of any stop by \(O(n^{C_{D,F}-D_0/2})\) under the shifted list,
for \emph{each} choice of labels and directions. By the same Cauchy--Schwarz estimate as after
\eqref{eq:B11}, the cost of stops, the sum of the corrections and the bias \(2n^{-D_0}\) per
interval together are \(o(1)\) uniformly. This comparison does not use a union bound on
sampled noisy arguments for different targets. Consequently \eqref{eq:G9} controls the true
signed test changes through the end of the transcript, up to this error.

Now take the actual \(h\) used labels at this scale, choosing one witnessing \(v_\perp\) for
each. Initially the integral in \eqref{eq:A7} with \(b=50\) gives a strictly positive constant
per row. The restriction of mass \(1-e^{-\Omega(L^3)}\) or greater changes the expectation of
a function bounded by one by \(o(1)\). At the end every row for every used label obeys
\eqref{eq:G7} under its final law, so the final sum is nonpositive by \eqref{eq:A6}. Hence, if
\(h>0\),
\[
               c h H_d\le C h L\sqrt{H_d}
                              +C L^{3/2}\sqrt{h q'}+o(1).
\]
The constant \(C_{10}\) defining \(d_0\) may be chosen after all constants in this inequality,
since the count comparisons were uniform over \(0<d<20/a\). With this choice \(H_d\ge C_{10}
L^2\) absorbs the first term, giving
\[
                       h d^2\le C q' L^3 a^2/n^2 .
\]
If no label is used the same estimate is trivial. Sum over \(O(L)\) scales, allowing a factor
four for the dyadic intervals. Here we count all full passes, at most two per list and
therefore at most \(2q'\) in total. Smaller departures
therefore contribute at most \(2q' d_0^2=O(q'L^7/n^2)\). A union bound over the scales proves
Lemma~\ref{lem:departures}.\hfill\(\square\)

\subsection{Entropy in the presence of the sites}\label{sec:G.4}

Simulate the base histories with a cap \(L\le q\le n^3/\varepsilon^2\) on calls, as in
\S\ref{sec:C.4}, giving the common exact moments. The sites are the same initial data in both
laws after \S\ref{sec:G.1}. For lines use the conditional calculation of \S\ref{sec:C.3} with
the product law from \S\ref{sec:G.1}, retaining the full internal record
after each call. We can use \(q'=C q\) lists and projections in the
estimates \eqref{eq:G3} and \eqref{eq:G5}, with failure probability at most \(n^{-9}\) from
the simulation. As before one can fix all marks to apply those estimates, by conditional
independence. We evaluate the probability of exposing a fresh mark over the space of possible
marks. The list of passed points or nonempty chord endpoints has at most \(2q\) members. Only
these locations are used for exposing marks.

Fix a collection \(l\) of \S\ref{sec:D} and write \(h=1024 a^2/c\) as in \S\ref{sec:D.1}. For a
unit direction \(v\) and \(0<r\le1\), exposing a previously unobserved vector \(Y\) needs
\[
            |Y\cdot v|> c+lh(1/r-1).
\]
Indeed the base polyhedral approximation can only raise this threshold. Moreover this vector
must have passed every site in the original Euclidean constraints. If \(u\) is a signed site
direction, regularity gives
\begin{equation}\label{eq:G10}
             |Y\cdot u|\le c+lh\,z_u,\qquad
           z_u=1/\|x_i\|-1\le 100 P L/n .
\end{equation}
This restriction is on the domain of the Poisson intensity measure. There is no conditioning
factor in that measure.

Points deeper than \(J_r\) in the variable \(a^2(1-r)\) cost
\(O(q p_c n^{-4})\) by the depth estimate of \S\ref{sec:C.4}.
For remote points in the layers the same proof bounds the cost by
\[
        C p_c\left(\sum_{j<J_r} e^{-512j}M_{\mathrm{far},j}
                            +q n^{-4}\right).
\]
Assign each remaining positive-radius point to a nearest signed axis \(u\),
breaking ties by index. Outside a set of measure at most \(C q p_c n^{-4}\),
all these points satisfy
\[
                      |Y\cdot(v-u)|\le C_{13}\sqrt L\,d(v)
\]
by the Gaussian tail bound for the fixed list. When \(d(v)\ge d_0\)
and \(1/r-1>d(v)/a\), exposure is impossible there, even at a large
angular distance. Indeed \(z_u\le d(v)/(2a)\) for large \(n\), and
\(lh/(2a)=512 l a/c>C_{13}\sqrt L\). Thus the only remaining points
either have \(d(v)<d_0\), including \(v=u\), or satisfy \eqref{eq:G4}.
By \eqref{eq:G10} exposure requires
\[
             c-C_{13}\sqrt L\,(d_0+d_u)<|Y\cdot u|
                                          \le c+lh\,z_u .
\]
Since \(d_u\le20/a\), the Gaussian density in this interval is at most \(C\varphi(c)\), by
\(c\sqrt L/a=O(L^{-1/2})\). The probability is therefore at most
\begin{equation}\label{eq:G11}
             C p_c\big(L d_u+L^{9/2}/n\big)
\end{equation}
by \eqref{eq:A4}, \(L d_0=C_{10}L^{9/2}/n\) and
\(c l h z_u=O(L^4/n)\) from \eqref{eq:G10}.

At most \(2\min(b_s,q)\) signed axes can have a point from the list assigned to them. By
\eqref{eq:G5} and Cauchy--Schwarz, the sum of \eqref{eq:G11} over these axes is at most
\[
             C p_c\, L^{9/2}\sqrt{q\min(b_s,q)}/n .
\]
The estimate uses the \(d_u\) of the full simulation, which only increases the bound. On the
exceptional histories we can bound the entire measure by \(2q p_c\), regardless of how the
policy chose its points. Combining \eqref{eq:G3}, \eqref{eq:G5} and the interior estimate, the
expected measure of the exposed region in each collection, restricted to the still possible
marks after the sites, is at most
\[
       C p_c\left(\frac{q L^{13}}{n^2}
              +\frac{L^{9/2}}{n}\sqrt{q\min(b_s,q)}\right).
\]
The disjoint-region calculation of \S\ref{sec:C.4} and \S\ref{sec:D.1} thus bounds the
relative entropy between the two simulated experiments by
\begin{equation}\label{eq:G12}
        C\varepsilon^2\left(
             \frac{q L^{16}}{n^3}
           + \frac{L^{15/2}}{n^2}\sqrt{q\min(b_s,q)}\right).
\end{equation}
We have used the same law for the sites and the conditional barrier in the comparison. These
variables give zero initial contribution.

If \(q\) is at most a small constant times \(n^2/(\varepsilon^2 L^{15/2})\), the first term tends
to zero and the second is small by \(\min(b_s,q)\le q\). If \(q\) is at most a small constant
times the inner minimum of \eqref{eq:G1}, use \(\min(b_s,q)\le b_s\) instead. Thus throughout
the claimed range the entropy can be made less than \(1/100\). All changes in the joint
experiments, including the simulated responses for the completed polytopes, together cost
\(o(1)\) in total variation. The input volumes on the two original laws concentrate as in
\S\ref{sec:D.5}. Truncate an expected-cost algorithm and threshold the estimate as in
\S\ref{sec:C.5}. This contradicts \eqref{eq:G12} and proves
Theorem~\ref{thm:F}.\hfill\(\square\)

The \(b_s^{-1}\) term in \eqref{eq:G1} is a lower bound. It comes from the sum of squared
departures in \eqref{eq:G5} and a sum of first-order changes in the exposed measures. A
matching general algorithm with these samples would require an additional argument.

\section{Partial information about supporting normals}\label{sec:H}

We first extend the packing argument to row lengths, then explain how to recover the selected
supporting normal at an endpoint. The proof for centering and second moments uses a different
family of polytopes. In both arguments the information in a length must be accounted for even
if the policy subsequently requests only a single coordinate.

\subsection{Packing when the row lengths are disclosed}\label{sec:H.1}

In Theorem~\ref{thm:B} allow the norm of every newly disclosed row to be given once,
immediately \emph{after} the binary test causing disclosure. The same conclusion holds. In the
modification in \S\ref{sec:B.1} we continue to give the norm when a deterministic answer
causes disclosure. For the proof the norm observation belongs to the subsequent observations.
We treat this observation separately from the earlier test for the selection rule of
\S\ref{sec:A.3}.

Let \(f_h(r)\) be the density of the norm of a standard Gaussian vector in \(h\ge1\) dimensions,
\[
      f_h(r)=\frac{2^{1-h/2}}{\Gamma(h/2)}r^{h-1}e^{-r^2/2}
                        \quad(r>0).
\]
There is an absolute \(C\ge e\) bounding every \(f_h\) and also the density of \(\|G+z\|\) for
any deterministic \(z\). In fact for \(h\ge2\) the density is maximal at \(r_*=\sqrt{h-1}\),
and on \([r_*,r_*+1]\) its log has second derivative at least \(-2\), so its integral bounds
the maximum times \(e^{-1}\). The case \(h=1\) follows from \(f_1(r)=2\varphi(r)\). For a
shift \(z\) the radial density is a mixture of \(f_{h+2j}\) with weights
\(e^{-\|z\|^2/2}(\|z\|^2/2)^j/j!\). To see this, integrate \(e^{rU\cdot z-\|z\|^2/2}\) over a
uniform unit direction \(U\). The odd terms vanish and the moment of \(U_1^{2j}\) is
\((2j-1)!!/[h(h+2)\cdots(h+2j-2)]\), by division of Gaussian moments using independent radius
and direction, with value one at \(j=0\). Substituting into the series gives the mixture term
by term.

Once the norm has been observed, measure orthogonal coordinates as in \S\ref{sec:B.1}. Let
\(d\) be the dimension of their span and \(m\) the observed vector. On the residual space of
dimension \(h=n-d\), the conditional law is uniform on the sphere of a known radius \(r\),
restricted to a cell of relative surface measure \(\alpha>0\). For \(h=1\) use counting
probability on two points. The formula follows from rotational invariance and disintegration
in the observed coordinates. Distinct rows remain independent. The radius is positive almost
surely until the last dimension is observed.

For \(h\ge1\) now use
\begin{equation}\label{eq:H3}
 I=\log\frac{C}{\alpha f_h(r)}+\|m\|^2/4
                              +(d+1)\log(1/\delta),
\end{equation}
where \(\beta,\delta\) are as in \S\ref{sec:A.2}. For \(h=0\) use
\(I=\|m\|^2/4+n\log(1/\delta)\). Then \eqref{eq:B2} still holds. Indeed for a standard
residual Gaussian \(G\) before conditioning, the law of \(G\) given \(\beta G+\delta G'=x\) is
\(N(\beta x,\delta^2 I_h)\) with \(G'\) independent standard Gaussian. The conditional radial
density is bounded by \(C/\delta\). By Bayes' formula the density of the smoothed vector given
radius \(r\), relative to standard Gaussian, is at most \(C/(\delta f_h(r))\). Further
restriction to the cell costs \(1/\alpha\). The measured coordinates are treated exactly as in
\eqref{eq:B2}.

Use the same positive-increment charges \(c_t=(I_{\mathrm{after}}-I_{\mathrm{before}})_+\). At
a binary test they are still the negative log of the probability of the answer. At initial
disclosure of length, let \(p\ge\tau\) be the mass of the current cell. The density of the
length is \(w(r)=f_n(r)\alpha(r)/p\), where \(\alpha(r)\) is the fraction of the sphere inside
the cell. Hence
\begin{equation}\label{eq:H4}
    \mathbb E[e^{c_t/2}\mid\text{past}]
       \le 1+\sqrt{C/\delta}\int_0^\infty\sqrt{w(r)}\,dr
       \le 1+C'\delta^{-1/2} n^{1/4}.
\end{equation}
On \([0,2\sqrt n]\) use Cauchy--Schwarz. On the rest use \(p^{-1/2}\int\sqrt{f_n}\), inserting
the factors \(e^{r^2/8}\) and \(e^{-r^2/8}\) and applying Cauchy--Schwarz. The first squared
integral is at most \(2^{n/2}\) and the second at most \(C e^{-n}\). Since
\(\log(1/\tau)=O(L^3)\), this tail is negligible.

For a nonredundant scalar projection on the remaining sphere let \(z\) be its normalized
value, \(r'=\sqrt{r^2-z^2}\). In dimension \(h\ge2\) the density on \((-r,r)\) is
\[
        \varphi(z)\frac{r}{r'}
                    \frac{f_{h-1}(r')\alpha'(z)}{f_h(r)\alpha}.
\]
Here \(\alpha'(z)\) is the fraction passing the previous cell in the remaining slice. This is
the joint Gaussian calculation in the coordinate and remaining norm, with Jacobian \(r/r'\) in
changing to total norm. The ratio of the cell and density factors cancels against the
exponential of the increment of \eqref{eq:H3}. Thus
\[
     \mathbb E[e^{c_t}\mid\text{past}]\le
             1+\frac{1}{\delta\sqrt{2\pi}}\int_{-r}^r
                       e^{-z^2/4}\frac{r}{\sqrt{r^2-z^2}}\,dz
             \le 1+C'/\delta .
\]
On \(|z|\le r/2\) bound the ratio by two. Elsewhere bound the integral by \(\pi r
e^{-r^2/16}\). In dimension one the last projection completes the vector. The increment is
\(\log(\alpha f_1(r)/C)+r^2/4\le0\) regardless of the observed sign. This case does not
require a density on a zero-dimensional sphere.

There are at most \(q\) norm observations, so exponential Markov at parameter \(1/2\) in
\eqref{eq:H4} still gives \(O_F(qL)\) total charge outside an event of probability at most
\(n^{-D_0}\). At a subsequent step the uniform tail bound is now \(C n^{1/4}(1+\delta^{-1})
e^{-k/2}\). This suffices both for the bound on the maximum charge in \S\ref{sec:B.1} and for
\eqref{eq:B11}, as \(k\ge L^3\). The proofs of \eqref{eq:B4}--\eqref{eq:B10} need only
linearity under averaging the posterior, the density estimate and those charge bounds. In
particular the correction for very large charges uses the subdensity averaged over the entire
exceptional region, valid also for radii. This proves the extension of the packing assertion
of Theorem~\ref{thm:B}.

\subsection{Endpoints, ties and volume}\label{sec:H.2}

Use the polytopes of \S\ref{sec:D}. At every call compute the base barrier chord by
\S\ref{sec:C.3}, giving row lengths as in \S\ref{sec:H.1}. Also measure the first coordinate
of each disclosed barrier row once. When its residual space is reduced to dimension one,
automatically make the final scalar measurement as well. These additional measurements cost at
most two per disclosed row. The extra last measurement avoids a discrete ambiguity when
deciding ties.

Give the Poisson marks violating their inequalities at the two endpoints as in
\S\ref{sec:C.4}. Compute the final endpoints. For the base polytopes the active facet normals
there come from the public constraints, the disclosed marks, and the disclosed barrier rows,
almost surely. Here are the details for an adaptive policy.

\begin{itemize}
\item Conditional on the full internal record \(\mathcal H_t^{\rm sim}\)
through the chord calculation, an undisclosed barrier row has a
Lebesgue density. Conditional on all measured values and test results, a disclosed row with a
residual space of dimension at least two has a surface density there. For the tie test the
endpoint is a fixed vector at this history, computed without any further access. In the first
case equality at a nonzero point has probability zero. In the second, if the endpoint vector
has nonzero component in the residual space, equality cuts out a set of sphere measure zero.
If it has zero component, the test is determined by the measured part. Fully revealed rows can
be tested directly. These conditional statements follow by fixing the policy seed and using
the row disintegrations in \S\ref{sec:B.1} and \S\ref{sec:H.1}. For this argument one can fix
the entire mark array independently in advance.
\item With the barrier array fixed, previously unreported marks have the continuous intensity
on the remaining region after all exposures. An equality at an endpoint computed from the
reported marks and the barrier has zero intensity, since each of the finitely many candidate
linear faces imposes an equality in the Gaussian mark. Disclosed marks and the public
constraints can all be checked for ties. These statements hold over the finite run, including
queries selected to repeat an earlier endpoint.
\item The polar \(K^\circ=\{g:g\cdot y\le1\ \text{for all }y\in K\}\) of a polytope with zero
in its interior is the convex hull of the finite list of normals in offset-one form. Indeed
the listed normals are in the polar. If a point is outside their hull, its displacement from
its closest point in that hull separates it strictly by the squared-distance minimum. The
maximum of the linear functional on the list is positive for every nonzero functional by
boundedness of the polytope. Dividing by this maximum gives the violating primal point. A
maximizer on a boundary direction is therefore in the hull of the active normals, and
successive coordinate maximization selects a listed one. For the barrier the candidates are
\(\pm Z_i/a\). Their first coordinates almost surely distinguish them from each other and all
normals coming from the independent arrays and public constraints, by the original continuous
distribution and finiteness. The public common dilation changes their scale in a known way.
Thus the measured first coordinates suffice to resolve every comparison involving a barrier
row. All other comparisons can be evaluated from known data.
\end{itemize}

Consequently the selected length is available and each of the \(k\) projections costs at most
one further projection on a disclosed row. No search for the lexicographic maximizer among
arbitrary ties is being charged at zero information cost. In particular a deterministic
implementation retaining only the inequalities that shortened an interval could fail at a tie
with a previously seen constraint.

Let \(Q\) be a bound on the total number of calls and \(J\) a bound on all the scalar
requests, allowing their number at an endpoint to be chosen adaptively. We first consider a
deterministic budget \(Q+J\le b_*\), where the left side can also denote the realized total,
capped at \(b_*\) on all histories. For \(L\le b_*\le n^3/u^2\), except with probability at
most \(n^{-12}\) over the joint simulation, the numbers of first-failure lists, length
disclosures and projections are each \(O(b_*)\). This follows by the last estimate of
\S\ref{sec:C.3} with at most \(b_*\) calls. Theorem~\ref{thm:B} with \S\ref{sec:H.1} now gives
\eqref{eq:C7} with \(q L^{13}\) replaced by \(C b_*L^{13}\). All information about the Poisson
populations given by the new responses is a function of the exposed marks, the seed and the
barrier, the same data as in the proof of \eqref{eq:C9}. In particular one must condition on
the barrier to compute the likelihood, and one must apply the packing bound \emph{without}
making that array available to the policy. The same two uses of independence as in
\S\ref{sec:C.4} give entropy at most
\[
                             C u^2 b_* L^{16}/n^3 .
\]
For the exact moment adjustment a fresh full cut is almost surely never exactly tight at a
simulated endpoint, conditionally on the base and the seed. A weaker fractional cut cannot be
tight there if the full cut passes strictly. Thus the same \(o(1)\) coupling error as in
\S\ref{sec:D.5} covers the reported normal data as well. This proves the volume bound in
Theorem~\ref{thm:G} by the earlier testing argument and \(J\le 2kQ\), and more generally
\begin{equation}\label{eq:H5}
              \sup_K\mathbb E_K[Q+J]
                              =\Omega_{B,m}(n^3/(u^2 L^{16}))
\end{equation}
for unrestricted allocation of the measurements. To pass to the expectation, cap this combined
cost and use Markov as in \S\ref{sec:C.5}. In \eqref{eq:H5} and below \(Q,J\) inside
expectations denote actual counts.

\begin{theorem}[Samples and normal measurements together]\label{thm:joint}
Under the promises of Theorem~\ref{thm:F}, allow also the supporting normal
observations of Theorem~\ref{thm:G}, with unrestricted adaptive allocation
of scalar products. The lower bound \eqref{eq:G1} holds for
\(\sup_K\mathbb E_K[Q+J]\). In particular, with at most \(k\) products
per endpoint the call bound is \eqref{eq:G1} divided by \(1+2k\).
\end{theorem}
\begin{proof}
Make the change of sample law in \S\ref{sec:G.1} first. Conditional on the
regular list, the barrier has independent rows with densities and the
unobserved marks have restricted continuous intensity. The preceding
simulation and tie tests therefore apply, including the coupling of the
adjustable rows. The number of lists and projections is \(O(b_*)\) with
the same exceptional probability when \(Q+J\le b_*\). Here we condition on the regular list
and use the full simulator record of \S\ref{sec:C.3} for the row updates.
For the remote estimate \eqref{eq:G3}, apply \S\ref{sec:H.1} to rows starting in
\(\mathcal A\). Selection still precedes observation of length, and the
cell at disclosure still has Gaussian mass at least \(\tau\).

For departures we give more information at the start of the analysis of
each scale in \S\ref{sec:G.3.1}. In addition to the labels, the axial
coordinates and the null rows, give the residual radius of every labeled
row. This determines every original row length. We check that, except
with probability \(O(n^{-25})\) per scale, in residual dimension \(h=n-1\)
all these rows start with
\[
    |r/\sqrt h-1|\le n^{-1/4},\qquad f_h(r)\ge n^{-C},\qquad
    \alpha(r)\ge1-e^{-c L^3}.
\]
Here \(\alpha(r)\) is the fraction of the sphere passing the other
inequalities of \eqref{eq:G6}. Before imposing them, the first failure
probability is \(e^{-\Omega(\sqrt n)}\) by exponential Markov for
\(\|G\|^2\) at parameters \(\pm n^{-1/4}/4\). On \([0,2\sqrt n]\)
the probability of \(f_h(r)<n^{-C}\) is at most \(2\sqrt n\,n^{-C}\).
The mean of \(1-\alpha(r)\) is \(e^{-\Omega(L^3)}\) by
\S\ref{sec:G.3.1}, so Markov applies with a smaller \(c>0\).
Conditioning on the other inequalities multiplies these bounds by at
most two. Choose \(C\) large enough for the polynomial count of labeled
rows and take a union bound.

At such radii the initial cost \eqref{eq:H3} is \(O(L)\) for the
transverse vector, with \(b=50\). Its initial signed expectation in
every transverse direction is bounded below by a positive constant.
Indeed a coordinate of the unrestricted sphere has the law of
\(rG_1/\|G\|\), which converges to a standard Gaussian uniformly over
the stated range of \(r\) when tested against the bounded continuous
function in \eqref{eq:A6}. The restriction changes its expectation
by \(o(1)\), and \eqref{eq:A7} is positive at \(b=50\).
The remaining row laws are conditionally independent. Enlarge
\(C_{11}\) so that \(k_0\) in \eqref{eq:G8} is at least twice each
initial cost. The binary and spherical projection estimates of
\S\ref{sec:H.1} give \eqref{eq:G8} for subsequent charges, with no
length charge. Visiting a higher level still costs at least half its
value in increments. Hence \eqref{eq:G9} and the proof of
Lemma~\ref{lem:departures} apply unchanged. Nothing in this argument
requires the auxiliary initial data to be available for estimating volume.

Use \eqref{eq:G12} with \(b_*\) in place of \(q\). The same truncation
and testing argument proves the assertion.
\end{proof}

\subsection{Detecting a shift by centering or a second moment}\label{sec:H.3}

We now prove the second assertion of Theorem~\ref{thm:G}. Its inputs need not be symmetric.
We use the common Gaussian shift from the membership lower bounds for centering
\cite{LPST} and for both matrix tasks at constant accuracy~\cite[Theorem~2]{PW}.
There are two issues with using a shift at small error. A uniform bound
\(o(1)\) on the error in a mean does not suffice when \(u\) tends to zero. Also, a shift of
size \(u\) changes the outer product of a zero mean only at order \(u^2\). We obtain a uniform
first-order estimate by differentiating an integral against a radial law and use a known
translation to make the second moment sensitive at first order.

In the rest of this section use new parameters
\begin{equation}\label{eq:H8}
    b^2=1000(B+2)L,\qquad N=\left\lceil\frac{n}{b\varphi(b)}\right\rceil,
    \qquad \lambda=16bu/n,\qquad X_i=Z_i+\lambda G ,
\end{equation}
where \(G,Z_1,\ldots,Z_N\) are independent standard Gaussian vectors. In particular \(N\) is
polynomial in \(n\) for fixed \(B\). With \(v=0\) for centering and \(v=2e_1\) for the second
moment, take the polytope
\begin{equation}\label{eq:H9}
   K_v=\{y\in[-3\sqrt n,3\sqrt n]^n:
               X_i\cdot(y-v)\le b\sqrt n,\ 1\le i\le N\}.
\end{equation}
Write \(H=16uG/\sqrt n\). We restrict the geometric estimates to
\[
   0.95\le\|G\|/\sqrt n\le1.05,\qquad |G_1|\le n^{1/4},
\]
an event of probability \(1-o(1)\) by Gaussian moments. In particular \(\|H\|\le9\) and
\(|H_1|=o(u)\). The analysis of the transcript below is under the original unconditioned law.

\begin{lemma}[Effect of the shift]\label{lem:shift}
With probability \(1-o(1)\), \( (b/4)B_n\subseteq K_v\subseteq 2\sqrt n B_n\). For some
deterministic \(\kappa_n\to1\), the mean and covariance of its uniform probability satisfy
\begin{equation}\label{eq:H10}
       m_{K_v}=v-H+o(u),\qquad
       C_{K_v}=\kappa_n I_n+o(u)
\end{equation}
in Euclidean and operator norms, respectively, uniformly over the stated accuracies.
\end{lemma}

\begin{proof}
Let \(P=\{y:Z_i\cdot y\le b\sqrt n,\ i\le N\}\), and take \(R=1.001\).
With high probability all \(\|Z_i\|\le2\sqrt n\) and \(P\subseteq R\sqrt n B_n\).
Indeed, at each unit direction the probability that all projections are at most \(b/1.0005\) is at most
\(\exp(-N\bar\Phi(b/1.0005))\le\exp(-n^{1+c})\) for some \(c>0\) by \eqref{eq:A4}.
A net of mesh \(10^{-5}b/\sqrt n\) has size \(\exp(O(nL))\) and the norm bound transfers the
projection bound to \(b/R\) everywhere. The norm bound also gives \((b/2)B_n\subseteq P\).

The map
\[
              \Psi_H(y)=\frac{y}{1+H\cdot y/n}
\]
takes \(P\) onto the shifted intersection before translation. Indeed on a ray in direction
\(w\) the old radial endpoint is \(b\sqrt n/\max_i Z_i\cdot w\). Adding \(\lambda G\cdot w\)
to that maximum gives exactly the new endpoint, since \(\lambda G/(b\sqrt n)=H/n\). Both
maxima are positive, and the denominator of the map is \(1+O(n^{-1/2})\) throughout the ball
just obtained. Thus \(K_v=v+\Psi_H(P)\), with the cube inactive and the asserted ball bounds
for large \(n\). Differentiating the map, or using the rank-one determinant formula, gives
Jacobian \((1+H\cdot y/n)^{-n-1}\).

We next compare the required integrals over \(P\) to deterministic radial integrals. Use
uniform measure \(U_R\) on \(R\sqrt n B_n\) and set
\[
   r=\|y\|/\sqrt n,\quad S(r)=(1-\bar\Phi(b/r))^N,\quad
   V=\int S(r)\,dU_R,\qquad d\zeta=S(r)\,dU_R/V .
\]
Here \(V\ge R^{-n}(1-\bar\Phi(b))^N\ge e^{-0.002n}\) for large \(n\), since
\(N\bar\Phi(b)=O(n/b^2)\). Under \(\zeta\) we have \(r\to1\) in probability. For fixed
\(\eta>0\), the probability below \(1-\eta\) is at most \((1-\eta)^n/(1-\bar\Phi(b))^N\) for
\(0<\eta<1\). Above \(1+\eta\) use \(S(1+\eta)\le\exp(-n^{1+c_\eta})\) whenever this range is
nonempty.

For \(j=0,1,2\) define the tensor
\[
       F_j(y,H)=y^{\otimes j}(1+H\cdot y/n)^{-n-1-j}
\]
with tensor power zero equal to one, and put \(M_j=V^{-1}\int_P F_j\,dU_R\). When the ball
bounds above hold, change of variables by \(\Psi_H\) gives exactly
\[
       m_{K_v}=v+M_1/M_0,\qquad
       C_{K_v}=M_2/M_0-M_1 M_1^\top/M_0^2 .
\]
We estimate the integrals without conditioning on the ball bounds. At fixed \(H\) the
expectation of \(M_j\) is \(\mathbb E_\zeta F_j\) by independence and the definition of \(S\).
All entries of the \(M_j\) differ from their means by at most \(n^{-B-4}\) simultaneously with
conditional probability \(1-o(1)\), uniformly in such \(H\). To see this, repeat the pair
estimate of \S\ref{sec:C.2}. At absolute angular correlation at most \(1/2\) the relative
joint survival error is bounded by
\[
   C N\{\bar\Phi(2b/(\sqrt3 R))+\bar\Phi(b/R)^2\}\le n^{-50(B+2)}
\]
by \eqref{eq:A4} and \eqref{eq:H8}. Each entry is bounded by \(C n\exp(3|H\cdot y|)\) on the
ball. Its absolute \(\zeta\)-integral is \(O(n)\), since the moment generating function of a
projection of \(\sqrt n\) times a uniform unit direction is bounded by that of a standard
Gaussian by the even moments in \S\ref{sec:H.1}. Thus the contribution to the normalized
variance from these pairs is \(O(n^{2-50(B+2)})\). For exceptional directions use the bound
\(\sqrt2(7/6)^{-(n-1)/2}\) from \S\ref{sec:C.2}, the uniform size \(\exp(O(\sqrt n))\) of the
integrands and \(V^{-2}\le e^{0.004n}\). This leaves an exponentially small contribution.
Chebyshev and a union bound prove the assertion. Only the realized \(H\), independent of the
\(Z_i\), is needed here.

It remains to evaluate the deterministic moments. By rotation take \(H=h e_1\), \(0\le
h\le9\). The first two coordinates of \(y\) under \(\zeta\) converge jointly to independent
standard Gaussians, by representing the direction as a normalized Gaussian and using
\(r\to1\). For monomials of degrees zero through two in these coordinates, the expectations
defining \(F_j\) and their first derivatives in \(h\) converge uniformly to the corresponding
Gaussian expectations with weight \(e^{-h y_1}\) and their derivatives. Indeed on compact sets
the scalar factors and their derivatives converge uniformly. Through two derivatives the
integrands are bounded by
\[
           C(1+|y_1|+|y_2|)^4 e^{20|y_1|},
\]
with uniformly bounded second moments by the projection bound above. Truncation and a finite
grid in \(h\) give the claimed uniform convergence. By symmetry the only possible mean
direction is \(e_1\) and there are only two covariance eigenvalues, along it and on its
orthogonal complement.

The limiting normalizer is \(e^{h^2/2}\), bounded away from zero. After division by the zeroth
integral and subtraction of the squared mean for the covariance, the limiting mean is \(-h
e_1\) and the limiting covariance is \(I_n\) in these two components, by completing the
square. At \(h=0\) the deterministic mean is exactly zero and the covariance exactly
\(\kappa_n I_n\) with \(\kappa_n=\mathbb E_\zeta r^2\to1\). Integrating the uniform derivative
errors from zero therefore gives errors \(o(h)\) relative to \(-h e_1\) and \(\kappa_n I_n\),
respectively. The simultaneous entry errors cost \(O(n^{-B-3})=o(u)\) in operator norm after
normalization, since the deterministic mean and second moment are bounded in norm. Translation
proves \eqref{eq:H10}.
\end{proof}

\paragraph{Recovering a direction.}
A successful rounding on the event of \eqref{eq:H10} has
\(\|m_{K_0}-z\|\le u\sqrt{\|C_{K_0}\|_{\mathrm{op}}/(1-u)}\le2u\), by the lower matrix
inequality for \(A\). Since \(\|H\|\ge15u\), normalizing \(-z\) gives a vector with constant
correlation with \(G/\|G\|\).

For the second task let \(\Pi=I-e_1 e_1^\top\), \(t=\|\Pi H\|\ge14u\) for large \(n\), and
\(S=\mathbb E YY^\top\) for \(Y\) uniform on \(K_{2e_1}\). By Lemma~\ref{lem:shift},
\[
  \Pi S e_1=-2\Pi H+o(u),\qquad
  S_{11}=5+o(1),\qquad
  \|\Pi S\Pi\|_{\mathrm{op}}\le 1+t^2+o(1).
\]
The spectral guarantee implies
\[
   \|\Pi(\widehat S-S)e_1\|
     \le u\sqrt{S_{11}\|\Pi S\Pi\|_{\mathrm{op}}}\le 0.7\,(2t).
\]
For the first inequality conjugate the error by \(S^{-1/2}\) and test against a unit vector in
\(e_1^\perp\). For the second use \(u/t\le1/14\) and \(u\le1/2\). Thus \(-\Pi\widehat S e_1\)
is within \(0.8\,(2t)\) of \(2\Pi H\) for large \(n\). After normalization its inner product
with \(G/\|G\|\) is bounded below by an absolute positive constant. In either task choose a
fixed unit vector if normalization fails. We have reduced successful estimation to producing a
unit vector \(w\) with \((w\cdot G)^2\ge c n\) on an event of constant probability.

\subsection{Information in projections and lengths}\label{sec:H.4}

The shift in \eqref{eq:H8} is small in each row. We bound what an adaptive transcript can
learn about it even when the algorithm uses a measured norm to select its next direction. Work
at \(G=g\) and write \(\mathbb E_g\) for conditional expectation in this experiment.

A transcript \(T\) consists of an independent seed, a discrete string with at most \(P_0\)
possibilities, and measurements of the array. The string lists at most \(s\) rows. With the
seed and string fixed we can run a procedure, called the forced run, that reads lengths of
listed rows and at most \(l\) scalar projections of these rows, choosing each direction using
the data so far. The transcript is obtained by using the unique consistent string. More
precisely, for almost every array exactly one string is consistent, and given the seed, string
and forced measurements, consistency is the intersection of one condition per row. The forced
measurements agree with the actual ones on that event. We allow arbitrary completions within
the same budgets on inconsistent histories. This description avoids assigning a discrete cost
to a real answer.

\begin{lemma}[Conditional mean energy]\label{lem:forced}
For polynomial bounds \(s,l\), the preceding transcripts satisfy
\begin{equation}\label{eq:H6}
 \begin{split}
   \sum_i \mathbb E_g\|\mathbb E_g[Z_i\mid T]\|^2
        &\le C\big(\log P_0+l+s\log(2n)\big)+o(1),\\
   \mathbb E_g\|\mathbb E_g[\lambda\textstyle\sum_i Z_i\mid T]\|^2
        &\le \lambda^2\big[C\big(\log P_0+l+s\log(2n)\big)+o(1)\big].
 \end{split}
\end{equation}
The expectation includes all observation randomness at \(g\), and the bounds are uniform in \(g\).

\end{lemma}
\begin{proof}
Fix a seed and a string. Run the forced measurements without testing consistency. For this
proof only, augment the data at fixed \(g\). In each listed row first take the noise
projection along \(g/\|g\|\), using a fixed unit vector when \(g=0\), and reveal the norm of
the remaining noise. This determines \(\|X_i\|\). The residual direction is uniform on its
sphere. Orthogonalize each new scalar measurement against the known coordinates of its row. If
nonredundant, normalize the resulting direction and read its coordinate. When the number of
measured coordinates exceeds \(n/2\), complete the whole row in any measurable orthonormal
frame. This at most doubles the number of coordinates measured, for a total of at most
\(2(l+s)\). Auxiliary measurements are ignored when making the forced algorithm's choices. At
the end each incomplete listed row has a uniform residual direction on a sphere of dimension
of the ambient residual space at least \(n/2\). The forced residual laws are independent, by
disintegration one observation at a time. Unlisted rows are still standard Gaussian noises.

For each string let \(R_*\) be the forced conditional probability of consistency given the
augmented data. It factors over rows by the consistency assumption, since augmenting a fixed
forced history leaves independent residual laws and all the original measurements fixed. The
actual joint measure for this string and these data is its forced law times \(R_*\). Mix the
forced laws uniformly over the strings, retaining the string in the observation. The density
of the augmented actual law with respect to this mixture is \(P_0 R_*\). Nonnegativity of
relative entropy, which follows from \(x\log x\ge x-1\), gives
\(\mathbb E_g[-\log R_*]\le\log P_0\).
This measure comparison does not require a common scalar Lebesgue density for the forced runs.
The auxiliary directions depend on \(g\) only for bounding conditional second moments at fixed
\(g\). They will never be used to define the score by differentiation.

Let \(U_*\) be the sum of squared measured noise coordinates, including the auxiliary ones. To
bound it, independently pre-sample an array of \(n\) standard normal coordinates for each
listed row in a forced run. Give the first coordinate and the square root of the sum of
squares of the others. Each time the procedure needs the next normalized residual coordinate,
use the next array entry. This has the forced joint law of the scalar observations, since
conditional on the residual radius the unused coordinates are uniform on the corresponding
sphere and every new measured direction is specified by the past. This remains true for
completion of a row. The final prefix lengths are adaptive. For any fixed lengths totaling at
most \(2(l+s)\), the exponential moment at \(1/4\) of the sum of squares in the prefixes is at
most \(2^{l+s}\). Bound the exponential at the chosen lengths by a sum over at most
\((n+1)^s\) choices, then sum over the possible strings using \(R_*\le1\). Jensen gives
\[
          \mathbb E_g U_*
              \le4\log P_0+4s\log(n+1)+4(l+s)\log2.
\]

The projection in any unit direction of a uniform vector of radius \(r\) in dimension \(h\)
has moment generating function at most \(\exp(t^2r^2/(2h))\), by the even moments used in
\S\ref{sec:H.1}. When restricted to an event of conditional probability \(p\), the squared
norm of its mean is at most \(2(r^2/h)\log(1/p)\). Apply Jensen in the direction of that mean
and minimize in \(t\). For an unlisted Gaussian row the same bound holds with \(r^2/h\)
replaced by one. If no observed residual radius exceeds \(2\sqrt n\), the sum of the squared
norms of the remaining conditional means is therefore at most \(16\log(1/R_*)\). For listed
rows with larger observed radius, bound their contributions by the squared radii themselves.
Their extra expected cost in the actual experiment is bounded by
\[
               \sum_{i=1}^N
                \mathbb E[\|Z_i\|^2\mathbf{1}_{\|Z_i\|>2\sqrt n}]=o(1)
\]
by the Gaussian exponential moment and polynomial \(N\), regardless of the string. Combining
the measured and remaining parts by orthogonality, then removing the augmentation by
conditional Jensen, proves the first assertion of \eqref{eq:H6}. For the second one,
conditional on the augmented actual transcript at \(g\) the remaining laws are independent by
the product restriction. Thus all the expected cross terms between conditional row means
vanish by taking expectations of \(Z_i\cdot Z_j\), \(i\ne j\). Apply conditional Jensen again
to remove the augmentation. This proves \eqref{eq:H6}.
\end{proof}

\subsection{Encoding the line answers}\label{sec:H.5}

We verify the hypotheses of Lemma~\ref{lem:forced} for \eqref{eq:H9}. The string will record a
bounded number of indices per line. At the outset record the first row with \(b\sqrt
n+X_i\cdot v\le0\), or a symbol for none. In the former case stop. This affects only inputs
outside the inner-ball promise and is a product condition. Otherwise all offsets are positive.
The public cube gives a finite initial interval on each line, possibly empty.

\paragraph{Witnesses for the interval.}
Process inequalities in index order. If the public interval is nonempty and the final section
is empty, record the first index that makes it empty. Consider the prefix just before that
index, or the entire array when the answer is nonempty. Record one witness for each endpoint
of the nonempty prefix interval, using the smallest index attaining the extremal bound in the
corresponding direction, with priority to the public bound. An inequality constant along the
line supplies no finite bound, though it may make the section empty. Read the two scalar
products with the line data \(x-v\) and its direction for each recorded row. They determine
its interval on the parameter line. Thus the forced run can compute the two candidate
endpoints and, where necessary, test the emptying row.

For consistency require each prefix row to contain the candidate interval, with the stated
extremal bounds attained by the recorded witnesses and the priority convention respected.
These are separate tests on each row once the measurements are fixed. Nonemptiness of this
interval guarantees every earlier prefix was nonempty. In the empty case require the specified
next row to miss the interval and impose no further conditions. The tests also cover a
singleton and a constant row. This proves both sufficiency and uniqueness of the interval
records.

\paragraph{Witnesses for the normals.}
For a nonempty answer record the winning active inequality at each endpoint, allowing a public
cube face. For a hidden winner its polar normal is
\[
                X_i/(b\sqrt n+X_i\cdot v).
\]
Read its projections on the line data, \(v\) and \(e_1\), and its length. They suffice to
check activity and to compute the polar length and first coordinate. The remaining requested
products are scalar measurements divided by the known offset. At fixed \(g\) the first polar
coordinate of a hidden row has no atoms on the positive-offset region, since a level set is a
proper hyperplane or empty. Independence therefore distinguishes all hidden rows from one
another and from the public faces almost surely. Resolve public ties directly. Check
separately for each row that if active at this endpoint it does not outrank the recorded
winner, including rows constant along the line. The polar argument in \S\ref{sec:H.2}
justifies this test. All endpoint choices in subsequent calls can depend on these exact
observations.

Pad unused records with a special symbol and reject invalid choices in the consistency test.
For deterministic caps \(Q,J\) on the calls and the total requested scalar products this gives
\[
  s=O(Q),\qquad l=O(Q+J),\qquad
  \log P_0=O((1+Q)\log(N+2)).
\]
The string itself specifies the list of measured rows. With this string fixed the procedure
reads just those rows to supply the algorithm with its answers, respecting the caps even off
consistent paths. All other checks have the required product form. In particular our argument
concerns a transcript enlarged by witnesses. Forgetting them can only decrease the squared
norm of a conditional mean in expectation.

\paragraph{From information to cost.}
Cap the realized combined cost \(QL+J\) at \(b_*\), so the separate caps may be taken to be
\(b_*/L,b_*\), rounded down. It suffices to take \(b_*\le n^3/u^2\). For any unit vector
\(w=w(T)\) put \(Y=\mathbb E[(w\cdot G)^2]\). We have
\[
  Y=1+\mathbb E\!\left[(w\cdot G)
              \left(w\cdot\mathbb E\left[\lambda\sum_i Z_i\mid G,T\right]\right)\right].
\]
Indeed, hold the array \((X_i)\) and seed fixed. The actual transcript, including its
witnesses, is then fixed independently of \(g\). The log derivative in \(g\) of the joint
Gaussian density of \(G,(X_i)\) is \(-g+\lambda\sum_i(X_i-\lambda g)\). Integrating the
directional derivative along \(w\) of \((w\cdot g)\) times this density gives zero by Gaussian
decay. Integrate over the array and seed and condition on \(G,T\). This reasoning uses none of
the \(g\)-dependent auxiliary measurements of the lemma.

By \eqref{eq:H6} and Cauchy--Schwarz,
\[
       Y\le 1+\sqrt{Y\,C_B\lambda^2(b_*+L)}
                \le 1+\tfrac12Y+C_B\lambda^2(b_*+L).
\]
On the other hand, if the worst-case expected combined cost is at most \(b_*/100\), truncation
loses at most \(1/100\) in success probability on each promised input. By \S\ref{sec:H.3},
with probability bounded below by a positive constant under the original prior we recover a
vector with \((w\cdot G)^2\ge c n\). Hence \(Y=\Omega(n)\). Since \(\lambda^2=O_B(u^2
L/n^2)\), choosing \(b_*\) a sufficiently small constant times \(n^3/(u^2L)\) gives a
contradiction. In terms of actual counts this proves
\begin{equation}\label{eq:H7}
             \sup_K\mathbb E_K[QL+J]=\Omega_B(n^3/(u^2 L)).
\end{equation}
In a call with at most \(k\) projections per endpoint, \(J\le2kQ\). Together with
\eqref{eq:H5} this proves Theorem~\ref{thm:G}.\hfill\(\square\)

The weighted bounds \eqref{eq:H5} and \eqref{eq:H7} allow the number of components to vary
with the transcript. At constant accuracy, a policy using at most \(n^2\) times a power of
\(L\) calls in worst-case expectation would have to request at least \(n^3\) divided by a
power of \(L\) scalar products in expectation on some inputs. The model counts linear
measurements of the chosen normal. A nonlinear encoding of the whole vector in one real number
would fall outside it.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\appendix
\section{Scope of the finite checks}\label{app:checks}

All eight theorems are proved analytically. The companion script
\texttt{verify.py} tests selected identities and finite examples. This
appendix describes which steps those examples illuminate.

\paragraph{Directional estimates.}
Rational Hermite inner products and bivariate polynomial examples test
the translation, mean and second moment in \eqref{eq:A10}. There are
two independent ways to compute the elementary derivatives used in the proof of
Lemma~\ref{lem:noisy}. For a scalar factor of the exponential in
\eqref{eq:A9}, remove its value at the center and write \(z=it\beta\).
The quotient at displacement \(v\) in one coordinate is
\[
               \exp(z(x-zu)v-z^2v^2/2).
\]
The script compares its derivatives by a recurrence and by translating
the Hermite polynomial at \(x\), using rational specializations of the
formal variable \(z\). It also compares differentiation in Gaussian
cross covariances with a pairing recursion for polynomial observables.
Quadrature tests the signed response and the initial integral.
The frequency cutoff, tensor bounds and choice of moments for arbitrary
orders are analytic.

\paragraph{Observation laws.}
Finite product trees test the discrepancy calculation, the compensated
first failure and the interval product. They include deterministic reports
and interleaved observations. Some examples also omit rare subsequent
tests. The proof modifies only new rows. Gaussian slice charges are
evaluated numerically. The two-interval example of \S\ref{sec:C.3} tests
the distinction between the internal and returned records. Other examples
test deletion, the closest-point rule, symbolic misses, the mass-one
threshold and the eight-failure restart. With nine independent distances
the restart probability is \(82/10^9\). The simulation and its tail
bound for arbitrary product laws are proved analytically.

\clearpage
\paragraph{Volume, moments and facets.}
Numerical radial integrals test the slope and volume gap at illustrative
parameters chosen to keep the tails representable in floating point.
Truncated Poisson sums compare the likelihood cost of a
second region chosen from the first count with charging the union.
The script checks the algebra of summing layers and the powers of the
facet parameters. For the adjustments it tests forward differences,
Hermite tilts, interpolation, monomial matrices, prefix errors and
parity on a triangular grid. Small discrete perturbations of the
random maximum illustrate why the coefficients in \eqref{eq:E7}
must be recomputed. The uniform estimates, existence of an exact zero
and coupling for adaptive queries are proved in \S\S\ref{sec:D}--\ref{sec:E}.

\paragraph{Designs, samples and normals.}
Exact elimination preserves total weight and the raw second moment.
Other examples test the spectral and radial inequalities. In a finite
planar model the two orders of drawing the sites and the input have
different laws. The script checks their density ratio and the product
support after conditioning. It also tests the transverse implication
\eqref{eq:G7}, the remote tail comparison and both crossovers in
\eqref{eq:G1}. Numerical checks concern radial mixtures, sphere slices
and projection charges. Rational examples at vertices show that a
constraint constant along the line can supply the selected normal.
An adaptive prefix enumeration checks the sum over possible lengths
in Lemma~\ref{lem:forced} without its auxiliary initial coordinates.
The conditioned spherical argument of Theorem~\ref{thm:joint} and
the shift and score estimates are analytic.

\medskip
\pdfbookmark[1]{References}{references}

\end{document}